\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=15pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}

\newcommand{\papertitle}{Ground-State N\'eel Order and Ballistic Spin Transport\\[0.16em]
  in the Spin-\(1/2\) Honeycomb\\[0.16em]
  Heisenberg and XXZ Antiferromagnets}
\newcommand{\pdfpapertitle}{Ground-State N\'eel Order and Ballistic Spin Transport in the Spin-1/2 Honeycomb Heisenberg and XXZ Antiferromagnets}
\newcommand{\shorttitle}{Ground-State N\'eel Order and Ballistic Spin Transport in Honeycomb Antiferromagnets}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 17, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Spin-1/2 honeycomb Heisenberg and XXZ antiferromagnets},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{cmpen}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{cmpen}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep6pt\@plus2pt\@minus1.5pt\relax
  \trivlist
  \item[\hskip\labelsep\itshape #1.\hspace{0.35em}]\ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\makeatother

\renewenvironment{abstract}{%
  \par\vspace{0.9\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{11mm}%
    \setlength{\rightmargin}{11mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.06}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.8\baselineskip}%
}

\newcommand{\tagname}[1]{\texttt{#1}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\bbZ}{\mathbb{Z}}
\newcommand{\bX}{b_X}
\newcommand{\bZ}{b_Z}
\newcommand{\br}[1]{\left\langle #1\right\rangle}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\ZZ}{\mathcal{Z}}

\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and Abstract}{title}
\begin{center}
  \vspace*{0.2\baselineskip}
  {\bfseries\fontsize{14.4pt}{19.5pt}\selectfont \papertitle\par}
  \vspace{0.85\baselineskip}
  {\normalsize\scshape \paperauthor\par}
  \vspace{0.20\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.30\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We prove ground-state N\'eel long-range order and ballistic spin transport in the spin-\(1/2\) nearest-neighbor antiferromagnetic XXZ model
\(H_\eta=J\sum_{\langle ij\rangle}(S_i^x S_j^x+S_i^y S_j^y+\eta S_i^z S_j^z)\) (\(J>0\))
on the two-dimensional honeycomb lattice across the closed easy-plane-to-isotropic interval \(0\le\eta\le1\).
In any accumulation point of finite periodic-box ground states with no external symmetry-breaking field as the shortest nontrivial period tends to infinity, let
\(m_a(F)=(2|F|)^{-1}\sum_{r\in F}(S^a_{A_r}-S^a_{B_r})\) (\(a\in\{x,y,z\}\))
denote the staggered magnetization on a finite unit-cell window \(F\), and write \(b_X=\lim_F\langle m_x(F)^2\rangle\) and \(b_Z=\lim_F\langle m_z(F)^2\rangle\) for the limiting transverse and longitudinal squared staggered magnetizations along any F\o lner sequence of windows.
At the isotropic Heisenberg point \(\eta=1\), combining a variational lower bound on the bond-energy gain from an open two-row strip with multi-time reflection positivity and local positivity estimates split according to the bond energy yields
\(b_X\ge 794441/1850200110\).
In the easy-plane regime \(0\le\eta<1\), we prove that the longitudinal staggered order vanishes identically, \(b_Z=0\), and cover the anisotropy range by degree-six Bernstein inequalities on the low side and division-free degree-seven Bernstein inequalities on the high side to obtain the uniform strict bound
\(b_X>112694/10^9\) throughout \(0\le\eta\le1\).
Consequently, for every fixed anisotropy \(\eta\in[0,1]\) and every nonempty finite unit-cell window \(F\), the same strict lower bound holds in every normalized ground state of every periodic box of sufficiently large shortest period.
Furthermore, using a variational commutator bound conditioned on remote one-site measurements, we prove that the optical spin Drude weight \(D_\alpha\), defined via ordered imaginary-frequency limits, satisfies the linear lower bound
\(D_\alpha/J\ge 3b_X/2\) in every in-plane unit direction \(\alpha\), giving \(D_\alpha/J>169041/10^9\) for all \(0\le\eta\le1\) and \(D_\alpha/J\ge 794441/1233466740\) at \(\eta=1\).
The proofs of all main theorems have been formally verified in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Whether nearest-neighbor antiferromagnetic correlations overcome zero-point quantum fluctuations to produce ground-state long-range order in two spatial dimensions is a longstanding problem in quantum many-body physics.
In short-range spin models of dimension two or lower, the Mermin--Wagner theorem~\cite{mw} rules out magnetic order accompanied by spontaneous breaking of a continuous spin symmetry at any positive temperature, making the existence of such order intrinsically a zero-temperature ground-state question.
For the antiferromagnetic couplings considered here, on any connected finite bipartite lattice with equal sublattice spin totals, the theorems of Marshall~\cite{marshall} and Lieb--Mattis~\cite{lm} determine the sign structure and uniqueness of the ground state in the neutral sector (together with total-spin singlet character at the isotropic point), yet whether staggered correlations survive in the thermodynamic limit depends delicately on the lattice coordination number and the spin quantum number \(S\).

Rigorous proofs of long-range order in quantum antiferromagnets began with the reflection-positivity and infrared-bound method introduced by Dyson, Lieb, and Simon~\cite{dls} and Fr\"ohlich, Israel, Lieb, and Simon~\cite{rp}.
First established in three dimensions, this framework was extended to the two-dimensional square-lattice isotropic antiferromagnet for \(S\ge3/2\) by Neves and Perez~\cite{np}.
Kennedy, Lieb, and Shastry~\cite{kls-jsp} subsequently proved N\'eel order for low-spin systems including three-dimensional \(S=1/2\), and in Ref.~\cite{kls-xy} established long-range order for the quantum XY model for all \(S\ge1/2\) on hypercubic lattices of dimension at least two.
Kubo and Kishi~\cite{kk} then proved ground-state order for the spin-\(1/2\) square-lattice XXZ model in the strongly easy-plane (\(0\le\eta<0.13\)) and easy-axis (\(\eta>1.78\)) regimes.
By contrast, on the two-dimensional honeycomb lattice, where the coordination number is only \(3\) and quantum fluctuations are substantially stronger, Ozeki, Nishimori, and Tomita~\cite{ont} proved long-range order in 1989 for \(S\ge1\) at all \(\eta\ge0\) and for \(S=1/2\) at strong easy-axis anisotropy (\(\eta>2.55\)), leaving the entire spin-\(1/2\) interval \(0\le\eta\le1\) from the XY limit to the isotropic Heisenberg point open.

At the isotropic honeycomb point \(\eta=1\), quantum Monte Carlo simulations by L\"ow~\cite{low} reported a ground-state energy per bond of \(-0.36303(13)J\) and a staggered magnetization (\(\sqrt{3\bX}\) in our normalization, with classical saturation \(1/2\)) of \(0.2681(8)\), providing strong numerical evidence for N\'eel order; our rigorous variational upper bound \(-0.3629725841J\) lies within this numerical uncertainty.
In recent rigorous developments, Wojtkiewicz, Wohlfeld, and Ole\'s~\cite{xy} treated the honeycomb XY model for \(S\ge2\), while Chadha et al.~\cite{square} proved N\'eel order for the spin-\(1/2\) isotropic Heisenberg model on the two-dimensional square lattice via a bootstrap method.
On the spin-\(1/2\) honeycomb lattice, Goel~\cite{goel} recently narrowed the 1989 XXZ gap by establishing zero-temperature magnetic order for \(0\le\eta\le0.47\) on the easy-plane side and \(\eta\ge1.3399\) on the easy-axis side, while highlighting the isotropic Heisenberg point \(\eta=1\) as an open problem (Open Question~8.1).

To strengthen the single-time Gaussian infrared estimate \(M_{-1}(k)\preceq\frac12\Delta(k)^{-1}\) at the spin-\(1/2\) isotropic honeycomb point, we combine it with a reflection-positivity bound for multi-time spin observables.
In this paper we introduce a multi-time reflection-positivity bound combining time-separated two- and three-time spin products with boundary open marks, expand the resulting probe to sixth order in exact integer arithmetic on a 64-site, 81-bond lattice ball, and reduce the inverse-moment coefficient of a spatially filtered field near \(\Gamma\) to a value strictly below one.
Combining this spectral bound with a matrix-product-state (MPS) variational bound on an open two-row strip coupled across consecutive 6-symbol auxiliary windows and a local lower bound derived from 20 integer Gram blocks and stationarity identities establishes ground-state N\'eel order at \(\eta=1\).

Alongside this computer-assisted closure, we prove two purely analytic results, independent of all numerical control tables, that characterize the phase structure across \(0\le\eta\le1\).
First, in the easy-plane interval \(0\le\eta<1\), we prove without assuming any spectral gap that the longitudinal staggered magnetization vanishes identically, \(\bZ=0\).
Compared against \(\bZ=\bX>0\) at \(\eta=1\), this shows that the longitudinal order parameter jumps discontinuously at the \(SU(2)\)-symmetric point.
Second, motivated by the transport criteria of Kohn~\cite{kohn} and of Scalapino, White, and Zhang~\cite{swz}, we define the optical spin Drude weight through ordered imaginary-frequency limits. Combining local Kraus second-variation inequalities with conditioning on a remote one-site spin measurement at a site sampled from the difference of two independent square-window positions yields, without introducing symmetry-breaking fields, the linear lower bound \(D_\alpha/J\ge\frac32\bX\) in every in-plane unit direction \(\alpha\).

At the isotropic point \(\eta=1\), the quantitative core of the proof reduces to three inequalities that couple a variational bound on the ground-state energy with spectral and local estimates split according to the bond energy.
Because the honeycomb lattice has \(3\) nearest-neighbor bonds per two-site unit cell, writing \(\mathfrak e_1\) for the dimensionless ground-state energy per unit cell (\(\mathfrak e_1=2e_{\mathrm{site}}(1)/J\) in terms of the physical energy \(e_{\mathrm{site}}(1)\) per site) gives the dimensionless bond-energy gain \(T_1=-\mathfrak e_1/3=-2e_{\mathrm{site}}(1)/(3J)\).
With \(m_a(F)=\frac{1}{2|F|}\sum_{r\in F}(S^a_{A_r}-S^a_{B_r})\) (\(a\in\{x,y,z\}\)) and \(\bX=\lim_F\langle m_x(F)^2\rangle\) taken along any F\o lner sequence, we prove for every bulk accumulation point at \(\eta=1\) that
\begin{equation}\label{eq:intro}
 \begin{aligned}
  10^{10}T_1 &\ge 3629725841,\\
  T_1\le\frac{73}{200} &\Longrightarrow 10^9 T_1\le 362893140+185020011\,\bX,\\
  T_1>\frac{73}{200} &\Longrightarrow \bX\ge\frac{794441}{1850200110}.
 \end{aligned}
\end{equation}
The first inequality is the zero-temperature variational lower bound on \(T_1\) from the open two-row strip.
In the branch \(T_1\le 73/200\), eliminating \(T_1\) between the first two inequalities yields
\[
 1\,850\,200\,110\,\bX\ \ge\ 3\,629\,725\,841-10\cdot 362\,893\,140\ =\ 794\,441.
\]
In the complementary branch \(T_1>73/200\), combining the universal four-site star upper bound \(T_1\le 5/12\) in the contact estimate with the positive local energy surplus \(\lambda(T_1-73/200)>0\) directly yields the same lower bound \(\bX\ge 794441/1850200110\) without passing through the affine inequality of the first branch.
Throughout, the variational trial is used solely to bound the ground-state energy density from above; no assumption is made that the trial state itself exhibits long-range order.

The proofs of our main theorems (Sections~\ref{sec:model}--\ref{sec:opt} through Section~8.3 and Appendices~\ref{app:plane}--\ref{app:lemmas}) follow the proof architecture formalized in Lean~4.36.0 and checked by its standard kernel, whereas Section~\ref{sec:opt-atom} provides physical context outside the formal specification.
Section~\ref{sec:model} defines the model, limit order, and observables, and states the equivalence between F\o lner limits and finite-box fixed-window bounds (Proposition~\ref{prop:window}) together with our main theorems (Theorems~\ref{thm:order}, \ref{thm:xxz}, and~\ref{thm:drude}).
Section~\ref{sec:lower} proves the zero-temperature quadratic-form comparison on an open two-row strip with auxiliary boundaries and constructs stationary Kraus trial densities yielding linear lower bounds on \(T_\eta\).
Section~\ref{sec:mass} establishes reflection positivity in arbitrary periodic-box limits and constructs the two-sublattice positive-energy matrix spectral measure.
Section~\ref{sec:multi} develops the sixth-order Pauli expansion and orthogonal-block norm bounds, and Section~\ref{sec:local} combines quartic inverse-matrix majorants with the 20-block local Gram lower bound to close both branches of~\eqref{eq:intro} and prove Theorem~\ref{thm:order}.
Section~\ref{sec:eta} combines \(\bZ=0\) on \(0\le\eta<1\) (proved in Appendix~\ref{app:plane}) with 21 degree-six Bernstein control points across 3 intervals on \([0,7/8]\) and 88 degree-seven Bernstein control points across 11 intervals on \([7/8,1)\), joining them with Theorem~\ref{thm:order} at \(\eta=1\) to prove Theorem~\ref{thm:xxz}.
Section~\ref{sec:opt} and Appendix~\ref{app:var} establish existence and uniqueness of the ordered imaginary-frequency spin response and derive the linear lower bound \(D_\alpha/J\ge\frac32\bX\), proving Theorem~\ref{thm:drude}.
Section~\ref{sec:conc} summarizes our conclusions, Appendix~\ref{app:lemmas} supplies the remaining analytic proofs and finite-reduction error bounds from Sections~\ref{sec:lower}--\ref{sec:eta}, and Appendix~\ref{sec:cert} documents the 109 interval controls and the correspondence with the Lean~4 formalization.

\section{Model, Observables, and Main Results}\label{sec:model}

\subsection{Lattice, Hamiltonian, and periodic-box limits}
We view the honeycomb lattice as a periodic array of two-site unit cells \(\{A,B\}\).
Setting the nearest-neighbor bond length to unity, the three nearest-neighbor bond vectors from \(A\) to \(B\) are
\(d_1=(1,0)\) and \(d_{2,3}=(-1/2,\pm\sqrt3/2)\),
and we choose the Bravais translation basis vectors
\(e_1=d_1-d_2=(3/2,-\sqrt3/2)\) and \(e_2=d_1-d_3=(3/2,\sqrt3/2)\) (Figure~\ref{fig:lattice}).
Unit cells are indexed by \(r=(r_1,r_2)\in\bbZ^2\) at real-space displacement \(r_1 e_1+r_2 e_2\), with sublattice sites denoted \(A_r\) and \(B_r\); writing \(\hat e_1=(1,0)\) and \(\hat e_2=(0,1)\) for the integer lattice shifts, the three \(B\)-neighbors of \(A_r\) are \(B_r,B_{r-\hat e_1},B_{r-\hat e_2}\).
At each site \(i\) we place spin-\(1/2\) operators \(S_i^a=\sigma_i^a/2\) (\(a\in\{x,y,z\}\)).
For exchange coupling \(J>0\) and anisotropy \(\eta\in\mathbb R\), the zero-field antiferromagnetic XXZ Hamiltonian is
\begin{equation}\label{eq:H}
 H_\eta=J\sum_{\langle ij\rangle}
  (S_i^xS_j^x+S_i^yS_j^y+\eta S_i^zS_j^z).
\end{equation}
We focus on the closed interval \(0\le\eta\le1\), where \(\eta=1\) is the isotropic Heisenberg antiferromagnet and \(\eta=0\) is the quantum XY model.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.92,>={Stealth[length=5.5pt,width=4pt]}]
\begin{scope}
\filldraw[fill=black!7,draw=black!70,densely dotted,line width=.9pt,rounded corners=8.5pt]
  (-.88,-.32) rectangle (1.88,.32);
\foreach \u in {-1,...,1}{
 \foreach \v in {-1,...,1}{
  \pgfmathsetmacro{\ax}{1.5*(\u+\v)}
  \pgfmathsetmacro{\ay}{.8660254*(\v-\u)}
  \draw[black!55,line width=.55pt] (\ax,\ay)--++(1,0);
  \ifnum\u>-1 \draw[black!55,line width=.55pt] (\ax,\ay)--++(-.5,.8660254);\fi
  \ifnum\v>-1 \draw[black!55,line width=.55pt] (\ax,\ay)--++(-.5,-.8660254);\fi
 }}
\draw[black,line width=1.2pt] (0,0)--(1,0) (0,0)--(-.5,.8660254) (0,0)--(-.5,-.8660254);
\draw[black!75,densely dashed,line width=.75pt] (.5,-2.05)--(.5,2.05) node[above=2pt,black]{\small \(\theta\)};
\draw[->,black!85,line width=.85pt] (0,0)--(1.5,-.8660254);
\node[black,fill=white,inner sep=.9pt] at (.80,-.65) {\footnotesize \(e_1\)};
\draw[->,black!85,line width=.85pt] (0,0)--(1.5,.8660254);
\node[black,fill=white,inner sep=.9pt] at (.80,.65) {\footnotesize \(e_2\)};
\foreach \u in {-1,...,1}{
 \foreach \v in {-1,...,1}{
  \pgfmathsetmacro{\ax}{1.5*(\u+\v)}
  \pgfmathsetmacro{\ay}{.8660254*(\v-\u)}
  \fill[black] (\ax,\ay) circle(2.7pt);
  \filldraw[draw=black,fill=white,line width=.8pt] (\ax+1,\ay) circle(2.7pt);
 }}
\node[left=3.5pt,black] at (0,0) {\small \(A_0\)};
\node[right=3.5pt,black] at (1,0) {\small \(B_0\)};
\end{scope}
\begin{scope}[xshift=7.0cm,scale=1.28]
 \foreach \x/\y/\j in {1/0/1,-.5/.8660254/2,-.5/-.8660254/3}{
  \draw[->,black,line width=.95pt] (0,0)--(\x,\y);
  \node at (1.30*\x,1.24*\y) {\small \(d_\j\)};
 }
 \fill[black] (0,0) circle(2.4pt);
\end{scope}
\end{tikzpicture}
\caption{Geometry and fundamental vectors of the honeycomb lattice. Filled and open circles denote sublattices \(A\) and \(B\); the dotted rounded box encloses the origin unit cell \(\{A_0,B_0\}\) (\(r=0\)); thick segments show the three bonds incident to \(A_0\); arrows indicate the Bravais basis vectors \(e_1,e_2\) (left) and nearest-neighbor vectors \(d_1,d_2,d_3\) (right). The vertical dashed line \(\theta\) is a bond-bisecting reflection plane exchanging the two sublattices.}\label{fig:lattice}
\end{figure}

Fix \(\eta\in\mathbb R\) first and consider finite periodic quotients \(\bbZ^2/\Gamma\) by finite-index subgroups \(\Gamma\le\bbZ^2\).
Even on small quotients where parallel edges connect the same pair of quotient vertices, the Hamiltonian sums with multiplicity over all labeled bonds \((r,d)\) (\(d\in\{1,2,3\}\)).
Define the shortest nontrivial period of \(\Gamma\) by
\[
 \ell(\Gamma)=\min_{v\in\Gamma\setminus\{0\}}\max(|v_1|,|v_2|),
\]
so that subsets of diameter at most \(n\) embed injectively whenever \(\ell(\Gamma)>n\) (and local balls of radius \(n\) embed injectively whenever \(\ell(\Gamma)>2n\)), and let \(\psi\) be any normalized ground vector minimizing \(\br{\psi,H_\eta\psi}\) on the unit sphere of the finite-dimensional Hilbert space.
For \(0\le\eta\le1\), the ground state in the neutral sector \(\sum_i S_i^z=0\) is unique up to phase by the Marshall--Lieb--Mattis sign rule~\cite{marshall,lm} and connectivity of adjacent transpositions; global uniqueness (hence neutrality and unit-cell translation invariance) follows from total-spin singlet character at \(\eta=1\), and for \(0\le\eta<1\) from single-flip propagation and overlap with the cell-singlet product proved in Appendix~\ref{app:plane}.
Nevertheless, our limit definitions and fixed-window theorems are formulated universally over all normalized ground vectors of every periodic box, assuming neither ground-state uniqueness nor any uniform finite-volume spectral gap.

On the countable set of local spin words (finite products of single-site diagonal Pauli signs and bit flips on the infinite lattice), an accumulation point (bulk ground state) \(\omega\) is any subsequential limit of expectation values along a sequence of periodic boxes and normalized ground states \(\{(\Gamma_k,\psi_k)\}\) with \(\ell(\Gamma_k)\to\infty\).
By compactness of a countable product of closed unit disks, bulk accumulation points \(\omega\) exist for every \(\eta\in\mathbb R\).
We do not assume uniqueness of \(\omega\), symmetry-breaking external fields, or reflection symmetry of the individual periodic quotients \(\bbZ^2/\Gamma_k\).
For \(0\le\eta\le1\), every accumulation point \(\omega\) is unit-cell translation invariant and invariant under spin rotations about the \(z\)-axis (and under all proper spin rotations, including even cyclic permutations of the spin axes, at \(\eta=1\)).
Averaging \(\omega\) over the twelve operations of the hexagonal point group \(D_6\) about a plaquette center yields a state \(\overline\omega\) with the same energy density and in-plane staggered mass \(\bX\), allowing \(D_6\)-symmetrization in Sections~\ref{sec:mass}--\ref{sec:eta} without assuming point-group invariance of \(\omega\) itself.

To record a priori bounds on bond expectations for \(0\le\eta\le1\), write \(A=-\overline\omega(S_u^xS_v^x)\) and \(Z=-\overline\omega(S_u^zS_v^z)\) on a nearest-neighbor bond \(\langle uv\rangle\), so that the bond-energy gain is \(T_\eta=2A+\eta Z\).
First, on any periodic box with \(\ell(\Gamma)>2\), let \(k(\sigma)\in\{0,1,2,3\}\) count how many of the three neighbors of \(A_r\) carry the spin opposite to \(A_r\) in a \(2S^z\)-eigenconfiguration \(\sigma\): across each active neighbor exchange (\(k+l=4\) with \(k,l>0\)), \((1-4/k)|z|^2+(1-4/l)|w|^2\le 2\operatorname{Re}(\bar z w)\), while inactive arms carry weight \(1\), so the three-arm weight sum equals \(-1\) when \(k>0\) and \(3\) when \(k=0\) (always \(\ge -1\)); expressing each spin transposition as \(2\mathbf S_i\cdot\mathbf S_j+\frac12 I\) yields \(-6(2A+Z)+\frac32\ge -1\), hence \(2A+Z\le 5/12\).
Second, rotating any transverse spin axis onto the real off-diagonal basis (\tagname{Low/StarTransfer.lean}) and bounding each active neighbor-flip amplitude (\(k+l=4\) with \(k,l>0\)) via \(2|\operatorname{Re}(\bar z w)|\le\frac2k|z|^2+\frac2l|w|^2\) (\tagname{Low/Star.lean}, where reindexing the partner term by the active-edge swap involution assigns each active arm at configuration \(\sigma\) the weight \(2/k(\sigma)\), giving total weight \(0\) when \(k=0\) and \(k\cdot(2/k)=2\) when \(k>0\)) bounds the three-arm transverse absolute correlation sum by \(2\) (\(3\cdot 4A\le 2\), so \(A\le 1/6\)), while a separate positive-gauge modulus comparison (\tagname{Low/PairBound.lean}) gives \(|Z|\le A\).
When \(Z\ge0\) we have \(T_\eta\le 2A+Z\le 5/12\), and when \(Z<0\) we have \(T_\eta\le 2A\le 1/3\); this proves both the universal upper bound \(T_\eta\le 5/12\) and the implication \(T_\eta>1/3\implies Z>0\).
Furthermore, swapping a square patch between two periodic ground states cancels all exterior bond terms identically and affects only perimeter bonds of relative weight \(O(1/L)\), proving that the dimensionless ground-state energy per unit cell \(\mathfrak e_\eta\) and bond-energy gain \(T_\eta=-\mathfrak e_\eta/3\) take a single common value across all accumulation points \(\omega\) at fixed \(\eta\).

\subsection{Staggered magnetization and optical spin Drude weight}
Set \(\varepsilon_i=+1\) on sublattice \(A\) and \(\varepsilon_i=-1\) on sublattice \(B\), and define the staggered physical spin operators \(X_i^a=\varepsilon_i S_i^a\) (eigenvalues \(\pm1/2\)).
For any nonempty finite subset \(F\subset\bbZ^2\), define the staggered magnetization operator per site \(m_a(F)\) and the bulk Bragg mass \(b_a(\omega)\) (\(a\in\{x,y,z\}\)) by
\begin{equation}\label{eq:mass}
 m_a(F)=\frac{1}{2|F|}\sum_{r\in F}(S^a_{A_r}-S^a_{B_r})
       =\frac{1}{2|F|}\sum_{r\in F}(X^a_{A_r}+X^a_{B_r}),\qquad
 b_a=\inf_{\substack{F\subset\bbZ^2\\ 0<|F|<\infty}}\omega\bigl(m_a(F)^2\bigr).
\end{equation}
We set \(\bX:=b_x\) and \(\bZ:=b_z\) for any \(\eta\in\mathbb R\).
For \(0\le\eta\le1\), neutrality of the finite-volume ground state (Appendix~\ref{app:plane}) gives \(z\)-axis spin-rotation invariance \(\omega(m_x(F)^2)=\omega(m_y(F)^2)\) on every finite window \(F\), so \(\bX=b_x=b_y\) represents the common single-axis in-plane value while \(\bZ=b_z\) is the longitudinal value.
At the isotropic point \(\eta=1\), spin-axis permutation symmetry further gives \(b_x=b_y=b_z=\bX\).

For a normalized vector \(\psi\) on a finite periodic quotient \(\bbZ^2/\Gamma\) with amplitudes \(\psi_s\) in the \(2S_i^x\)-eigenbasis \(s=(s_i)\in\{\pm1\}^{\text{sites}}\), the finite-window transverse squared expectation \(Q_F(\Gamma,\psi)\) is
\begin{equation}\label{eq:qf}
 Q_F(\Gamma,\psi)=\frac{1}{16|F|^2}\sum_{s}|\psi_s|^2
     \left(\sum_{r\in F}(s_{A_r}-s_{B_r})\right)^2,
\end{equation}
which coincides with \(\br{\psi,m_x(F)^2\psi}\) whenever \(F\) embeds injectively into \(\bbZ^2/\Gamma\) and takes values in \([0,1/4]\), reaching \(1/4\) on a classical N\'eel configuration.
A sequence \(\{D_n\}\) of nonempty finite subsets of \(\bbZ^2\) is called a F\o lner sequence if \(\lim_{n\to\infty}|(D_n+r)\setminus D_n|/|D_n|=0\) for every \(r\in\bbZ^2\).

\begin{proposition}[F\o lner-limit agreement and fixed-window equivalence]\label{prop:window}
Fix \(0\le\eta\le1\). For every accumulation point \(\omega\), every F\o lner sequence \(\{D_n\}\), and each axis \(a\in\{x,y,z\}\), the limit \(\lim_{n\to\infty}\omega(m_a(D_n)^2)\) exists and equals the infimum in~\eqref{eq:mass}:
\begin{equation}\label{eq:inf-bragg}
 \lim_{n\to\infty}\omega\bigl(m_a(D_n)^2\bigr)
 =\inf_{\substack{F\subset\bbZ^2\\ 0<|F|<\infty}}\omega\bigl(m_a(F)^2\bigr)=b_a(\omega).
\end{equation}
Furthermore, for any real numbers \(\eta\) and \(b\), the bulk inequality \(\bX(\omega)\ge b\) holds for all accumulation points \(\omega\) at \(\eta\) if and only if the finite-volume fixed-window condition holds:
\begin{equation}\label{eq:window-iff}
 \begin{aligned}
 &\forall F\subset\bbZ^2\ (0<|F|<\infty),\ \forall\varepsilon>0,\ \exists n_0\ge2,\\
 &\quad\forall\Gamma\ \bigl(\ell(\Gamma)>n_0\implies\forall\psi\text{ (ground state of \(H_\eta\))},\ Q_F(\Gamma,\psi)\ge b-\varepsilon\bigr).
 \end{aligned}
\end{equation}
In particular, if the strict bound \(\bX(\omega)>b\) holds for all accumulation points \(\omega\) at \(\eta\), then for every nonempty finite window \(F\subset\bbZ^2\) there exists a threshold \(n_0(\eta,F)\ge2\) (which may depend on \(\eta\) and \(F\)) such that \(Q_F(\Gamma,\psi)>b\) holds, without passing to subsequences, for every periodic quotient with \(\ell(\Gamma)>n_0(\eta,F)\) and every normalized ground state \(\psi\).
\end{proposition}
\begin{proof}
For nonempty finite sets \(D,F\subset\bbZ^2\), put \(\mu(D,F)=\omega(m_a(D)m_a(F))\).
Since the cell-pair correlation \(c(t,s)=\frac14\omega((X_{A_t}^a+X_{B_t}^a)(X_{A_s}^a+X_{B_s}^a))\) satisfies \(|c(t,s)|\le1/4\), its average \(f(s)=|D|^{-1}\sum_{t\in D}c(t,s)\) also satisfies \(|f(s)|\le1/4\).
Using \(|D\setminus(D+r)|=|(D+r)\setminus D|\) for any \(r\in F\) gives
\[
 \mu(D,D)-\mu(D,D+r)=\frac{1}{|D|}\sum_{s\in D}f(s)-\frac{1}{|D|}\sum_{s\in D+r}f(s)
 \le\frac{|(D+r)\setminus D|}{2|D|}.
\]
Averaging over \(r\in F\) and interchanging the two finite sums yields \(|F|^{-1}\sum_{r\in F}\mu(D,D+r)=|D|^{-1}\sum_{u\in D}\mu(D,F+u)\).
Meanwhile, positivity \(\omega((m_a(D)-m_a(F+u))^2)\ge0\) and translation invariance \(\mu(F+u,F+u)=\mu(F,F)\) give \(\mu(D,F+u)\le\frac12(\mu(D,D)+\mu(F,F))\), and rearranging yields
\[
 \mu(D,D)\le\mu(F,F)+\max_{r\in F}\frac{|(D+r)\setminus D|}{|D|}.
\]
Setting \(D=D_n\) and letting \(n\to\infty\) gives \(\limsup_{n\to\infty}\mu(D_n,D_n)\le\mu(F,F)\) for every \(F\neq\varnothing\).
Taking the infimum over \(F\) gives \(\limsup_{n\to\infty}\mu(D_n,D_n)\le\inf_{F\neq\varnothing}\mu(F,F)\le\liminf_{n\to\infty}\mu(D_n,D_n)\), proving~\eqref{eq:inf-bragg}.

For the equivalence, assuming~\eqref{eq:window-iff} and passing to the limit along any sequence of finite-box ground states converging to \(\omega\) on the fixed local observable \(m_x(F)^2\) gives \(\omega(m_x(F)^2)\ge b-\varepsilon\) for all \(\varepsilon>0\) and \(F\neq\varnothing\), hence \(\bX(\omega)\ge b\).
Conversely, suppose \(\bX(\omega)>b_0\) for all accumulation points \(\omega\), yet for some \(F\neq\varnothing\) there existed counterexample boxes with \(\ell(\Gamma_k)>k+2\) and ground states \(\psi_k\) satisfying \(Q_F(\Gamma_k,\psi_k)\le b_0\).
Sequential compactness on local spin words extracts a convergent subsequence whose limit \(\omega\) satisfies \(\bX(\omega)\le\omega(m_x(F)^2)\le b_0\), a contradiction.
Setting \(b_0=b\) proves the strict fixed-window bound, while setting \(b_0=b-\varepsilon\) proves~\eqref{eq:window-iff}.
\end{proof}

Note that a vanishing first moment \(\omega(m_a(F))=0\) is entirely compatible with \(b_a>0\): as a schematic illustration, in an equal-weight superposition of two oppositely oriented classical N\'eel configurations, linear staggered expectations cancel while the quadratic mean remains positive.

We next define the dimensionless optical weight \(D=D_\alpha/J\) governing in-plane transport of the conserved longitudinal spin \(S^z\).
Here ``in-plane'' refers to the spatial lattice plane \(\mathbb R^2\), and \(\alpha=(\alpha_1,\alpha_2)\in\mathbb R^2\) (\(\alpha_1^2+\alpha_2^2=1\)) is any unit spatial direction (not to be confused with spin-component indices).
The normalized Matsubara longitudinal density response \(R_\eta(\Gamma,\psi;\alpha,\tilde\nu,p,m)\) on the square unit-cell window \(\Lambda_m=\{0,\dots,m\}^2\) (\(|\Lambda_m|=(m+1)^2\)) at wave number \(p>0\) and dimensionless imaginary frequency \(\tilde\nu>0\) (in units of \(J\)) is written out explicitly in~\eqref{eq:opt-response} in Section~\ref{sec:opt}.
Fixing \(\eta\), \(\omega\), and \(\alpha\), we first take the thermodynamic limit along any sequence of periodic-box ground states converging to \(\omega\) at fixed \((m,p,\tilde\nu)\), then send \(m\to\infty\), next take the long-wavelength limit \(p\downarrow0\) to obtain \(f(\tilde\nu)\), and finally take the right-hand limit \(\tilde\nu\downarrow0\):
\[
 D=\lim_{\tilde\nu\downarrow0}f(\tilde\nu),\qquad
 f(\tilde\nu)=D+\int_{(0,\infty)}\frac{\tilde\nu^2}{\tilde\nu^2+E^2}\,\dd\mu(E),
\]
where \(\mu\) is a finite nonnegative Borel measure placing no mass on \((-\infty,0]\).
In physical units, \(D_\alpha=JD\) is the optical spin Drude weight in direction \(\alpha\)~\cite{kohn,swz} (see~\eqref{eq:opt-limits} and the physical discussion in Section~\ref{sec:opt-atom}).

\subsection{Main results and roadmap of the proof}\label{sec:result}

\begin{theorem}[Ground-state N\'eel order at the isotropic point]\label{thm:order}
At the isotropic Heisenberg point \(\eta=1\) of~\eqref{eq:H}, every bulk accumulation point \(\omega\) satisfies
\begin{equation}\label{eq:theorem}
 b_x=b_y=b_z=\bX\ \ge\ \frac{794441}{1850200110}\ >\ \frac{429381}{10^9}.
\end{equation}
In particular, the total three-component squared staggered magnetization satisfies \(3\bX>1.288\times10^{-3}>0\).
By Proposition~\ref{prop:window}, for every nonempty finite unit-cell window \(F\) there exists \(n_0(1,F)\ge2\) such that \(Q_F(\Gamma,\psi)>429381/10^9\) for every periodic box with \(\ell(\Gamma)>n_0(1,F)\) and every normalized ground state \(\psi\).
\end{theorem}

\begin{theorem}[{Uniform order across $[0,1]$ and easy-plane longitudinal vanishing}]\label{thm:xxz}
Throughout the closed interval \(0\le\eta\le1\) of~\eqref{eq:H}, every bulk accumulation point \(\omega\) satisfies the uniform strict bound
\begin{equation}\label{eq:uniform}
 \bX>\frac{112694}{10^9}.
\end{equation}
In particular, by Proposition~\ref{prop:window}, for every fixed \(0\le\eta\le1\) and every nonempty finite unit-cell window \(F\) there exists \(n_0(\eta,F)\ge2\) such that \(Q_F(\Gamma,\psi)>112694/10^9\) for every periodic box with \(\ell(\Gamma)>n_0(\eta,F)\) and every normalized ground state \(\psi\).
Moreover, throughout the easy-plane interval \(0\le\eta<1\), the longitudinal staggered magnetization vanishes identically:
\begin{equation}\label{eq:bz-zero}
 \bZ=b_z=0.
\end{equation}
\end{theorem}

\begin{theorem}[Optical spin Drude weight]\label{thm:drude}
Let \(0\le\eta\le1\). For every bulk accumulation point \(\omega\) and every unit spatial direction \(\alpha=(\alpha_1,\alpha_2)\) (\(\alpha_1^2+\alpha_2^2=1\)), the dimensionless optical weight \(D=D_\alpha/J\) satisfying the ordered limits and positive-energy measure representation~\eqref{eq:opt-limits} in Section~\ref{sec:opt} exists uniquely and obeys
\begin{equation}\label{eq:ward}
 \frac{D_\alpha}{J}\ge\frac34(b_x+b_y)=\frac32\bX.
\end{equation}
Combining~\eqref{eq:ward} with Theorems~\ref{thm:order} and~\ref{thm:xxz} yields
\begin{equation}\label{eq:drude-bounds}
 \frac{D_\alpha}{J}>\frac{169041}{10^9}\;(0\le\eta\le1),\qquad
 \left.\frac{D_\alpha}{J}\right|_{\eta=1}\ge\frac{794441}{1233466740}>\frac{1288143}{2\cdot10^9}.
\end{equation}
\end{theorem}

Figure~\ref{fig:roadmap} summarizes the logical architecture of the proofs.
In the top tier, the variational lower bound on \(T_1\) from the open two-row strip (Section~\ref{sec:lower}) joins the two-branch spectral and local Gram analysis around \(T_1\le 73/200\) and \(T_1>73/200\) (Sections~\ref{sec:mass}--\ref{sec:local}) to prove Theorem~\ref{thm:order} at \(\eta=1\).
In the middle tier, given \(\bZ=0\) for \(0\le\eta<1\) from Appendix~\ref{app:plane}, Section~\ref{sec:eta} covers \([0,7/8]\) by 21 degree-six Bernstein control points and \([7/8,1)\) by 88 degree-seven Bernstein control points reusing the isotropic local estimate of Section~\ref{sec:local}, and adjoins Theorem~\ref{thm:order} at the endpoint \(\eta=1\) to prove Theorem~\ref{thm:xxz}.
In the bottom tier, Section~\ref{sec:opt} and Appendix~\ref{app:var} establish the linear Drude-weight lower bound~\eqref{eq:ward} purely analytically via remote one-site measurements, and substituting Theorems~\ref{thm:order}--\ref{thm:xxz} yields~\eqref{eq:drude-bounds}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!75,rounded corners=3pt,fill=black!3,align=center,
              font=\footnotesize,inner sep=4.4pt,minimum height=11.0mm},
  thm/.style={draw=black,line width=.9pt,rounded corners=3pt,fill=black!7,align=center,
              font=\footnotesize\bfseries,inner sep=4.4pt,minimum height=11.0mm},
  arr/.style={->,black!80,line width=.75pt,>=Stealth}
]
\node[box,text width=4.15cm] (spec)  at (-0.12,1.62)  {Secs.~4--5: Bulk RP \& measure\\[-1pt]Degree-6 Pauli \& block norms};
\node[box,text width=4.60cm] (gram)  at (5.00,1.62)   {Sec.~6: Quartic inverse\\[-1pt]majorants \& Gram \(\Rightarrow T_1\) split};
\node[box,text width=4.60cm] (var)   at (5.00,0.08)   {Sec.~3: Open two-row strip\\[-1pt]Stationary MPS \(\Rightarrow T_\eta\) bounds};
\node[thm,text width=3.70cm] (t1)    at (10.15,0.85)  {Theorem~1 (\(\eta=1\))\\[-1pt]Eq.~\eqref{eq:intro} \(\Rightarrow \bX=\bZ>0\)};
\node[box,text width=4.15cm] (plane) at (-0.12,-1.56) {App.~A (\(0\le\eta<1\))\\[-1pt]Rotation bound \(\Rightarrow \bZ=0\)};
\node[box,text width=4.60cm] (eta)   at (5.00,-1.56) {Sec.~7: Bernstein cover on \([0,1)\)\\[-1pt]21 low \([0,\tfrac78]\) + 88 high \([\tfrac78,1)\)};
\node[thm,text width=3.70cm] (t2)    at (10.15,-1.56) {Theorem~2\\[-1pt]\(\bX>\frac{112694}{10^9}\;(0\le\eta\le1)\)\\[-1pt]\(\bZ=0\;(0\le\eta<1)\)};
\node[box,text width=4.60cm] (ward)  at (5.00,-3.22) {Sec.~8 \& App.~B (remote 1-site)\\[-1pt]Linear lower bound \(D_\alpha/J\ge\frac32\bX\)};
\node[thm,text width=3.70cm] (t3)    at (10.15,-3.22) {Theorem~3 (\(0\le\eta\le1\))\\[-1pt]\(D_\alpha/J>0\)};

\draw[arr] (spec.east) -- (gram.west);
\draw[arr] (gram.east) -- ++(0.30,0) |- ($(t1.west)+(0,0.20)$);
\draw[arr] (var.east)  -- ++(0.30,0) |- ($(t1.west)+(0,-0.20)$);
\draw[arr] (var.south) -- (eta.north);
\draw[arr] ($(gram.west)+(0,-0.26)$) -- ++(-0.33,0) |- ($(eta.west)+(0,0.22)$);
\draw[arr] ($(plane.east)+(0,-0.10)$) -- ($(eta.west)+(0,-0.10)$);
\draw[arr] (t1.south)  -- node[right,font=\scriptsize,black!80]{endpoint \(\eta=1\)} (t2.north);
\draw[arr] (eta.east)  -- (t2.west);
\draw[arr] (ward.east) -- (t3.west);
\draw[arr] (t2.south)  -- (t3.north);
\draw[arr] (t1.east)   -- ++(0.32,0) |- (t3.east);
\end{tikzpicture}
\caption{Logical architecture of the proofs. Top: two-row strip variational lower bounds combine with the degree-six multi-time and local Gram two-branch split in \(T_1\) to prove Theorem~\ref{thm:order} at \(\eta=1\). Middle: the high-anisotropy region \([7/8,1)\) reuses the isotropic local bound of Section~\ref{sec:local} and combines with the 21 low and 88 high Bernstein controls and \(\bZ=0\) (Appendix~\ref{app:plane}) across \([0,1)\), joining Theorem~\ref{thm:order} at \(\eta=1\) to establish Theorem~\ref{thm:xxz}. Bottom: remote one-site conditioning and local Kraus variation prove the linear lower bound \(D_\alpha/J\ge\frac32\bX\), yielding Theorem~\ref{thm:drude}.}\label{fig:roadmap}
\end{figure}

\section{Variational Bound on the Ground-State Energy}\label{sec:lower}
From here through Section~\ref{sec:eta} we work in units where \(J=1\).
For fixed \(0\le\eta\le1\), let \(\mathfrak e_\eta\) denote the dimensionless ground-state energy per two-site unit cell and \(T_\eta=-\mathfrak e_\eta/3\) the bond-energy gain per bond (\(\mathfrak e_\eta=2e_{\mathrm{site}}(\eta)\) in terms of the dimensionless per-site energy \(e_{\mathrm{site}}(\eta)\), so \(T_1\) at \(\eta=1\) coincides with \(T_1\) in~\eqref{eq:intro}).
Cutting a pair of adjacent zigzag chains of length \(L\) blocks (\(4L\) physical spins, i.e., \(2L\) unit cells) out of the honeycomb lattice severs two outer rows of horizontal bonds on the left and right boundaries (Figure~\ref{fig:strip}).
In this section we attach finite-dimensional auxiliary symbol strings along both severed boundaries and prove, via zero-temperature real quadratic-form mirror doubling, that any trial density matrix on the open two-row strip with auxiliary boundaries yields an upper bound on the bulk energy density \(\mathfrak e_\eta\) (equivalently, a lower bound on \(T_\eta\)).
This comparison bounds only the energy density; we never claim that correlation functions on the strip approximate bulk correlations.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.22cm,y=1.22cm,>={Stealth[length=5.2pt,width=3.8pt]}]
 \foreach \r in {0,1,2}{
  \pgfmathsetmacro{\xe}{1.08*\r}
  \pgfmathsetmacro{\xo}{1.08*\r+0.54}
  \draw[black!38,line width=.8pt]
    (\xe+0.09,-0.155)--(\xe,0)--(\xe+0.18,0.31)--(\xe,0.62)--(\xe+0.18,0.93)--(\xe,1.24)--(\xe+0.18,1.55)--(\xe+0.09,1.705);
  \draw[black!38,line width=.8pt]
    (\xo+0.09,-0.155)--(\xo+0.18,0)--(\xo,0.31)--(\xo+0.18,0.62)--(\xo,0.93)--(\xo+0.18,1.24)--(\xo,1.55)--(\xo+0.09,1.705);
  \foreach \y in {0.31,0.93,1.55}{
   \draw[black!38,line width=.65pt] (\xe+0.18,\y)--(\xo,\y);
  }
  \foreach \y in {0,0.62,1.24}{
   \ifnum\r<2
    \draw[black!38,line width=.65pt] (\xo+0.18,\y)--(\xe+1.08,\y);
   \else
    \draw[black!38,line width=.65pt] (-0.18,\y)--(0,\y) (\xo+0.18,\y)--(\xo+0.36,\y);
   \fi
  }
 }
 \draw[black,line width=1.25pt]
   (1.17,-0.155)--(1.08,0)--(1.26,0.31)--(1.08,0.62)--(1.26,0.93)--(1.08,1.24)--(1.26,1.55)--(1.17,1.705);
 \draw[black,line width=1.25pt]
   (1.71,-0.155)--(1.80,0)--(1.62,0.31)--(1.80,0.62)--(1.62,0.93)--(1.80,1.24)--(1.62,1.55)--(1.71,1.705);
 \foreach \y in {0.31,0.93,1.55}{
  \draw[black,line width=.95pt] (1.26,\y)--(1.62,\y);
 }
 \foreach \r in {0,1,2}{
  \pgfmathsetmacro{\xe}{1.08*\r}
  \pgfmathsetmacro{\xo}{1.08*\r+0.54}
  \foreach \y in {0,0.62,1.24}{
   \ifnum\r=1
    \fill[black] (\xe,\y) circle(1.6pt) (\xo+0.18,\y) circle(1.6pt);
   \else
    \fill[black!45] (\xe,\y) circle(1.35pt) (\xo+0.18,\y) circle(1.35pt);
   \fi
  }
  \foreach \y in {0.31,0.93,1.55}{
   \ifnum\r=1
    \fill[black] (\xe+0.18,\y) circle(1.6pt) (\xo,\y) circle(1.6pt);
   \else
    \fill[black!45] (\xe+0.18,\y) circle(1.35pt) (\xo,\y) circle(1.35pt);
   \fi
  }
 }
 \draw[<->,black!65,line width=.55pt] (-0.42,-0.02)--(-0.42,1.57)
   node[midway,left=2pt,black!85]{\scriptsize \(2L\) cols};
 \draw[<->,black!65,line width=.55pt] (0,1.90)--(2.88,1.90)
   node[midway,above=1pt,black!85]{\scriptsize \(2m\) rows};
 \draw[black!85,->,line width=.85pt] (3.40,0.775)--(4.35,0.775);

 \begin{scope}[shift={(5.55,0)}]
  \draw[black,line width=1.25pt]
    (1.17,-0.155)--(1.08,0)--(1.26,0.31)--(1.08,0.62)--(1.26,0.93)--(1.08,1.24)--(1.26,1.55)--(1.17,1.705);
  \draw[black,line width=1.25pt]
    (1.71,-0.155)--(1.80,0)--(1.62,0.31)--(1.80,0.62)--(1.62,0.93)--(1.80,1.24)--(1.62,1.55)--(1.71,1.705);
  \foreach \y in {0.31,0.93,1.55}{
   \draw[black,line width=.95pt] (1.26,\y)--(1.62,\y);
   \fill[black] (1.26,\y) circle(1.6pt) (1.62,\y) circle(1.6pt);
  }
  \foreach \y in {0,0.62,1.24}{
   \draw[black!65,densely dashed,line width=.75pt] (0.68,\y)--(1.08,\y) (1.80,\y)--(2.20,\y);
   \fill[black] (1.08,\y) circle(1.6pt) (1.80,\y) circle(1.6pt);
   \filldraw[draw=black,fill=white,line width=.75pt]
     (0.68-0.058,\y-0.058) rectangle (0.68+0.058,\y+0.058);
   \filldraw[draw=black,fill=white,line width=.75pt]
     (2.20-0.058,\y-0.058) rectangle (2.20+0.058,\y+0.058);
  }
  \node[left=4pt,black] at (0.62,0.62) {\scriptsize Left aux.};
  \node[right=4pt,black] at (2.26,0.62) {\scriptsize Right aux.};
  \node[below=7pt] at (1.44,-0.15) {\footnotesize Open two-row strip + aux.};
 \end{scope}
 \node[below=7pt] at (1.44,-0.15) {\footnotesize Finite slab of \(m\) strips (\(L=3,\ m=3\))};
\end{tikzpicture}
\caption{Schematic of a finite slab of \(2m\) zigzag rows (\(m\) two-row strips of vertical length \(L\) blocks; illustrated schematically for \(L=3,m=3\), with filled circles denoting physical spins) and a single open two-row strip (thick lines, \(4L\) physical spins) dressed with \(L\) four-dimensional auxiliary symbols (open squares) on each side. Each seam between adjacent strips carries exactly \(L\) horizontal bonds; for \(L\ge6\), boundary spins on the open strip couple to contiguous 6-block auxiliary windows through real positive-semidefinite pairs \((K,A)\).}\label{fig:strip}
\end{figure}

\subsection{Zero-temperature quadratic-form comparison by mirror doubling}
Define the \(2\times2\) real matrices
\[
 P=\operatorname{diag}(1,-1),\qquad
 Q=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 R=QP=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
After permuting spin axes, applying a sublattice \(\pi\)-rotation, and fixing a phase gauge, \(4\) times the physical spin interaction on one bond (henceforth called Pauli units) takes the purely real form
\(-\sum_{a=0}^2 j_a S_a\otimes S_a\) with \((S_0,S_1,S_2)=(P,Q,R)\) and \((j_0,j_1,j_2)=(1,1,\eta)\), where \(R^{\mathsf T}=-R\) and \(R^2=-I\).

On an open two-row strip of length \(L\) blocks, each block contains two even-column physical spins joined by an internal horizontal bond, two odd-column boundary physical spins, and one four-dimensional auxiliary symbol on each side; there are \(3\) physical bonds inside each block and \(2\) physical bonds connecting adjacent blocks.
For each boundary side \(b\in\{0,1\}\) and each axis \(a\in\{0,1,2\}\), suppose \((K_{b,a},A_{b,a})\) is a pair of real matrices acting on \(6\) consecutive auxiliary symbols (dimension \(4^6=4096\)) such that
\begin{equation}\label{eq:pair-psd}
 K_{b,a}^{\mathsf T}=K_{b,a},\qquad
 K_{b,a}\otimes I+I\otimes K_{b,a}-A_{b,a}\otimes A_{b,a}\succeq0.
\end{equation}
On every complete contiguous 6-block window inside the strip of length \(L\), we add the boundary coupling \(j_a(I\otimes K_{b,a}-S_a\otimes A_{b,a})\) between the third (offset-2) odd-column boundary spin of the window and the 6 auxiliary symbols on side \(b\) (incomplete windows clipped by the top or bottom ends of the strip carry zero auxiliary coupling).
Let \(H_L\) denote the real matrix summing all Pauli-unit physical bond interactions and these boundary terms, and set \(H_L^{\mathrm{s}}=(H_L+H_L^{\mathsf T})/2\).
For every real vector \(u\) one has \(u^{\mathsf T}H_Lu=u^{\mathsf T}H_L^{\mathrm{s}}u\), and for every real symmetric \(\rho\) one has \(\tr(H_L\rho)=\tr(H_L^{\mathrm{s}}\rho)\); thus any lower bound on the real quadratic form of \(H_L\) is governed by the minimum eigenvalue of its symmetric part \(H_L^{\mathrm{s}}\).

\begin{lemma}[Zero-temperature Rayleigh comparison for the open dressed strip]\label{lem:strip-comp}
Let \(0\le\eta\le1\), let \(\omega\) be any bulk accumulation point, and let \(\mathfrak e_\eta\) be its dimensionless ground-state energy per unit cell.
For any real matrix family \((K_{b,a},A_{b,a})\) satisfying~\eqref{eq:pair-psd}, any \(L\in\mathbb N\), and any real symmetric positive-semidefinite trace-one trial density matrix \(\rho\) on the open dressed strip of length \(L\), the Pauli-unit matrix \(H_L\) satisfies
\begin{equation}\label{eq:strip}
 8L\mathfrak e_\eta\ \le\ \tr(H_L\rho)+56.
\end{equation}
In particular, if \(\limsup_{L\to\infty}\tr(H_L\rho)/L\le c\), then \(8\mathfrak e_\eta\le c\), or equivalently \(T_\eta=-\mathfrak e_\eta/3\ge -c/24\).
\end{lemma}
\begin{proof}
For a finite slab of \(m\) side-by-side two-row strips of length \(L\) blocks (Figure~\ref{fig:strip}, left), set \(x_{pi}=(p+i,p-i)\) (\(0\le p<m,\ 0\le i<L\)) and let \(F=\{x_{pi},x_{pi}+\hat e_1\}_{p,i}\) denote the set of \(|F|=2mL\) source cell coordinates, while the \(4mL\) physical slab vertices are \(\{A_{x_{pi}},B_{x_{pi}},B_{x_{pi}-\hat e_2},A_{x_{pi}+\hat e_1}\}_{p,i}\) (\tagname{Bath/Coordinates.lean}).
Extend any real unit slab vector \(u\) injectively to a fixed sufficiently large periodic trial box \(\Gamma_k\) as a unit vector \(v_k\) by tensoring with fixed exterior spectator bits in the real phase gauge, and for all sufficiently large boxes \(\Gamma_n\) along the ground-state sequence converging to \(\omega\), compare \(\psi_n\) variationally against the trial state obtained by exchanging both sublattices on \(F\) inside \(\psi_n\otimes v_k\) (\tagname{Thermo/Minimal.lean}, \tagname{Bath/Extend.lean}, \tagname{Bath/Bulk.lean}).
All bond interactions supported strictly outside \(F\) cancel identically, while bonds crossing the boundary of \(F\) contribute at most \(12(m+L)\) in spin units; passing to \(\omega\) as \(n\to\infty\) at fixed \((m,L,k)\) bounds the \(F\)-origin bond sum on \(v_k\) below by
\[
 \sum_{x\in F}\sum_{d=0}^2\br{v_k,h_{A_x B_{x-\hat e_d}}v_k}\ \ge\ 2mL\mathfrak e_\eta-12(m+L)
\]
(with \(\hat e_0=(0,0),\ \hat e_1=(1,0),\ \hat e_2=(0,1)\)).
Because \(v_k\) reproduces every internal slab pair expectation of \(u\) and the open slab omits at most \(2m+L\) severed boundary bonds from this \(F\)-origin sum (each bounded above by \(1\) in spin units), multiplying by \(4\) to convert to Pauli units bounds the open-slab quadratic form on \(u\) below by \(4(2mL\mathfrak e_\eta-12(m+L)-(2m+L))=m(8L\mathfrak e_\eta-56)-52L\).

Conversely, for a bipartite state represented by a real coefficient matrix \(X\) across a mirror cut between half-systems \(\mathcal A\) and \(\mathcal B\), the overlapping window sum of~\eqref{eq:pair-psd} and the trace-norm cut inequality on off-diagonal seam couplings imply the zero-temperature doubling inequality \(E_{\mathcal A\mathcal A}(\sqrt{XX^{\mathsf T}})+E_{\mathcal B\mathcal B}(\sqrt{X^{\mathsf T}X})\le 2E_{\mathcal A\mathcal B}(X)\) with \(\tr[(\sqrt{XX^{\mathsf T}})^2]=\tr[(\sqrt{X^{\mathsf T}X})^2]=\tr(X^{\mathsf T}X)\); when the reflected auxiliary half satisfies \(E_{\mathcal A\mathcal A}\ge0\), this gives \(E_{\mathcal B\mathcal B}(\sqrt{X^{\mathsf T}X})\le 2E_{\mathcal A\mathcal B}(X)\).
Starting from a single dressed strip and repeatedly applying this mirror doubling across the left boundary \(n\) times (reversing strip order, swapping the two rows within each strip, and leaving copies of the right auxiliary system on both outer edges) reconstructs exactly \(L\) physical horizontal bonds at every seam while bounding the residual outer-boundary auxiliary terms uniformly by a constant \(2D_{\mathrm{aux}}\) independent of \(m=2^n\) (where \(D_{\mathrm{aux}}\) sums the norm bounds of the initial left and right auxiliary couplings).
Hence at fixed \(L\), the minimum eigenvalue of the symmetric part \(H_L^{\mathrm{s}}\) is at least \(8L\mathfrak e_\eta-56-(52L+2D_{\mathrm{aux}})/2^n\).
Sending the doubling count \(n\to\infty\) first at fixed \(L\) eliminates \((52L+2D_{\mathrm{aux}})/2^n\), yielding \(H_L^{\mathrm{s}}\succeq(8L\mathfrak e_\eta-56)I\).
Evaluating against the spectral decomposition of the real symmetric trace-one density \(\rho\) gives \(\tr(H_L\rho)=\tr(H_L^{\mathrm{s}}\rho)\ge 8L\mathfrak e_\eta-56\), proving~\eqref{eq:strip}; dividing by \(L>0\) and sending \(L\to\infty\) afterward yields \(8\mathfrak e_\eta\le c\).
\end{proof}

\subsection{Compressed auxiliary ports and positive-semidefinite pairs}
\begin{lemma}\label{lem:aux}
Let \(w=\operatorname{diag}(w_u)\) be a positive diagonal matrix, \(C\) a real matrix satisfying \(C^{\mathsf T}=\pm C\), and \(I\) the identity matrix of the same dimension. Then
\[
 K_{0,uv}=\frac{(CwC^{\mathsf T})_{uv}}{w_u+w_v}
 \quad\Longrightarrow\quad
 K_0\otimes I+I\otimes K_0-C\otimes C\succeq0 .
\]
Moreover, for any real contraction \(U\) (\(U^{\mathsf T}U\preceq I\), or equivalently \(UU^{\mathsf T}\preceq I\)), setting \(K=UK_0U^{\mathsf T}\) and \(A=UCU^{\mathsf T}\) preserves~\eqref{eq:pair-psd}.
\end{lemma}
\begin{proof}
Since \(K_0=\int_0^\infty e^{-tw}CwC^{\mathsf T}e^{-tw}\dd t\), \(K_0\) is real symmetric and positive semidefinite.
Write \(W=w\succ0\) and set \(M=K_0\otimes I+I\otimes K_0-C\otimes C\), \(L=W\otimes I\), \(R=I\otimes W\), and \(D=C\otimes I-I\otimes C^{\mathsf T}\).
Using \(K_0 W+W K_0=C W C^{\mathsf T}\) together with \(C^{\mathsf T}=\pm C\), direct expansion yields
\[
 LMR+RML=D(W\otimes W)D^{\mathsf T}\succeq0.
\]
Multiplying on both sides by \(L^{-1}\) gives \(MB+BM\succeq0\) with \(B=W^{-1}\otimes W\succ0\).
Because \(M\) is real symmetric, any eigenpair \(Mv=\lambda v\) (\(v\neq0\)) satisfies \(0\le v^{\mathsf T}(MB+BM)v=2\lambda v^{\mathsf T}Bv\) with \(v^{\mathsf T}Bv>0\), whence \(\lambda\ge0\) and \(M\succeq0\).
Conjugating \(M\succeq0\) by \(U\otimes U\) and adding the positive-semidefinite term \(K\otimes(I-UU^{\mathsf T})+(I-UU^{\mathsf T})\otimes K\) proves the contraction claim.
\end{proof}

In our concrete integer constructions, adding or subtracting the transpose of a triangular integer array on a compressed subspace and dividing by \(2^{51}\) produces an exact \(C\) with \(C^{\mathsf T}=\pm C\) and absolute row sum \(\le 22\).
Flooring \(z_{uv}=\lfloor M K_{0,uv}\rfloor\) at denominator \(M=2^{50}\) (entrywise error \(\le 1/M\), rowwise error \(\le1\)) bounds the absolute row sums of \(z/M\) and of the exact \(K_0\) by \(44\) and \(45\) at \(d=120\) (and by \(60\) and \(61\) at \(d=36,72\)).
By contraction under \(U\), across the \(2\) boundaries and \(3\) spin axes (6 terms total), the Pauli-unit symmetric quadratic forms of the 1-block internal, 2-block link, and active \(n_d\)-block boundary operators are bounded above by \(c_1=9\), \(c_2=6\), and \(c_{n_d}=6(45+22)=402\) at \(d=120\) (respectively \(c_{n_d}=6(61+22)=498\) at \(d=36,72\)).

\subsection{Stationary Kraus trial densities and three variational lines}
Trial density matrices along the open two-row strip are built from a two-column periodic MPS of virtual bond dimension \(d\in\{36,72,120\}\), alternating even-column transfers (2 physical spins, 4 labels) and odd-column transfers (2 physical spins plus left and right 4-dimensional auxiliary symbols, \(4\times16=64\) labels; Figure~\ref{fig:mps}(a)).
The 6-block window of Lemma~\ref{lem:strip-comp} serves as a common comparison frame, inside which each trial couples \(n_d\) consecutive auxiliary symbols via a real contraction \(U\) while placing the identity on the remaining \(6-n_d\) frame slots.
Specifically, the tuple \((n_d,\text{size of }U,\text{frame start \& spin offset})\) equals \((4,\,256\times240,\,(1,1))\) for \(d=36\), \((5,\,1024\times512,\,(0,2))\) for \(d=72\), and \((6,\,4096\times990,\,(0,2))\) for \(d=120\), so the 0-indexed frame start and 0-indexed spin offset inside the active \(n_d\)-window always sum to \(2\).
In the \(d=120\) trial shown in Figure~\ref{fig:mps}(b), the 6 symbols are contracted from the outer environments inward in the order \(0,1,2,5,4,3\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.82cm,y=1cm,>={Stealth[length=4.6pt,width=3.2pt]}]
 \begin{scope}[shift={(0,0)}]
  \draw[black,line width=1.1pt,->] (0.00,0.85)--(0.55,0.85);
  \node[above=1.5pt,black!80] at (0.28,0.85) {\scriptsize \(d\)};
  \draw[black,line width=1.1pt,->] (2.15,0.85)--(2.95,0.85);
  \node[above=1.5pt,black!85] at (2.55,0.85) {\scriptsize \(d\)};
  \draw[black,line width=1.1pt,->] (4.55,0.85)--(5.35,0.85);
  \node[above=1.5pt,black!80] at (4.95,0.85) {\scriptsize \(d\)};
  \draw[black,line width=1.1pt,->] (6.95,0.85)--(7.45,0.85);
  \node[right=1pt,black!70] at (7.45,0.85) {\footnotesize \(\cdots\)};
  \node[left=1pt,black!70] at (0.00,0.85) {\footnotesize \(\cdots\)};

  \filldraw[fill=black!4,draw=black,line width=.75pt,rounded corners=2.5pt]
    (0.55,0.48) rectangle (2.15,1.22);
  \node at (1.35,0.85) {\scriptsize Even col.};
  \draw[black,line width=.75pt] (1.07,0.48)--(1.07,-0.14) (1.63,0.48)--(1.63,-0.14);
  \draw[black,line width=.95pt] (1.07,-0.14)--(1.63,-0.14);
  \fill[black] (1.07,-0.14) circle(1.9pt) (1.63,-0.14) circle(1.9pt);

  \filldraw[fill=black!9,draw=black,line width=.75pt,rounded corners=2.5pt]
    (2.95,0.48) rectangle (4.55,1.22);
  \node at (3.75,0.85) {\scriptsize Odd col.};
  \foreach \xx in {3.17,3.55,3.95,4.33}{
   \draw[black,line width=.75pt] (\xx,0.48)--(\xx,-0.14);
  }
  \draw[black!65,densely dashed,line width=.7pt] (3.17,-0.14)--(3.55,-0.14) (3.95,-0.14)--(4.33,-0.14);
  \fill[black] (3.55,-0.14) circle(1.9pt) (3.95,-0.14) circle(1.9pt);
  \filldraw[draw=black,fill=white,line width=.75pt]
    (3.17-0.068,-0.14-0.068) rectangle (3.17+0.068,-0.14+0.068);
  \filldraw[draw=black,fill=white,line width=.75pt]
    (4.33-0.068,-0.14-0.068) rectangle (4.33+0.068,-0.14+0.068);

  \filldraw[fill=black!4,draw=black,line width=.75pt,rounded corners=2.5pt]
    (5.35,0.48) rectangle (6.95,1.22);
  \node at (6.15,0.85) {\scriptsize Even col.};
  \draw[black,line width=.75pt] (5.87,0.48)--(5.87,-0.14) (6.43,0.48)--(6.43,-0.14);
  \draw[black,line width=.95pt] (5.87,-0.14)--(6.43,-0.14);
  \fill[black] (5.87,-0.14) circle(1.9pt) (6.43,-0.14) circle(1.9pt);

  \draw[black!65,line width=.55pt] (0.55,1.38)--(0.55,1.50)--(4.55,1.50)--(4.55,1.38);
  \node[above=1pt,black!85] at (2.55,1.50) {\scriptsize 1 block (2 cols: 3 internal + 2 link bonds + L/R ports)};

  \fill[black] (-0.05,-0.64) circle(1.9pt);
  \node[right=3pt,black!85] at (0.00,-0.64) {\scriptsize Physical spin (dim 2)};
  \filldraw[draw=black,fill=white,line width=.75pt]
    (4.35-0.068,-0.64-0.068) rectangle (4.35+0.068,-0.64+0.068);
  \node[right=3pt,black!85] at (4.42,-0.64) {\scriptsize Aux. symbol (dim 4)};

  \node at (3.65,-1.28) {\footnotesize (a) Two-column Kraus transfer};
 \end{scope}

 \begin{scope}[shift={(9.15,0)}]
  \node[above=1pt,black!85] at (2.50,1.66) {\scriptsize 6 consecutive aux. symbols on one side (\(4^6=4096\))};
  \foreach \k/\lab in {0/{0},1/{1},2/{2},3/{3},4/{4},5/{5}}{
   \pgfmathsetmacro{\xx}{0.40+0.84*\k}
   \draw[black,line width=.7pt] (\xx,1.24)--(\xx,0.84);
   \filldraw[draw=black,fill=white,line width=.75pt]
     (\xx-0.068,1.31-0.068) rectangle (\xx+0.068,1.31+0.068);
   \node[above=2pt,black!85] at (\xx,1.37) {\scriptsize \(\lab\)};
  }
  \node[left=2pt,black!65] at (0.28,1.31) {\scriptsize \(\cdots\)};
  \node[right=2pt,black!65] at (4.72,1.31) {\scriptsize \(\cdots\)};

  \filldraw[fill=black!4,draw=black,line width=.75pt,rounded corners=2.5pt]
    (-0.72,0.32) rectangle (5.72,0.84);
  \node at (2.50,0.58) {\scriptsize Contraction \(U\) (\(4096\times 990\) at \(d=120\))};

  \draw[black,line width=1.0pt] (2.50,0.32)--(2.50,-0.10);
  \node[left=3pt,black!80] at (2.50,0.11) {\scriptsize Compressed port \((C,K_0)\)};

  \filldraw[fill=black!9,draw=black,line width=.75pt,rounded corners=2.5pt]
    (-0.72,-0.88) rectangle (5.72,-0.10);
  \node[align=center,font=\scriptsize] at (2.50,-0.49) {4096-dim boundary operators\\[-1pt]\(K_{b,a}=UK_0U^{\mathsf T},\;\; A_{b,a}=UCU^{\mathsf T}\)};

  \draw[black!75,densely dashed,line width=.8pt] (5.72,-0.49)--(6.36,-0.49);
  \fill[black] (6.43,-0.49) circle(2.1pt);
  \node[above=3.5pt,black] at (6.40,-0.46) {\scriptsize Offset 2};
  \node[below=3.5pt,black!80] at (6.40,-0.52) {\scriptsize \(S_a\)};

  \node at (2.60,-1.28) {\footnotesize (b) 6-symbol boundary coupling};
 \end{scope}
\end{tikzpicture}
\caption{Tensor structure of the stationary strip trial density and auxiliary boundary ports (note that the virtual bond dimension \(d\) is distinct from the auxiliary window length \(n_d\in\{4,5,6\}\)). (a) One-block transfer pairing an even column and an odd column at virtual dimension \(d\in\{36,72,120\}\). (b) The \(d=120\) (\(n_{120}=6\)) boundary term \(j_a(I\otimes K_{b,a}-S_a\otimes A_{b,a})\) coupling the offset-2 odd-column spin to 6 consecutive auxiliary symbols (contracted from the outer environments in the order \(0,1,2,5,4,3\)).}\label{fig:mps}
\end{figure}

To turn quantized integer transfer matrices \(\{T_i\}\) into an exact trace-preserving stationary Kraus flow, we adjoin unobserved auxiliary reset outcomes via the following completion lemma (proved in Appendix~\ref{app:strip-err}).

\begin{lemma}[Kraus reset completion of defect matrices and stationary strip bound]\label{lem:stationarize}
For real transfer matrices \(\{T_i\}\) (\(T_i\in\mathbb R^{d\times d}\)), set \(G(T)=\sum_i T_i T_i^{\mathsf T}\) and \(P(T,\rho)=\sum_i T_i^{\mathsf T}\rho T_i\).
Suppose \(\rho\) and \(\sigma=\operatorname{diag}(p_1,\dots,p_d)\) are trace-one positive diagonal matrices, \(r_u>0\) are rationals with \(r_u^2\le p_u\), and \(0\le e\le1,\ \delta\ge0\) are constants such that the absolute row sums of \(G(T)-I\) are at most \(e\) and those of \(((P(T,\rho)-\sigma)_{uv}/(r_u r_v))\) are at most \(\delta\).
Then for any amplitude factor \(s\in(0,1]\) satisfying \(s^2(1+e)\le1\) and \(s^2(1+\delta)\le1\), the defect matrices \(A=I-s^2 G(T)\succeq0\) and \(B=\sigma-s^2 P(T,\rho)\succeq0\) satisfy the input-weighted trace identity \(h=\tr(\rho A)=\tr B\ge0\), and adjoining unobserved reset outcomes \(R_{uv}=\sqrt{A}\,E_{uv}\sqrt{D}\) (\(D=B/h\) if \(h>0\), \(D=\sigma\) if \(h=0\)) to the main branch \(sT_i\) defines an exact trace-preserving single-column Kraus step mapping \(\rho\mapsto\sigma\).
Composing an even column (\(\rho\mapsto\sigma\)) with an odd column (\(\sigma\mapsto\rho\)) yields a stationary two-column block transfer whose per-column main-branch retention lower bounds \(a_i=s_i^2(1-e_i)\) multiply to \(a=a_{\mathrm{even}}a_{\mathrm{odd}}\in[0,1]\).
Suppose further that the symmetric parts of the 1-block internal, 2-block link, and active \(n_d\)-block boundary Pauli-unit operators satisfy \(H_{\mathrm{loc},j}^{\mathrm{s}}\preceq c_j I\) for \(j\in\{1,2,n_d\}\) (which holds for the compressed auxiliary ports of Section~3.2 with \((c_1,c_2)=(9,6)\) and \((n_d,c_{n_d})=(4,498),(5,498),(6,402)\) at \(d=36,72,120\)).
Embedding the active \(n_d\)-block boundary port into the 6-block frame and tracing out outer identity slots by stationarity, Lemma~\ref{lem:strip-comp} yields for every bulk accumulation point
\begin{equation}\label{eq:bridge-trial}
 \begin{aligned}
  8\mathfrak e_\eta &\le \sum_{j\in\{1,2,n_d\}}\Bigl(
  s_{\mathrm{blk}}^{2j}\tr(M_{j,0}H_{\mathrm{loc},j})+c_j(1-a^j)\Bigr),\\
  (c_1,c_2)&=(9,6),\qquad
  (n_d,c_{n_d})=
  \begin{cases}
  (4,498)&d=36,\\
  (5,498)&d=72,\\
  (6,402)&d=120 ,
  \end{cases}
 \end{aligned}
\end{equation}
where \(s_{\mathrm{blk}}=s_{\mathrm{even}}s_{\mathrm{odd}}\) is the one-block main-branch amplitude product, \(M_{j,0}\) is the unnormalized \(j\)-block physical marginal contracted solely along the main branch (prior to multiplying by \(s_{\mathrm{blk}}^{2j}\)), and \(H_{\mathrm{loc},1},H_{\mathrm{loc},2},H_{\mathrm{loc},n_d}\) denote the 1-block internal, 2-block link, and active \(n_d\)-block boundary operators.
\end{lemma}

In the \(d=120\) trial (\(n_{120}=6,\ c_6=402\)), the per-column main-branch amplitude factor is \(s=1999999999/2000000000\) with per-column retention probability at least \(1-1001/10^{12}\), so the unobserved-reset allowance \(9(1-a)+6(1-a^2)+c_{n_d}(1-a^{n_d})\) in~\eqref{eq:bridge-trial} is at most \(4871/10^9\). The corresponding reset allowances are at most \(85/10^9\) for \(d=36\) (\(n_{36}=4,\ c_4=498\)) and \(2014/10^9\) for \(d=72\) (\(n_{72}=5,\ c_5=498\)).
Summing the rounded internal contractions, the four boundary-contraction pieces per side, and the one-sided reset allowances and dividing by \(24\) yields the three exact affine lower bounds on \(10^{10}T_\eta\) in Table~\ref{tab:strip-lines}. In the \(d=72\) trial, the transverse and longitudinal channel bounds include a slack trade-off \((-5000+8000\eta)/10^{10}\ge0\) valid for \(\eta\ge 7/8\), which accounts for its stated domain \(7/8\le\eta\le1\).

\begin{table}[htbp]
\centering
\caption{Rigorous affine lower bounds on \(10^{10}T_\eta\) from stationary Kraus strip trials and their roles in the proof.}\label{tab:strip-lines}
\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rll>{\raggedright\arraybackslash}p{.40\linewidth}@{}}
\toprule
Bond dim.\ \(d\) & Lower bound on \(10^{10}T_\eta\) & Valid range & Role in this paper \\
\midrule
\(36\)  & \(2659062951+963676545\,\eta\)  & \(0\le\eta\le1\)   & Low segments 2 \& 3, and auxiliary bound \(T_\eta>1/3\) on \([7/8,1]\) \\
\(72\)  & \(2630697879+996016692\,\eta\)  & \(7/8\le\eta\le1\) & First 4 high subintervals \(\eta\in[7/8,24/25]\) \\
\(120\) & \(2556704200+1073021641\,\eta\) & \(0\le\eta\le1\)   & Remaining 7 high subintervals \(\eta\in[24/25,1]\) and \(\eta=1\) \\
\bottomrule
\end{tabular}
\end{table}

Evaluating the \(d=120\) line at \(\eta=1\) immediately gives
\[
 10^{10}T_1\ \ge\ 2556704200+1073021641\ =\ 3629725841,
\]
establishing the first inequality of~\eqref{eq:intro}.
Likewise, for \(\eta\ge 7/8\) the \(d=36\) line gives \(10^{10}T_\eta\ge 2659062951+963676545\times\frac78>10^{10}/3\), proving \(T_\eta>1/3\) across the entire high-anisotropy region \([7/8,1]\).

\section{Reflection Positivity and the Spectral Measure}\label{sec:mass}
Sections~\ref{sec:mass}--\ref{sec:local} establish the two-branch closure in the second and third lines of~\eqref{eq:intro}.
In this section we develop reflection positivity in general periodic-box limits and construct the two-sublattice matrix spectral measure together with the single-time infrared bound.
Section~\ref{sec:multi} evaluates the two- and three-time insertion remainder and contact costs via sixth-order Pauli tables on a 64-site, 81-bond lattice ball and orthogonal-block norm bounds, and Section~\ref{sec:local} combines quartic inverse-matrix majorants with the 20-block local Gram lower bound to prove Theorem~\ref{thm:order}.

Fix an anisotropy \(0\le\eta\le1\) and a spin axis \(a\in\{x,y,z\}\) with bond coupling \(j_x=j_y=1,\ j_z=\eta\).
Sections~\ref{sec:multi} and~\ref{sec:local} treat the isotropic point \(\eta=1\) (\(j_a=1\)), while Section~\ref{sec:eta} extends the framework to mixed-polarization measures across \(0\le\eta<1\).
Throughout, \(X_i=X_i^a=\varepsilon_i S_i^a\) denotes the single-site staggered physical spin, distinguished from the multi-time probe \(\ZZ_i\) (as well as from \(\bZ\) and longitudinal components), and all excitation energies \(E\ge0\) are dimensionless (in units of \(J\)).

\subsection{Reflection comparison and equal-time contacts in general periodic limits}\label{sec:refl}
Along a general periodic-box sequence \(\{(\Gamma_n,\psi_n)\}\) defining a bulk accumulation point \(\omega\), individual quotients \(\bbZ^2/\Gamma_n\) need not carry any reflection symmetry.
Rather than assuming reflection positivity on the defining sequence~\cite{dls,rp}, we transfer reflection positivity from large reflection-symmetric comparison rectangles via tilted transfer matrices and a local selection argument, obtaining lower bounds valid on all sufficiently late terms of the original sequence \(\{(\Gamma_n,\psi_n)\}\).

Fix a reflection plane \(\theta\) bisecting one class of nearest-neighbor bonds and denote the reflected site of \(i\) by \(\theta i\).
Combining spatial reflection \(\theta\) with spin time reversal defines an antilinear map \(\Theta\) that preserves operator product order and maps \(\Theta S_i^a=-S_{\theta i}^a\).
Because bond reflection exchanges the two sublattices (\(\varepsilon_{\theta i}=-\varepsilon_i\)), staggered spins satisfy \(\Theta X_i=X_{\theta i}\).
Indexing each seam bond \(e\) crossing \(\theta\) together with a spin axis by \(b\) and writing \(s_b\) for the left-endpoint spin, the seam interaction \(+j_b S_i^a S_{\theta i}^a\) takes the negative reflection-square form \(-j_b s_b\Theta s_b\) (only components with \(j_b>0\) are expanded across the seam).

On a finite periodic quotient \(\Gamma_n\) with normalized ground vector \(\psi_n\) and excitation operator \(L_n=(H_\eta-E_{0,n}I)/J\succeq0\), define the imaginary-time-ordered correlation for \(t_1\le\cdots\le t_m\) by
\[
 \mathcal S_n(O_m,t_m;\ldots;O_1,t_1)=
 \br{\psi_n,O_m e^{-(t_m-t_{m-1})L_n}\cdots e^{-(t_2-t_1)L_n}O_1\psi_n}.
\]
Test sources supported on the left half-plane and the seam are formulated as compatible piecewise-constant schedules \(F\) of steps \((\Delta t_\ell,\mathcal E_\ell)\) (\(\Delta t_\ell\ge0\)) on a finite auxiliary register \(Q\) equipped with a grading \(d\colon Q\to\mathbb N\) (\tagname{Temporal/Choi.lean}, \tagname{Temporal/Sources.lean}, \tagname{BulkRP/Target.lean}).
At each step, a graded source specifies ordinary left-half-plane operators \(O_{a_i,b_i}\) (including left seam endpoints \(s_s\)) and finitely supported complex open-mark amplitudes \(u_s(a_i,b_i)\in\mathbb C\) coupled to the anisotropic seam operators \(B_s=\sqrt{j_s}\,s_s\) across \(\theta\), advancing strictly along the grading (\(d(a_i)>d(b_i)\) from input \(b_i\) to output \(a_i\) on every nonzero transition) with uniformly bounded spatial support \(F_0\subset\bbZ^2\) so that the local step matrices factor into folded left--right bridge blocks on comparison rectangles of sufficiently large period.
Writing \([A,B]_{\mathrm{br}}=A\otimes\overline B\) (with entrywise complex conjugation on the right factor so that \([A,A]_{\mathrm{br}}\) is completely positive), the folded two-history off-diagonal event block from input \(b=(b_1,b_2)\) to output \(a=(a_1,a_2)\) is
\[
 \begin{aligned}
 W_{a,b}={}&\mathbf 1_{a_2=b_2}\Bigl([O_{a_1,b_1},I]_{\mathrm{br}}+\sum_s u_s(a_1,b_1)[I,B_s]_{\mathrm{br}}\Bigr)\\
 &+\mathbf 1_{a_1=b_1}\Bigl([I,O_{a_2,b_2}]_{\mathrm{br}}+\sum_s \overline{u_s(a_2,b_2)}[B_s,I]_{\mathrm{br}}\Bigr)
 +\sum_s u_s(a_1,b_1)\overline{u_s(a_2,b_2)}\,I.
 \end{aligned}
\]
Combining this event generator with free evolution and contracting against terminal register weights \((\mathrm{out}_{a_1}\mathrm{inp}_{b_1})\overline{(\mathrm{out}_{a_2}\mathrm{inp}_{b_2})}\) defines the complex form \(\mathcal B_n(F,F)\) on \(\Gamma_n\) (sesquilinear on the linear space of formal history combinations), of which we use the real diagonal value \(\operatorname{Re}\mathcal B_n(F,F)\).
For schedules assigning distinct time cells of width \(\Delta t_\ell>0\) with open-mark amplitudes scaled by \(1/\sqrt{j_s}\), grading nilpotency expands each step into single-history insertions and equal-cell left--right seam contractions carrying contact weight \(1/j_s\) (representing \(\delta(t-u)/j_s\) in the continuum limit; Figure~\ref{fig:pairs}).

\begin{lemma}[Boundary reflection positivity in general periodic limits]\label{lem:reflection}
First, for every local operator \(A\) supported in the open left half-plane, static reflection positivity \(\operatorname{Re}\omega(A\,\Theta A)\ge0\) holds in every bulk accumulation point \(\omega\).
Second, for every compatible finite schedule \(F\) of piecewise-constant sources in a graded finite auxiliary register (with input and output register vectors) and every tolerance \(\varepsilon>0\), there exists an index \(n_0\) along the original periodic-box ground-state sequence \(\{(\Gamma_n,\psi_n)\}\) converging to \(\omega\) such that for all \(n\ge n_0\),
\[
 \operatorname{Re}\mathcal B_n(F,F)\ \ge\ -\varepsilon
\]
(without passing to time- or tolerance-dependent subsequences).
Moreover, at any fixed time window \((0,U]\) and positive frequency \(\nu>0\), uniform two-variable commutator bounds control the discretization difference between continuous weight integrals (including the polynomial weights \(w(s),v(s)\) of Section~\ref{sec:multi} and cosine/sine wave packets) and a sufficiently fine compatible mesh on \((-1,U+1]\) fixed prior to taking \(\ell(\Gamma_n)\to\infty\), so the \(\liminf_{n\to\infty}\) positivity transfers directly to the continuum-weight windowed responses.
\end{lemma}
\begin{proof}[Proof sketch]
Fix a schedule duration \(L_{\mathrm{sch}}>0\) and control stencil radius \(N\) generating a reflection-symmetric self-adjoint local polynomial \(C\) of spatial support radius \(s_C=\max_{x\in\operatorname{supp}C}\|x\|_\infty\), fix a copy-separation period \(m\) large enough that \(2s_C<m\) and every radius-\(N\) control stencil lifts injectively (\(|\mathrm{Coord}_m|=2m^2\) cells), and take comparison rectangles of period \(n\) divisible by \(m\), tiling \(|R|=(n/m)^2\) separated translates \(C_r\) on the interior-safe fiber \((s_C,s_C)\) across \(|P_n|=|\mathrm{Coord}_m|\cdot|R|\) cells.
Tilting the transfer exponent to \(A(t)=-L_{\mathrm{sch}} t H_\eta+t^{2k+1}\sum_{r\in R}C_r\), inclusion--exclusion over single-event deletions and iterated Schwarz bounds control the compensated ratio \(T(t)e^{-A(t)}\) and its inverse within \(\exp(O(|P_n|(t/r)^{2k+2}))\).
When positivity of the history sum yields a unit vector \(v\) in the dominant right singular subspace of \(T(t)\neq0\) satisfying \(\br{v,\sum_{r\in R}C_r v}\le |R|b\), dividing by \(|R|=(n/m)^2\) as \(n\to\infty\) (\(m\mid n\)) at fixed \(m\) and \(0<t<r\), and then dividing by the selection strength \(t^{2k+1}\), gives \(\operatorname{Re}\omega(C)-b\le |\mathrm{Coord}_m|\cdot 24t/r^{2k+2}\); sending \(t\downarrow0\) yields \(\operatorname{Re}\omega(C)\le b\) without assuming simplicity of the top singular value.

For marked multi-time tests, only the measured copy retains the full physical seam interaction while the local auxiliary-register generator \(L_W X=[-H_\eta,X]+WX\) (step \(h_{\mathrm{step}}=2L_{\mathrm{sch}} t\), at most 6 incident bonds per occupied cell, obeying \(\|L_W^j X\|\le C_{W,X}j!\,[2(12+\mathrm{cost}(W))]^j\)) is approximated within \(\delta>0\) by a single common short-time Euler local polynomial \(B\) (two-history terminal weight \(\ell^1\) budget \(\mathcal L\)) on both the comparison rectangles and the original periodic boxes \(\Gamma_n\).
Setting \(C=-(B+B^\dagger)\) and \(b=2\mathcal L\delta\) yields \(\operatorname{Re}\omega(B)\ge-\mathcal L\delta\); because exact finite-dimensional matrix exponentials \(e^{-tL_n}\) on \(\Gamma_n\) are invariant under time-grid subdivision at fixed volume, combining this lower bound with the same \(\mathcal L\delta\) approximation on \(\Gamma_n\) and convergence of local expectations to \(\omega\) yields \(\operatorname{Re}\mathcal B_n(F,F)\ge-\varepsilon\) for all sufficiently late \(n\).
To pass to continuous weight integrals over center times in \((0,U]\), we fix the target tolerance first, select a sufficiently fine \((M+1)\)-bin compatible mesh on \((-1,U+1]\) using uniform two-variable finite-volume commutator bounds, apply eventual positivity to that fixed mesh, and cancel inverse cell widths via translation invariance for single contacts and volume-preserving coordinate changes for double and triple contacts (including all 15 contributions from the nine order-preserving position pairs of two triple marks); full details are given in Appendix~\ref{app:records}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.92cm,y=.92cm,>={Stealth[length=4.8pt,width=3.4pt]}]
 \begin{scope}[shift={(0,0)}]
  \draw[black!60,line width=.65pt,->] (0,1)--(3.65,1);
  \draw[black!60,line width=.65pt,->] (0,0)--(3.65,0);
  \node[left=2pt,black!80] at (0,1) {\footnotesize \(F\)};
  \node[left=2pt,black!80] at (0,0) {\footnotesize \(\Theta F\)};
  \fill[black] (0.78,1) circle(2.2pt) node[above=3pt]{\footnotesize \(b\)};
  \fill[black] (1.28,0) circle(2.2pt) node[below=3pt]{\footnotesize \(b\)};
  \fill[black] (2.28,1) circle(2.2pt) node[above=3pt]{\footnotesize \(c\)};
  \fill[black] (2.86,0) circle(2.2pt) node[below=3pt]{\footnotesize \(c\)};
  \node[below] at (1.82,-.55) {\footnotesize 0 pairs (empty matching)};
 \end{scope}
 \begin{scope}[shift={(4.9,0)}]
  \draw[black!60,line width=.65pt,->] (0,1)--(3.65,1);
  \draw[black!60,line width=.65pt,->] (0,0)--(3.65,0);
  \draw[black,densely dashed,line width=.9pt] (1.03,0)--(1.03,1);
  \filldraw[draw=black,fill=white,line width=.75pt] (1.03,1) circle(2.2pt) node[above=3pt]{\footnotesize \(b\)};
  \filldraw[draw=black,fill=white,line width=.75pt] (1.03,0) circle(2.2pt) node[below=3pt]{\footnotesize \(b\)};
  \fill[black] (2.28,1) circle(2.2pt) node[above=3pt]{\footnotesize \(c\)};
  \fill[black] (2.86,0) circle(2.2pt) node[below=3pt]{\footnotesize \(c\)};
  \node[below] at (1.82,-.55) {\footnotesize 1-pair contact};
 \end{scope}
 \begin{scope}[shift={(9.8,0)}]
  \draw[black!60,line width=.65pt,->] (0,1)--(3.65,1);
  \draw[black!60,line width=.65pt,->] (0,0)--(3.65,0);
  \draw[black,densely dashed,line width=.9pt] (1.03,0)--(1.03,1) (2.57,0)--(2.57,1);
  \filldraw[draw=black,fill=white,line width=.75pt] (1.03,1) circle(2.2pt) node[above=3pt]{\footnotesize \(b\)};
  \filldraw[draw=black,fill=white,line width=.75pt] (1.03,0) circle(2.2pt) node[below=3pt]{\footnotesize \(b\)};
  \filldraw[draw=black,fill=white,line width=.75pt] (2.57,1) circle(2.2pt) node[above=3pt]{\footnotesize \(c\)};
  \filldraw[draw=black,fill=white,line width=.75pt] (2.57,0) circle(2.2pt) node[below=3pt]{\footnotesize \(c\)};
  \node[below] at (1.82,-.55) {\footnotesize 2-pair contact};
 \end{scope}
 \node[right=1pt,black!70] at (13.45,1) {\scriptsize time};
\end{tikzpicture}
\caption{Order-preserving partial matchings of boundary open marks along imaginary time for the left schedule \(F\) (top) and its reflection \(\Theta F\) (bottom). Filled circles remain at independent imaginary times; dashed open circles represent simultaneous two-history generator contacts in a common time cell, converging after cell-width cancellation to continuum equal-time contact weights \(1/j_b\).}\label{fig:pairs}
\end{figure}

\subsection{Finite-volume two-sublattice spectral measure and elastic atom}
We construct the spectral measure directly as a weak limit of finite-volume joint spectral laws along \(\{(\Gamma_n,\psi_n)\}\), without invoking any infinite-volume operator representation space.
On each periodic quotient \(\Gamma_n\), pairing the Fourier modes of the origin-cell staggered spin vectors \(X\psi_n=(X_{0,A}\psi_n,X_{0,B}\psi_n)\) and marked probe vectors \(\ZZ\psi_n=(\ZZ_{0,A}\psi_n,\ZZ_{0,B}\psi_n)\) of Section~\ref{sec:multi} across the spectral projections of \(L_n\succeq0\) at discrete reciprocal momenta \(k\) (Bloch phases \(u=k\cdot e_1,\ v=k\cdot e_2\)) and mapping eigenvalues \(E\ge0\) into \(r=E/(1+E)\in[0,1)\) on a common compactified space defines a joint \(4\times4\) positive-semidefinite block matrix measure
\[
 \begin{pmatrix}\dd M_{XX}^{(n)}(k,E)&\dd M_{X\ZZ}^{(n)}(k,E)\\ \dd M_{\ZZ X}^{(n)}(k,E)&\dd M_{\ZZ\ZZ}^{(n)}(k,E)\end{pmatrix}\ \succeq\ 0
\]
(whose \(D_6\)-orbit average is extracted along a common weakly convergent subsequence; whereas the compactified endpoint \(r=1\) can carry mass on the bounded \(\ZZ\ZZ\) block, uniform boundedness of the sixth spin moment \(\frac12\tr\int E^6\dd M_{XX}^{(n)}\le 131\,220\) controls all moments of the \(XX\) block through fifth order on \(0\le E<\infty\), while the mixed \(X\ZZ\) and \(\ZZ X\) blocks are retained in the joint weak limit and paired against bounded joint test functions, including positive-frequency kernels and the smoothing quadratic form \(|\zeta(k)|^8\|\ZZ-BX\|^2\), without requiring convergence of unbounded mixed moments, and positive semidefiniteness excludes an unweighted mixed atom at \(r=1\) once the \(XX\) mass at \(r=1\) vanishes).
Thus the \(2\times2\) positive-energy spectral measure \(\dd M(Y)\) of any linear combination \(Y\) of \(X\) and \(\ZZ\) (such as \(V=B^{-1}\ZZ-X\)) is well defined with all cross terms retained; when no argument is written, \(\dd M(k,E):=\dd M_{XX}(k,E)\) denotes the principal \(2\times2\) \(D_6\)-averaged spin block, whose total trace mass \(\frac12\tr\int_{k,\,E\ge0}\dd M(k,E)\) equals \((S_i^a)^2=1/4\).

Furthermore, in proving the order bounds we average the finite-volume observables and spectral laws over the 12 operations of the hexagonal point group \(D_6\) without assuming point-group invariance of \(\omega\).
Through the semidirect product with unit-cell translations, each \(D_6\) operation acts on site labels by a unimodular linear map on \(\bbZ^2\) plus a bounded sublattice-dependent offset, \((r,b)\mapsto(M_g r+t_{g,b},\pi_g(b))\), either preserving or exchanging the two sublattices (flipping the staggered sign at most globally); hence F\o lner-limit boundary differences vanish and both \(\bX\) and \(T_\eta\) are preserved identically under \(D_6\)-averaging.

\begin{lemma}[Separation of the elastic atom and positive-energy measure]\label{lem:zero}
Suppose \(j_a>0\). The zero-energy part \(E=0\) of the limiting spectral measure \(\dd M(k,E)\) is supported solely at the Dirac atom \(\delta_0(\dd k)\) at \(k=0\), and satisfies
\begin{equation}\label{eq:zero}
 \dd M(k,\{0\})=b_a\begin{pmatrix}1&1\\1&1\end{pmatrix}\delta_0(\dd k),
 \qquad
 \frac12\int_{k,\,E>0}\tr\dd M(k,E)=\frac14-b_a.
\end{equation}
On the remaining positive-energy domain \(0<E<\infty\), disintegration with respect to the sum of normalized Brillouin-zone Haar measure \(\dd k\) and the momentum marginal expresses the odd moments \(E^1,E^3,E^5\) and all positive-frequency resolvents via densities absolutely continuous with respect to \(\dd k\).
\end{lemma}
\begin{proof}
For any nearest-neighbor bond \(\langle ij\rangle\), the difference \(O_{ij}=X_i-X_j\) satisfies \(\Theta O_{ij}=-O_{ij}\) across the bond-bisecting mirror \(\theta\).
Applying Lemma~\ref{lem:reflection} to a constant-weight probe over a time window of length \(U>0\) and passing to the thermodynamic limit gives only the seam contact \(U/j_a\), whence \(U^2\mu_{ij}(\{0\})\le U/j_a\).
Sending \(U\to\infty\) and using lattice connectivity shows that the zero-energy part is translation invariant (\(k=0\)) and equal on both sublattices.
Meanwhile, the real-space coefficients of the first moment \(\int_{E>0}E\,\dd M(k,E)\) on the \(X\) block are the local double commutators \(\frac12\overline\omega([X_i,[H_\eta,X_j]])\) (vanishing beyond distance \(1\)), giving a trigonometric polynomial density with respect to normalized Brillouin-zone Haar measure \(\dd k\); hence for every Haar-null set \(N\) and every \(m\ge1\), \(M(N\times[1/m,\infty))\le m\int_{N\times(0,\infty)}E\,\dd M=0\), proving by countable union (\(m\to\infty\)) that \(\dd M\) on \(E>0\) is absolutely continuous in \(k\) with respect to \(\dd k\) (in particular carrying no mass at \(k=0\)).
Thus the \((k=0,E=0)\) atom equals \(b_a\) from~\eqref{eq:mass}, proving~\eqref{eq:zero}; on general joint blocks, dropping singular components of the disintegration reference measure by positivity preserves upper bounds on positive-frequency resolvent and smoothing integrals.
\end{proof}

\subsection{Real symmetric two-sublattice basis and single-time infrared bound}
In Bloch phases \(u=k\cdot e_1,\ v=k\cdot e_2\), the nearest-neighbor averaging operator \(G\) (\((Gf)_i=\frac13\sum_{j\sim i}f_j\)) and graph Laplacian \(\Delta(k)\) take the form
\[
 G(k)=\begin{pmatrix}0&\zeta(k)\\\overline{\zeta(k)}&0\end{pmatrix},\qquad
 \zeta(k)=\frac{1+e^{-\ii u}+e^{-\ii v}}{3},\qquad
 \Delta(k)=3\bigl(I-G(k)\bigr),
\]
with \(|\zeta(k)|<1\) and \(\Delta(k)\) invertible for all \(k\ne0\).
For each \(D_6\)-symmetric displacement orbit \(O_r\) starting at \(A_0\) (symmetrized also under \(q\mapsto -q\) on the same sublattice), let \(H_r(k)=|O_r|^{-1}\sum_{q\in O_r}e^{\ii(q_1 u+q_2 v)}\) and associate \(G_r(k)=H_r(k)I\) to same-sublattice orbits and the off-diagonal Hermitian matrix with upper-right entry \(H_r(k)\) to opposite-sublattice orbits.
Conjugating by the unitary matrix \(U_{\mathrm{B}}=\frac{1}{\sqrt2}\begin{pmatrix}1&\ii\\1&-\ii\end{pmatrix}\) leaves \(U_{\mathrm{B}}^*G_r(k)U_{\mathrm{B}}=H_r(k)I\) on same-sublattice orbits and transforms opposite-sublattice orbits into \(2\times2\) real symmetric matrices,
\begin{equation}\label{eq:real-basis}
 U_{\mathrm{B}}^*G_r(k)U_{\mathrm{B}}=\begin{pmatrix}\operatorname{Re}H_r(k)&\operatorname{Im}H_r(k)\\ \operatorname{Im}H_r(k)&-\operatorname{Re}H_r(k)\end{pmatrix},
\end{equation}
mapping the matrix factor of the elastic atom in~\eqref{eq:zero} to \(b_a\begin{pmatrix}2&0\\0&0\end{pmatrix}\) and \(\Delta(k)^{-1}\) to
\[
 U_{\mathrm{B}}^*\Delta(k)^{-1}U_{\mathrm{B}}=\frac{1}{3(1-|\zeta(k)|^2)}
 \begin{pmatrix}1+\operatorname{Re}\zeta(k)&\operatorname{Im}\zeta(k)\\ \operatorname{Im}\zeta(k)&1-\operatorname{Re}\zeta(k)\end{pmatrix}.
\]
Summing conjugate wave packets across the 12 \(D_6\) sectors reduces Brillouin-zone integrals to the fundamental right triangle \(0\le y\le x\le1\) with phases \(u=\pi(x+y/3),\ v=\pi(x-y/3)\) and normalized Lebesgue measure \(2\dd x\dd y\).

When \(j_a>0\), applying Lemma~\ref{lem:reflection} to cosine and sine temporal packets over center times in \((0,U]\) at fixed \(\nu>0\), taking \(\ell(\Gamma_n)\to\infty\) first, and dividing by \(2U\) as \(U\to\infty\) yields the half-space reflection inequality with seam contact \(R_\nu(\partial w,\partial(\theta^\star w))+\frac{1}{2j_a}\sum_{e\in\mathrm{seam}}w_e^2\ge0\) for the positive-energy resolvent kernel \(R_\nu=\int_{E>0}\frac{E}{E^2+\nu^2}\dd M\) and discrete divergence \(\partial\) (\(+1\) on \(A\), \(-1\) on \(B\), \(\partial\partial^*=\Delta\)) on directed real edge fields \(w\) supported in the closed left half-plane.
The three-direction edge-duplication lemma (Appendix~\ref{app:edge-dup}) extends this to \(R_\nu(\partial d,\partial d)\le\|d\|_2^2/(2j_a)\) for all finitely supported edge fields \(d\), and the monotone limit \(\nu\downarrow0\) gives the single-time infrared bound for almost every \(k\neq0\):
\begin{equation}\label{eq:ir}
 M_{-1}(k)\preceq \frac{1}{2j_a}\Delta(k)^{-1}.
\end{equation}
For \(0<\eta\le1\), convexly combining transverse weight \(1-p\) and longitudinal weight \(p\) (\(0\le p\le1\)) along a common subsequence yields the static factor \(a(\eta,p)=1-p+p/\eta\) (and factor \(1\) using the transverse component alone at \(\eta=0,p=0\)).

\section{Multi-Time Insertions and Degree-Six Orthogonal-Block Bounds}\label{sec:multi}
\subsection{Two- and three-time probes with rational weights}
Through Section~\ref{sec:local} we work at the isotropic point \(\eta=1\) (\(j_a=1\)).
Fixing an even cyclic permutation \((a,b,c)\) of \((x,y,z)\), define the maximum temporal width \(h\), linear polynomial weights \(w(s),v(s)\), and one-mark weight \(x_0\) by
\begin{equation}\label{eq:temporal-weights}
 h=\frac{89}{200},\qquad
 w(s)=\frac{11}{25}\Bigl(1-\frac{89}{50}s\Bigr),\qquad
 v(s)=\frac{39}{100}\Bigl(1-\frac{87}{50}s\Bigr),\qquad
 x_0=1-\int_0^h w(s)\dd s.
\end{equation}
Both \(w(s)\ge0\) and \(v(s)\ge0\) on \([0,h]\), so all moments \(\mu_j=\int_0^h s^j w(s)\dd s\) and \(V_j=\int_0^h s^{j+1}v(s)\dd s\) are exact positive rationals.

Centering outer endpoints around imaginary time \(\tau\) as \(S_\pm^d=S_i^d[\tau\pm s/2]\) (\(s\in[0,h]\)), we combine the antisymmetric two-time product \(P_i[\tau,s]=-\ii\varepsilon_i(S_+^b S_-^c-S_+^c S_-^b)\) against \(w(s)\dd s\) with the three-time products \(Q_{id}[\tau,s,u']=-\varepsilon_i S_+^d S_i^a[\tau+u']S_-^d\) (\(d\in\{x,y,z\}\), \(u'=u-s/2\in(-s/2,s/2)\)) against \(v(s)\dd s\dd u\) to form the multi-time probe
\[
 \ZZ_i[\tau]=x_0 X_i[\tau]+\int_0^h w(s)P_i[\tau,s]\dd s
 +\sum_{d\in\{x,y,z\}}\int_0^h\!\int_0^s v(s)\,Q_{id}[\tau,s,u-\tfrac s2]\,\dd u\dd s.
\]
As \(s\to0\), \(P_i\to X_i\) and \(\sum_d Q_{id}\to\frac14 X_i\), while the first-order Taylor terms of \(e^{\pm s\ad_H/2}\) (after middle-time averaging on \(Q_{id}\)) evaluate to \(P_{i,1}=-\frac12\sum_{j\sim i}X_j=-\frac32(GX)_i\) and \(\sum_d Q_{id,1}=-\frac14\sum_{j\sim i}X_j=-\frac34(GX)_i\), producing a spatial filter in \(G\).

\subsection{Parametrized contact bounds and temporal-window overlap}
In bounding the positive-frequency response of \(\ZZ\), we keep the seam contact cost, time-ordering overlap cost, and sixth-order truncation remainder strictly separated (\tagname{Temporal/Response.lean}, \tagname{Temporal/MergedGradient.lean}, \tagname{Temporal/MarkedGradient.lean}).
Let \(K_{\mathrm{b}}\ge 73/200\) be an upper-bound parameter for \(T_1\).
Whenever an accumulation point \(\omega\) satisfies \(T_1\le K_{\mathrm{b}}\), all sufficiently late periodic boxes converging to \(\omega\) have bond-energy gain at most \(K_{\mathrm{b}}+\varepsilon\) for any \(\varepsilon>0\), and at fixed \(\nu>0\) we extract a subsequence along which the \(D_6\)-averaged finite-volume marked resolvent \(K_\nu^{(n)}\) converges entrywise to \(K_\nu\) (bounded quadratically via its finite commutator row sum).
For center times integrated over \((0,U]\) (\(U\ge h\), normalized by \(2U\)), denote by \(J_U^{(n)}\) the time-ordered windowed response and by \(A_U^{(n)}\) the ordinary-product windowed response on \(\Gamma_n\).
Fix any finite site set \(F\) and take \(n\) sufficiently large that \(\min_{g\in D_6}\ell(\Gamma_n^g)>12\) and \(F\) embeds injectively into every \(D_6\)-oriented quotient \(\Gamma_n^g\) of \(\Gamma_n\) (\tagname{Temporal/MeanRows.lean}); spectral tapering bounds the window-endpoint difference between the ordinary windowed response and the resolvent while commutator row sums bound the difference between time-ordered and ordinary products:
\[
 \bigl|A_U^{(n)}(i,j)-K_\nu^{(n)}(i,j)\bigr|\ \le\ \frac{8}{U\nu^2},\qquad
 \sum_{j\in F}\bigl|J_U^{(n)}(i,j)-A_U^{(n)}(i,j)\bigr|\ \le\ \mathrm{overlap}.
\]
Fixing a sufficiently fine compatible mesh on \((-1,U+1]\) first at each tolerance before sending \(\ell(\Gamma_n)\to\infty\) (Lemma~\ref{lem:reflection}) and then passing along the ordered filter (\(\ell(\Gamma_n)\to\infty\), then \(U\to\infty\), \tagname{Temporal/Iterated.lean}, \tagname{Temporal/MergeLimit.lean}) at fixed \(\nu>0\) extracts a \(D_6\)-invariant time-ordered limit kernel \(J_\nu\) satisfying the half-space reflection inequality with seam contact \(J_\nu(\partial w,\partial(\theta^\star w))+\frac12(\kappa(K_{\mathrm{b}})+83\nu)\sum_{e\in\mathrm{seam}}w_e^2\ge0\).
Applying three-direction edge duplication (Appendix~\ref{app:edge-dup}) to \(J_\nu\) yields \(\br{\partial d,J_\nu\partial d}\le\frac12(\kappa(K_{\mathrm{b}})+83\nu)\|d\|_2^2\), and adding back the \(U\to\infty\) row-sum bound \(\sum_j|J_\nu(i,j)-K_\nu(i,j)|\le\mathrm{overlap}\) (since \(8/(U\nu^2)\to0\)) yields the marked positive-frequency kernel bound for all finitely supported real edge fields \(d\):
\begin{equation}\label{eq:marked-grad}
 \br{\partial d,K_\nu\partial d}\ \le\ \tfrac12\bigl(\kappa(K_{\mathrm{b}})+83\nu\bigr)\|d\|_2^2
 +\mathrm{overlap}\,\|\partial d\|_2^2
\end{equation}
(crucially, \(\nu\downarrow0\) is never taken before \(U\to\infty\)).
Here \(\kappa(K_{\mathrm{b}})\) is a degree-five upper-bound polynomial in \(K_{\mathrm{b}}\) combining the fifth-order Taylor lower bound for the negative \((X,Q)\) cross contact with the \((P,P)\) pair contact, mixed contacts, and upper bounds on all 1-, 2-, and 3-pair \((Q,Q)\) contacts, while \(\mathrm{overlap}\) is an exact polynomial integral bounding spatial commutator row sums in the time-ordered overlap zone \(0\le\tau\le(s+s')/2\) (explicit formulas for both appear in Appendix~\ref{app:multi-cost}).
In Section~\ref{sec:local} we specialize \(K_{\mathrm{b}}\) only to \(K_{\mathrm{b}}=73/200\) or the universal four-site star bound \(K_{\mathrm{b}}=5/12\), requiring no auxiliary preliminary local certificate.

\subsection{Degree-six Pauli expansion on the 64-site ball and orthogonal-block norms}
Expanding operator products around the center time in Taylor series of \(D=\ad_H\), we verify all coefficients of degrees \(0\) through \(6\) in exact integer arithmetic.
Single Pauli evolutions \(e^{sD/2}\sigma_i^a\), two-mark products, and three-mark products averaged uniformly over the middle time in \([-s/2,s/2]\) (which kills odd middle powers and inserts \(1/(2m+1)\) at even middle degree \(2m\)) are represented as signed integer Pauli-word tables over common denominators \(D_n=4^n n!\), \(4D_n\), and \(8D_n(n+1)!\).
Executing the expansion without boundary wraparound on a 64-site, 81-bond lattice ball (which embeds injectively into every quotient with \(\ell(\Gamma)>12\)) and summing signed integer weights yields the certified rational \(\ell^1\) coefficient upper bounds in Table~\ref{tab:pauli6}.

\begin{table}[htbp]
\centering
\caption{Exact \(\ell^1\) Pauli-coefficient upper bounds verified on the 64-site, 81-bond ball for degrees \(0\le n\le6\), together with single-Pauli (\(2S^a=\sigma^a\)) operator-norm bounds from orthogonal-block decomposition (single-spin \(S^a\) norm bounds carry an extra factor \(1/2\)).}\label{tab:pauli6}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
Degree \(n\) & \(0\) & \(1\) & \(2\) & \(3\) & \(4\) & \(5\) & \(6\) \\
\midrule
Single-Pauli \(\ell^1\) bound & \(1\) & \(3/2\) & \(15/8\) & \(13/8\) & \(89/64\) & \(10891/10240\) & \(12209/15360\) \\
Two-mark \(\ell^1\) sum & \(1/2\) & \(3/4\) & \(15/8\) & \(3/2\) & \(1187/512\) & \(831/512\) & \(75163/40960\) \\
Three-mark \(\ell^1\) sum & \(1/8\) & \(3/8\) & \(23/32\) & \(11/16\) & \(2231/2560\) & \(2207/3072\) & \(4882123/6881280\) \\
Single-Pauli block norm & \(1\) & \(27/25\) & \(9/8\) & \(3/4\) & \(11/20\) & \(43/100\) & \(1/3\) \\
\bottomrule
\end{tabular}
\end{table}

To bound Hilbert-space operator norms far more tightly than naive triangle-inequality \(\ell^1\) sums, we partition each expansion table into disjoint blocks of mutually orthogonal Pauli words: whenever two real-basis Pauli words \(U,V\) satisfy \((U^\dagger V)^2=-I\), one has \(\operatorname{Re}\br{U\psi,V\psi}=0\) for every complex vector \(\psi\).
Verifying disjointness and full row coverage via bitmasks, bounding each block norm by an upward rational ceiling of the Euclidean root-sum-of-squares, and applying the triangle inequality only across blocks compresses the single-Pauli degree 1--6 operator norms to \(27/25,\,9/8,\,3/4,\,11/20,\,43/100,\,1/3\) (halved for \(S^a\)), while compressing the degree-6 two-mark norm from \(75163/40960\approx 1.835\) to \(15/16=0.9375\) and the degree-6 three-mark norm from \(4882123/6881280\approx 0.709\) to \(19/50=0.38\).

For all \(n\ge0\) (applied below for \(n\ge6\)), the connected-cover recurrence on any periodic quotient bounds the formal \(\ell^1\) coefficient sum \(A_n\): any nonzero degree-\(n\) word has a connected cover of at most \(n+1\) sites containing the origin, adjoining a neighbor on a graph of maximum degree \(3\) adds at most \(2\) new incident bonds, and at most two of the three bond colors yield nonzero commutators, giving
\[
 A_{n+1}\ \le\ \frac{2n+3}{2n+2}\,A_n
\]
on every periodic quotient.
Whenever \(\ell(\Gamma)>12\), the 64-site ball embeds without wraparound and anchors the base step at the certified \(\ell^1\) upper bound \(A_6\le 12209/15360\) from Table~\ref{tab:pauli6} (\tagname{Pauli/Checked/SpinX6.lean}, \tagname{Pauli/SpinBound.lean}, rather than the smaller operator-norm bound \(1/3\)).
Thus for \(n\ge6\), single-Pauli \(\ell^1\) mass is bounded by a geometric series of ratio \(15/14\) starting at \(12209/15360\) (\(\frac{15}{14}h=\frac{267}{560}<1\)), and higher-order two- and three-mark terms are bounded by Cauchy products combining the sharpened low-degree operator norms with the geometric tail.

\subsection{Fifth-order local decomposition and separated temporal fees}
In the center-time expansion of \(\ZZ_i\), terms of degrees \(0\) through \(5\) are retained as explicit local operators, while the exact degree-6 tables control the operator norm of the tail \(\mathcal E_i\) of degree \(\ge6\).
Writing \(P_{i,n},Q_{i,n}\) for the \(n\)th Taylor terms of the two- and three-mark probes (\(P_{i,0}=X_i,\ P_{i,1}=-\frac32(GX)_i,\ Q_{i,0}=\frac14 X_i,\ Q_{i,1}=-\frac34(GX)_i\)) and introducing the shift \(\delta_{\mathrm{shift}}=13/20000\), we have the exact sitewise identity \(\ZZ_i=(BX)_i+R_i+U_i+\mathcal E_i\), where the positive spatial filter \(B\) commuting with \(G\), the low-order residual \(R_i\) (degree \(\le3\)), and the degree-4,5 residual \(U_i\) are
\begin{equation}\label{eq:filter-B}
 \begin{aligned}
  B&=b_{\mathrm{fil}} I+d_{\mathrm{f}}\Delta
   =\Bigl(1+\tfrac{3}{20}\mu_2+\tfrac14 V_0+\tfrac{13}{20000}\Bigr)I-3d_{\mathrm{f}}G,\qquad
  d_{\mathrm{f}}=\tfrac12\Bigl(\mu_1-\tfrac23\mu_2\Bigr)+\tfrac14 V_1>0,\\
  R_i&=\mu_2\Bigl(P_{i,2}-\tfrac{3}{20}P_{i,0}+\tfrac23 P_{i,1}\Bigr)
      +\mu_3 P_{i,3}+V_2 Q_{i,2}+V_3 Q_{i,3}-\tfrac{13}{20000}P_{i,0},\\
  U_i&=\mu_4 P_{i,4}+V_4 Q_{i,4}+\mu_5 P_{i,5}+V_5 Q_{i,5},
 \end{aligned}
\end{equation}
with filter floor
\[
 b_{\mathrm{fil}}=1+\tfrac{3}{20}\mu_2+\tfrac14 V_0+\tfrac{13}{20000}-3d_{\mathrm{f}}
 =\frac{1875669932327921}{1920000000000000}>0.
\]
Using the degree-6 orthogonal-block bounds \(15/16\) and \(19/50\) together with the Cauchy tail series for \(n\ge7\), the remainder \(\mathcal E_i=\sum_{n\ge6}(\mu_n P_{i,n}+V_n Q_{i,n})\) satisfies the uniform Hilbert-space operator-norm bound
\[
 \|\mathcal E_i\|\ \le\ e_{\mathrm{rem}}\ \le\ \frac{223}{10^6}
\]
on every finite periodic box with \(\ell(\Gamma)>12\).

Let \(\mathcal R\) denote the near-\(\Gamma\) cell region \(x\le 1/8\) inside the fundamental triangle \(0\le y\le x\le1\) (on which \(|\zeta(k)|^2\ge 1-3/8^2\)).
On \(\mathcal R\) we apply \(B^{-1}\) (\(\|B^{-1}\|\le 1/b_{\mathrm{fil}}\)) to set \(X'=B^{-1}\ZZ=X+V\) with \(V=B^{-1}(R+U+\mathcal E)\), whereas outside \(\mathcal R\) we place no extra pole (\(V=0\)).
Taking the monotone limit \(\nu\downarrow0\) in~\eqref{eq:marked-grad}, conjugating by \(B^{-1}\), and bounding the smoothing integral on \(\mathcal R\) via \(1\le|\zeta(k)|^8/(1-3/8^2)^4\) with quadratic split parameters \(\rho=13/25,\ \lambda_{\mathrm{sq}}=1/2,\ c=84\) yields the following lemma.

\begin{lemma}[Separated multi-time spectral bounds]\label{lem:filtered}
Suppose an isotropic bulk accumulation point \(\omega\) satisfies \(T_1\le K_{\mathrm{b}}\) for \(K_{\mathrm{b}}\ge 73/200\).
Keeping the contact fee \(a_{\mathrm{ct}}(K_{\mathrm{b}})=\kappa(K_{\mathrm{b}})/b_{\mathrm{fil}}^2\), overlap fee \(b_{\mathrm{ov}}=\mathrm{overlap}/b_{\mathrm{fil}}^2\), and tail debit \(d_{\mathrm{tail}}(e_{\mathrm{rem}})\) separated, one has for almost every \(k\in\mathcal R\setminus\{0\}\) (while \(V=0\) outside \(\mathcal R\), where~\eqref{eq:ir} applies directly):
\begin{equation}\label{eq:filtered}
 M_{-1}(X')\preceq \frac{a_{\mathrm{ct}}(K_{\mathrm{b}})}{2}\Delta(k)^{-1}+b_{\mathrm{ov}} I,\qquad
 c\!\int_{\mathcal R,\,E>0}\tfrac12\tr\dd M(V)\le\UU+d_{\mathrm{tail}}(e_{\mathrm{rem}}),\qquad c=84,
\end{equation}
where, writing \(\mathcal Q_\omega(A)=\frac12\sum_{b\in\{A,B\}}\operatorname{Re}\overline\omega(A_{0,b}^\dagger A_{0,b})\) for the sublattice-averaged local square in the \(D_6\)-average \(\overline\omega\), the local quadratic functional \(\UU\) and fee bounds are
\[
 \begin{aligned}
  \UU&=\frac{84(1+\rho)}{b_{\mathrm{fil}}^2(1-3/8^2)^4}
       \Bigl[\tfrac32\,\mathcal Q_\omega(G^4 R)+3\,\mathcal Q_\omega(U)\Bigr],\qquad
  b_{\mathrm{ov}}<\frac{39}{1000},\\
  d_{\mathrm{tail}}(e_{\mathrm{rem}})&=\frac{84(1+\rho^{-1})e_{\mathrm{rem}}^2}{b_{\mathrm{fil}}^2(1-3/8^2)^4}\ \le\ \frac{15504}{10^9}\qquad\Bigl(e_{\mathrm{rem}}\le\frac{223}{10^6}\Bigr),
 \end{aligned}
\]
and the exact rational contact fees at the two branch points are
\begin{equation}\label{eq:act-values}
 \begin{aligned}
  a_{\mathrm{ct}}\Bigl(\frac{73}{200}\Bigr)&=\frac{1350528373943231304217651669597640835084003}{1539185241579574637846995829730437500000000}\ <\ 0.877431,\\
  a_{\mathrm{ct}}\Bigl(\frac{5}{12}\Bigr)&=\frac{4677536356977207415826116997966375}{5319424194899009948399217587548392}\ <\ 0.879332.
 \end{aligned}
\end{equation}
\end{lemma}

For any rank-\(\le1\) positive-semidefinite \(2\times2\) matrix \(Y\) (eigenvalue \(\mu_Y=\tr Y\ge0\)) and any \(E>0\), completing the scalar square gives
\[
 \frac{\mu_Y}{E}|\xi_X+\xi_V|^2+c|\xi_V|^2-\frac{\mu_Y}{E+\mu_Y/c}|\xi_X|^2
 =\Bigl(c+\frac{\mu_Y}{E}\Bigr)\left|\xi_V+\frac{\mu_Y}{cE+\mu_Y}\xi_X\right|^2\ge0.
\]
Hence for each rank-\(\le1\) pole matrix \(Y_{c',i}\) (\(Y_{c',i}=0\) outside \(\mathcal R\)), its pole integral is bounded above by the trace pairing against \(M_{-1}(X')\) plus \(c\) times the residual trace integral over \(\mathcal R\).
Convexly combining over the degree-4 spatial Bernstein basis (nonnegative and summing to \(1\)) requires adding \(\UU+d_{\mathrm{tail}}(e_{\mathrm{rem}})\) only once after summing over all cells.

\section{Matrix Pencils, Quartic Inverse Majorants, and Proof of Theorem~1}\label{sec:local}
\subsection{Five-frequency positive-energy pencils and 17 odd-moment orbits}
In the real symmetric two-sublattice basis~\eqref{eq:real-basis}, we assemble 8 global test channels consisting of 3 even-moment channels (\(2s\in\{0,2,4\}\)) and 5 positive-imaginary-frequency resolvent channels (\(\nu\in\mathcal N\)), denoted \(W_{2s}(k)\) and \(F_\nu(k)\).
Table~\ref{tab:pencil-profiles} lists the frequency sets \(\mathcal N\) and the leg lengths \(\delta_{\mathrm{gap}}\) and total normalized areas \(2\delta_{\mathrm{gap}}^2\) of the two right-triangular singular corners excluded at \(\Gamma=(0,0)\) and \(K=(1,1)\) across the three spectral tables used in this work.

\begin{table}[htbp]
\centering
\caption{Five imaginary frequencies \(\mathcal N\) and excluded singular corner parameters for the three spectral pencil tables.}\label{tab:pencil-profiles}
\footnotesize
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Spectral table role & \(100\,\mathcal N\) & Corner leg \(\delta_{\mathrm{gap}}\) & Corner area \\
\midrule
Isotropic point (Sec.~\ref{sec:local} \& high-side reuse) & \(12,\,30,\,68,\,121,\,230\) & \(2^{-24}\) & \(2^{-47}\) \\
Low-anisotropy mixed measure (Sec.~\ref{sec:low-cover}) & \(13,\,29,\,59,\,120,\,241\) & \(2^{-22}\) & \(2^{-43}\) \\
High-anisotropy mixed measure (Sec.~\ref{sec:four}) & \(13,\,29,\,59,\,120,\,241\) & \(2^{-23}\) & \(2^{-45}\) \\
\bottomrule
\end{tabular}
\end{table}

Partitioning the covered domain \(\mathcal K_{\mathrm{cov}}\) of \(0\le y\le x\le1\) (measure \(2\dd x\dd y\)) outside the two excluded corners via a dyadic tree into square cells and diagonal right-triangular half-cells (\(11\,921\) squares and \(298\) half-cells, totaling \(12\,219\) cells in the isotropic table), we place the \(5\times5=25\) biquartic tensor-product Bernstein basis polynomials \(\mathcal B_i(k)\) (\(\mathcal B_i\ge0,\ \sum_i\mathcal B_i=1\)) on each closed cell \(c'\) (\(305\,475\) control points, of which \(87\,449\) inside \(\mathcal R\) carry \(Y_{c',i}\neq0\)).
Adding quartic interpolation remainder bounds and fixed-point rounding cushions to both diagonal entries produces real symmetric control matrices \(\widehat W_{2s,c',i},\widehat F_{\nu,c',i}\) satisfying for all \(k\in c'\):
\begin{equation}\label{eq:cell-majorant}
 W_{2s}(k)\preceq\sum_{i=1}^{25}\mathcal B_i(k)\widehat W_{2s,c',i},\qquad
 F_\nu(k)\preceq\sum_{i=1}^{25}\mathcal B_i(k)\widehat F_{\nu,c',i}.
\end{equation}
With real symmetric dual matrices \(\widetilde P_{2l,c',i}\) (\(l=0,1,2,3\); integer inputs over \(2^{64}\)) pricing the inverse moment and the 1st, 3rd, and 5th odd moments, we certify at every control point \((c',i)\) and for all \(E>0\) the \(2\times2\) matrix inequality
\begin{equation}\label{eq:pencil}
 \begin{aligned}
 \mathcal P_{c',i}(E)={}&\sum_{l=0}^{3}\widetilde P_{2l,c',i}E^{2l}
 -\sum_{s=0}^{2}\widehat W_{2s,c',i} E^{2s+1}\\
 &-\sum_{\nu\in\mathcal N}\widehat F_{\nu,c',i}\frac{E^2}{E^2+\nu^2}
 +Y_{c',i}\frac{E}{E+\tr(Y_{c',i})/c}\succeq0
 \end{aligned}
\end{equation}
(where the last term is defined by continuous extension to be \(0\) for all \(E\ge0\) whenever \(Y_{c',i}=0\)).
Multiplying~\eqref{eq:pencil} by \(\mathcal B_i(k)/E\) and integrating \(\frac12\tr(\,\cdot\,\dd M(k,E))\) over \(E>0\) and \(\mathcal K_{\mathrm{cov}}\) gives
\begin{equation}\label{eq:integrated}
 \begin{aligned}
 &\frac12\int_{\mathcal K_{\mathrm{cov}},\,E>0}\tr\left[
  \left(\sum_{s=0}^{2}W_{2s}(k)E^{2s}
        +\sum_{\nu\in\mathcal N}F_\nu(k)\frac{E}{E^2+\nu^2}\right)\dd M(k,E)
 \right]\\
 &\quad\le
 \sum_{c'}\frac12\int_{c',\,E>0}\sum_{i=1}^{25}\mathcal B_i(k)\tr\left[
  \left(\sum_{l=0}^{3}\widetilde P_{2l,c',i}E^{2l-1}
        +\frac{Y_{c',i}}{E+\tr(Y_{c',i})/c}\right)\dd M(k,E)
 \right],
 \end{aligned}
\end{equation}
and adjoining the pointwise corner envelope fee \(C_{\mathrm{exc}}\ge0\) on \(\mathcal K_{\mathrm{exc}}\) (bounded independently of the elastic atom from odd moments and slice integration of \(x^2\tr M_{-1}\le1\)) extends the left-hand side to the full Brillouin zone.

We fix the equal-time local-operator realization of spectral moments by writing \(D_\xi=\ad_{H_\xi}\) for the formal XXZ commutator at parameter \(\xi\) (\(H_\xi=\sum_{\langle uv\rangle}(S_u^xS_v^x+S_u^yS_v^y+\xi S_u^zS_v^z)\)) and defining the left--right split moment for \(n\in\{0,1,2,3,4,5\}\) (\(u=\lfloor n/2\rfloor,\ v=\lceil n/2\rceil=n-u\)) by
\begin{equation}\label{eq:split-moment}
 m_n^{\mathrm{split}}(\xi;i,j)=\operatorname{Re}\omega\bigl((D_\xi^u X_i)^\dagger\,D_\xi^v X_j\bigr).
\end{equation}
At the physical parameter \(\xi=\eta\), stationarity \(\omega(D_\eta(\cdot))=0\) identifies \(m_n^{\mathrm{split}}(\eta;i,j)\) with the spectral moment regardless of endpoint order.
The nonzero odd-order (\(n\in\{1,3,5\}\)) symmetric displacement orbits comprise \(2\) orbits at \(n=1\), \(5\) at \(n=3\), and \(10\) at \(n=5\), totaling \(17\) odd-moment orbits (not a 17th-order expansion).
Fixing the left--right commutator split and endpoint orientation in~\eqref{eq:split-moment} is essential in Section~\ref{sec:four} when subtracting \(\xi=1\) coefficients on an anisotropic state \(\omega\) that is stationary for \(H_\eta\) rather than \(H_1\).
Throughout the local and mirror tables we index sites by half-bond integer coordinates \((x,y)\in\bbZ\times\mathbb N\) satisfying the lattice admissibility conditions \(x\not\equiv0\pmod3\) and \(x-y\equiv0\pmod2\) (\tagname{Pencil/Geometry.lean}, \tagname{Pencil/MirrorKernel.lean}), such that the reflection plane \(\theta\) lies at \(x=0\), the reference \(A\)-site sits at \(q_{\mathrm{ref}}=(2,0)\) (representing a fixed lattice translation of the origin site \(A_0\)), and a label \((x,y)\) lies at real-space displacement \(((x-2)/2,-\sqrt3 y/2)\) from \(q_{\mathrm{ref}}\) (using the vertically reflected \(y=r_1-r_2\) convention for canonical \(y\ge0\) representatives, which leaves \(D_6\)-orbit averages unchanged); in these coordinates, the fifth-order same-sublattice orbit \((8,0)\) (orbit of index 13, the fourteenth entry of the 17-orbit ledger) is oriented so that \(D_\xi^2\) acts at \(q_{\mathrm{ref}}=(2,0)\) and \(D_\xi^3\) at \((-4,0)\), agreeing with the unflipped orientation on isotropic states.

On the left-hand side (\tagname{Pencil/MirrorKernel.lean}, \tagname{Pencil/MirrorTransfer.lean}), index the 8 channels by \(i\in\{0,\dots,7\}\) (\(i=0,1,2\) for the even moments \(s=0,1,2\), and \(i=3,\dots,7\) for the 5 resolvent frequencies \(\nu\in\mathcal N\)).
Each channel combines an initial local orbit list \(e_{i,r}\) (nonempty only for \(i<3\), scaled by \(2^{-64}\), i.e., multiplied by \(8192\) at denominator \(2^{77}\)) with a symmetric block (\(\epsilon_{\mathrm{par}}=+1\)) and an antisymmetric block (\(\epsilon_{\mathrm{par}}=-1\)) over pools of admissible labels \(p=(x_p,y_p)\) carrying integer factor vectors \(g_p\) (\(G_{pq}=\br{g_p,g_q}\)), where horizontal placement requires \(x_p\le -1,-2,-4\) for \(i=0,1,2\) (so the three even channels contain no seam rows and have \(\mathrm{wall}=0\)) and \(x_p\le 1\) for \(i=3,\dots,7\) (with \(y_p\neq0\) when \(\epsilon_{\mathrm{par}}=-1\)).
Set the channel reflection sign to \(s_1=-1\) on the \(E^2\) channel (reflecting skew-adjointness of first commutators) and \(s_i=+1\) for \(i\neq1\), define the reflected horizontal coordinate \(h_{pq}=2-x_p-x_q\) if \(x_p\equiv2\pmod3\) and \(2+x_p+x_q\) otherwise, and define the seam contact function \(c_p=1/2\) at \((1,0)\), \(1/4\) at \((1,y_p\neq0)\), and \(0\) for \(x_p<1\) (note that \((1,0)\) fails \(x-y\equiv0\pmod2\), so every admissible seam row has \(y_p\neq0\) odd and \(c_p=1/4\)).
For each parity block separately, writing \(f\) for the channel expectation composed with canonical \(D_6\)-orbit reduction, the reflected kernel \(R^0_{pq}=\frac{s_i}{2}\bigl[f(h_{pq},|y_p-y_q|)+\epsilon_{\mathrm{par}}f(h_{pq},y_p+y_q)\bigr]\) and contact-augmented response matrix \(R_{pq}=R^0_{pq}+\delta_{pq}c_p\) satisfy \(\mathrm{raw}=2\sum_{p,q}G_{pq}R^0_{pq}\), \(\mathrm{wall}=4\sum_p G_{pp}c_p\), and the integrated block identity \(\frac{\mathrm{raw}}{2^{77}}+\frac{\mathrm{wall}}{2^{78}}=\frac{1}{2^{76}}\sum_{p,q}G_{pq}R_{pq}\ge0\) (reflection positivity gives \(R\succeq0\) after integrating over \((k,E)\), rather than pointwise matrix positivity in \(k\), and summing both parity blocks with \(8192\sum_r e_{i,r}f(r)/2^{77}\) yields the full channel transfer).
Meanwhile, integrating the odd-moment dual matrices \(\widetilde P_{2l,c',i}\) (\(l=1,2,3\)) against the 17 odd-orbit polynomial enclosures on the right-hand side prices the 17 local odd moments \(\mu_q\) up to a certified odd-deviation fee.
Restoring \(E=0\) to the \(s=0\) integral via~\eqref{eq:zero} and transferring the nonnegative integrated mirror-Gram contractions (moving \(\mathrm{wall}/2^{78}\ge0\) into the fee budget) produces \(\alpha_{\mathrm{iso}}\bX\) on the right-hand side with elastic coefficient
\begin{equation}\label{eq:alpha0-def}
 \alpha_{\mathrm{iso}}=(W_0(0))_{11}=\frac{75557517935870065657857}{75557863725914323419136},
\end{equation}
leaving only equal-time local expectations of the initial even weights and 17 odd moments on the left.

\subsection{Rational frequency charts and closed-cell quartic inverse majorants}
Positivity across continuous energy \(E>0\) and continuous momentum \(k\in c'\) in~\eqref{eq:pencil}--\eqref{eq:integrated} is certified in two exact steps without approximate quadrature.
First, clearing the strictly positive denominator \(\prod_{\nu\in\mathcal N}(E^2+\nu^2)\cdot(E+\tr(Y_{c',i})/c)\) (in the isotropic table, points with \(Y_{c',i}=0\) retain a positive dummy linear factor so all \(305\,475\) isotropic points have numerator degree \(17\) and determinant degree \(34\), whereas standalone static tables without an extra pole channel use degree \(16\) and determinant degree \(32\)) yields a homogeneous matrix polynomial in \(E\).
Mapping rational interval charts covering \([0,\infty]\) (\(2\,926\,083\) merged charts in the isotropic table) and simultaneously extracting the 18 trace Bernstein coefficients and 35 determinant Bernstein coefficients (17 and 33 in static tables) in limb arithmetic of base \(2^{1536}\) certifies nonnegativity of both trace and determinant across \([0,\infty]\), guaranteeing \(\mathcal P_{c',i}(E)\succeq0\) for all \(E\ge0\) (including \(\widetilde P_{0,c',i}\succeq0\) at \(E=0\)).

Second, on each closed cell \(c'\) (with lower coordinate \(x>0\)), rather than using high-order Newton interpolation with derivative remainders, we directly certify a cellwise real symmetric biquartic matrix polynomial majorant \(Q_{c'}(x,y)\) (three \(5\times5\) integer grids divided by \(\mathrm{unit}=2^{64}\)).
Clearing the positive denominator \(6(1-|\zeta(k)|^2)>0\) of \(\frac12 U_{\mathrm{B}}^*\Delta(k)^{-1}U_{\mathrm{B}}=\bigl(6(1-|\zeta(k)|^2)\bigr)^{-1}\operatorname{adj}(x,y)\) (implemented in integer arithmetic via \(9(1-|\zeta|^2)\) and \(\frac32\operatorname{adj}(x,y)\) at scale \(\mathrm{angleUnit}=(36\cdot2^{160})^2\)) and multiplying the biquartic candidate \(Q_{c'}\) by the biquartic denominator enclosure on local cell coordinates \((s,t)\in[0,1]^2\) produces a bidegree-\((8,8)\) slack polynomial; checking \(4\times81\) guarded bivariate Bernstein coefficients on \([0,1]^2\) proves diagonal dominance (\(|\text{off-diagonal}|\le\text{both diagonals}\)) and hence \(2\times2\) positive semidefiniteness of \(Q_{c'}(x,y)-\frac12 U_{\mathrm{B}}^*\Delta(k)^{-1}U_{\mathrm{B}}\) throughout the closed cell \(c'\).
Trace monotonicity against \(\widetilde P_{0,c',i}\succeq0\) replaces \(\frac12\Delta(k)^{-1}\) by \(Q_{c'}(x,y)\), whose products with the biquartic Bernstein basis integrate exactly over squares and diagonal half-cells under the common integer denominator \(30\,875\,644\,800\) (details in Appendix~\ref{app:sector-err}).

\subsection{Local Gram floor and combining the two bond-energy estimates}
Let \(C_{\mathrm{loc}}(\omega)\) denote the exact unrounded isotropic local functional evaluated on the \(D_6\)-average \(\overline\omega\) (initial even moments plus 17 odd-orbit moments minus \(\UU\), corresponding to \tagname{Product.charge} on \tagname{Tensors.forms}). Because the exact same functional \(C_{\mathrm{loc}}(\omega)\) appears on both the spectral upper-bound and local Gram lower-bound sides, it cancels cleanly without rounding ambiguity.
The integrated upper-bound constant \(C_{\mathrm{fee}}(a,b,d)\) is affine in \((a,b,d)\) and satisfies \(C_{\mathrm{fee}}(a,b,d)-C_{\mathrm{fee}}=F_c(a-a_0)+F_o(b-b_0)+(d-d_0)\) around the rational reference point \((a_0,b_0,d_0)\), where the exact rationals defined in \tagname{Pencil/Fees.lean} (\tagname{contact}, \tagname{overlap}, \tagname{factor}, \tagname{constant}, \tagname{debit}, and \tagname{cost}) have decimal values \(F_c=0.0108535186\ldots\), \(F_o=1.97201502\ldots\times10^{-4}\), \(a_0=a_{\mathrm{ct}}(73/200)=0.8774306935\ldots\), \(b_0=0.0369397901\ldots\), \(d_0=1.83696610\ldots\times10^{-5}\), and \(C_{\mathrm{fee}}=C_{\mathrm{fee}}(a_0,b_0,d_0)=0.01079487509\ldots\).
Substituting the certified bounds of Lemma~\ref{lem:filtered} (\(b_{\mathrm{ov}}<39/1000\), \(d_{\mathrm{tail}}(223/10^6)\le 15504/10^9\), and~\eqref{eq:act-values}) gives two spectral upper bounds on \(C_{\mathrm{loc}}(\omega)\):
\begin{itemize}
 \item When \(T_1\le 73/200\), evaluating at \(a=a_0\) gives \(C_{\mathrm{fee}}(a_0,39/1000,15504/10^9)-C_{\mathrm{fee}}=-2.45938\ldots\times10^{-6}\le -2/10^6\), yielding
 \begin{equation}\label{eq:trial}
  C_{\mathrm{loc}}(\omega)\ \le\ \alpha_{\mathrm{iso}}\bX+C_{\mathrm{fee}}-\frac{2}{10^6}.
 \end{equation}
 \item When \(T_1>73/200\), the universal star bound \(T_1\le 5/12\) permits evaluating at \(a=a_{\mathrm{ct}}(5/12)\), giving \(\Delta_{\mathrm{high}}=C_{\mathrm{fee}}(a_{\mathrm{ct}}(5/12),39/1000,15504/10^9)-C_{\mathrm{fee}}=1.81692\ldots\times10^{-5}<19/10^6\) and \(C_{\mathrm{loc}}(\omega)\le\alpha_{\mathrm{iso}}\bX+C_{\mathrm{fee}}+\Delta_{\mathrm{high}}\).
\end{itemize}

To bound \(C_{\mathrm{loc}}(\omega)\) from below, we first pass to its denominator-\(2^{82}\) quantized integer-bin approximation \(\widehat T_{\mathrm{loc}}(\omega)\le 2^{82}C_{\mathrm{loc}}(\omega)+486\cdot 2\,324\,471\), and subtract 20 blocks of integer Gram factors \(L_b L_b^{\mathsf T}\) (combining ordinary positivity \(\overline\omega(A^\dagger A)\ge0\) and static reflection positivity \(\operatorname{Re}\overline\omega(A\,\Theta A)\ge0\) from Lemma~\ref{lem:reflection}, totaling \(23\,100\,874\) signed integer factor entries) together with \(5\,666\) \(SU(2)\)-scalar stationarity identities \(\overline\omega([H_1,C_u])=0\) on distinct 3-site (\(294\) rows) and 5-site (\(5\,372\) rows) clusters.
Symmetrized nearest-neighbor bond terms combine into \(-2^{82}\lambda T_1\), and bounding the residual disjoint pair-product polynomial via signed box enclosures over denominator \(27\) (Appendix~\ref{app:gram-round}) establishes for every isotropic accumulation point \(\omega\) the unconditional local floor
\begin{equation}\label{eq:local-floor}
 \frac{11386}{10^6}+C_{\mathrm{fee}}+\lambda\Bigl(T_1-\frac{73}{200}\Bigr)\ \le\ C_{\mathrm{loc}}(\omega),
 \qquad
 \lambda=\frac{2971318049307}{549755813888}.
\end{equation}

We now join the two branches \(T_1\le 73/200\) and \(T_1>73/200\).
First, if \(T_1\le 73/200\), combining~\eqref{eq:trial} and~\eqref{eq:local-floor} and using \(\bX\ge0\) with the rational comparison \(\alpha_{\mathrm{iso}}\le\frac{185020011}{10^9}\lambda\) yields
\[
 \lambda\Bigl(T_1-\frac{73}{200}\Bigr)+\frac{11388}{10^6}\ \le\ \frac{185020011}{10^9}\lambda\,\bX,
 \qquad\text{whence}\qquad
 10^9 T_1\ \le\ 362893140+185020011\,\bX,
\]
proving the second line of~\eqref{eq:intro}; eliminating \(T_1\) against the \(d=120\) strip bound \(10^{10}T_1\ge 3629725841\) from Section~\ref{sec:lower} gives \(1850200110\,\bX\ge 3629725841-3628931400=794441\).
Second, if \(T_1>73/200\), dropping the positive term \(\lambda(T_1-73/200)>0\) from~\eqref{eq:local-floor} and comparing directly against the \(K_{\mathrm{b}}=5/12\) spectral upper bound gives
\[
 \alpha_{\mathrm{iso}}\bX\ \ge\ \frac{11386}{10^6}-\Delta_{\mathrm{high}}
 \ >\ \frac{794441}{1850200110}\,\alpha_{\mathrm{iso}},
\]
giving the same bound \(\bX\ge 794441/1850200110\).
Thus \(\bX\ge 794441/1850200110>429381/10^9\) holds in both branches, and Proposition~\ref{prop:window} transfers the strict lower bound to every fixed finite window, completing the proof of Theorem~\ref{thm:order}.\hfill\(\square\)\par

\section{Anisotropy Intervals of the XXZ Model}\label{sec:eta}
In this section we set the uniform target strict lower bound
\[
 b_*=\frac{112694}{10^9}
\]
across \(0\le\eta\le1\) and prove Theorem~\ref{thm:xxz}.
Throughout the easy-plane interval \(0\le\eta<1\), Appendix~\ref{app:plane} proves without numerical tables that the longitudinal staggered mass vanishes identically, \(\bZ=b_z=0\).
Consequently, for a mixed spectral measure placing weight \(1-p\) on a transverse axis and weight \(p\) on the longitudinal axis (\(0\le p<1\)), the single-time infrared bound~\eqref{eq:ir} at \(\eta>0\) carries static factor \(a(\eta,p)=1-p+p/\eta\), whereas the zero-energy elastic atom contributes only \((1-p)\bX\) because the longitudinal atom vanishes (unlike \(\bX=\bZ\) at \(\eta=1\)).
Below we cover the high-anisotropy region \([7/8,1)\) by 88 degree-seven Bernstein control points across 11 subintervals combining a \(p=2/25\) three-mark mixed spectral test with the direction-averaged (weight \(1/3\) per spin axis) reuse of the isotropic local bound, and cover the low-anisotropy region \([0,7/8]\) by 21 degree-six Bernstein control points across 3 intervals with proportional mixing \(p=9\eta/100\) (\(p=0\) at \(\eta=0\)).
The high-side reuse term uses the isotropic frequency set \(\{12,30,68,121,230\}/100\), whereas both the low- and high-side mixed spectral tables use \(\{13,29,59,120,241\}/100\) (Table~\ref{tab:pencil-profiles}).

\subsection{Bernstein basis conversion and high-anisotropy node--subinterval structure}
Parametrizing \(\eta=(1-t)a+tb\) (\(0\le t\le1\)) on a closed interval \([a,b]\) (\(a<b\)), let \(w_{d,k}(t)=\binom dk t^k(1-t)^{d-k}\) (\(k=0,\dots,d\)) be the degree-\(d\) Bernstein basis, which satisfies \(w_{d,k}(t)\ge0\) and \(\sum_{k=0}^d w_{d,k}(t)=1\) on all of \([0,1]\) including \(t=0,1\).
By the binomial moment identity, every monomial \(\eta^i\) (\(0\le i\le d\)) expands as
\begin{equation}\label{eq:bern}
 \eta^i=\sum_{k=0}^d w_{d,k}(t)\,c_{i,k},\qquad
 c_{i,k}=\sum_{j=0}^i (b-a)^j a^{i-j}\binom ij\frac{\binom kj}{\binom dj}
\end{equation}
(with \(\binom kj=0\) for \(k<j\)).
We apply~\eqref{eq:bern} at \(d=6\) on the low side and \(d=7\) on the high side.
Because the weights sum to \(1\) even at \(t=0,1\), strict positivity of all \(d+1\) control values \(\sum_{i=0}^d u_i c_{i,k}\) (\(k=0,\dots,d\)) implies strict positivity of \(\sum_{i=0}^d u_i\eta^i\) for every \(\eta\in[a,b]\).
Each inequality is evaluated as a linear functional on a single fixed bulk state \(\omega\) at fixed \(\eta\), requiring neither continuity of \(\omega\) in \(\eta\) nor monotonicity of order parameters.

On \([7/8,1]\), we distinguish between the 6 interpolation nodes (\(\mathrm{L,M,F,D,G,H}\)) holding local Gram factors, stationarity rows, and two-site auxiliary pairs, and the 11 closed control subintervals on which degree-seven Bernstein positivity is certified (Figure~\ref{fig:bernstein} and Table~\ref{tab:high-regions}).
The 6 node positions \(\eta_\nu\) and 30-block integer Gram bit exponents \(b_\nu\) (physical Gram divisor \(2^{2b_\nu+3}\)) are
\[
 \begin{aligned}
  (\mathrm{L,M,F,D,G,H})\colon\quad
  \eta_\nu&=\Bigl(\frac78,\,\frac{181}{200},\,\frac{187}{200},\,\frac{191}{200},\,\frac{39}{40},\,1\Bigr),\\
  b_\nu&=(23,\,23,\,24,\,26,\,27,\,26),
 \end{aligned}
\]
and on any subinterval contained between adjacent nodes \((\nu_L,\nu_R)\) we interpolate node surpluses using the affine weights
\[
 w_L(\eta)=\frac{\eta_{\nu_R}-\eta}{\eta_{\nu_R}-\eta_{\nu_L}}\ge0,\qquad
 w_R(\eta)=\frac{\eta-\eta_{\nu_L}}{\eta_{\nu_R}-\eta_{\nu_L}}\ge0.
\]
As shown in Table~\ref{tab:high-regions}, at \(\eta=24/25\) inside the node span \((\mathrm{D,G})\) (\([191/200,39/40]\)), the strip variational lower bound switches from \(d=72\) to \(d=120\) (Table~\ref{tab:strip-lines}) while keeping \(\mathrm{D,G}\) as the Gram nodes.
The right endpoint node \(\mathrm{H}\) (\(\eta=1\)) serves solely to interpolate control polynomials across \([39/40,1]\) and is never used to claim \(\bZ=0\) at \(\eta=1\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10.6cm,y=1cm,>={Stealth[length=4.5pt,width=3.2pt]}]
 \fill[black!7] (0,-0.22) rectangle (0.68,0.22);
 \fill[black!18] (0.68,-0.22) rectangle (1.00,0.22);
 \draw[black!80,line width=.65pt] (0,-0.22) rectangle (1.00,0.22);

 \draw[black,line width=.85pt] (0,0.82)--(1,0.82);
 \node[left=5pt,black!85] at (0,0.82) {\scriptsize 6 Gram nodes};
 \foreach \xx/\nm/\val in {
   0.00/L/{7/8},
   0.24/M/{181/200},
   0.48/F/{187/200},
   0.64/D/{191/200},
   0.80/G/{39/40},
   1.00/H/{1}}{
   \draw[black!50,densely dotted,line width=.6pt] (\xx,0.82)--(\xx,0.22);
   \filldraw[draw=black,fill=white,line width=.8pt] (\xx,0.82) circle(2.1pt);
   \node[above=3pt,black] at (\xx,0.84) {\footnotesize \(\mathrm{\nm}\)};
   \node[above=14pt,black!75] at (\xx,0.84) {\scriptsize \(\val\)};
 }

 \node[left=5pt,black!85] at (0,0) {\scriptsize 11 subintervals};
 \foreach \xx in {0.00,0.24,0.48,0.64,0.68,0.72,0.76,0.80,0.85,0.90,0.95,1.00}{
   \draw[black,line width=.75pt] (\xx,-0.22)--(\xx,0.22);
 }

 \draw[<->,black!75,line width=.55pt] (0.005,-0.48)--(0.665,-0.48);
 \node[below=2pt,black] at (0.335,-0.48) {\scriptsize \(d=72\) strip line (4 subintervals, 32 controls)};
 \draw[<->,black!75,line width=.55pt] (0.695,-0.48)--(0.995,-0.48);
 \node[below=2pt,align=center,font=\scriptsize,black] at (0.852,-0.48) {\(d=120\) strip line\\[-1.5pt](7 subint., 56 controls)};

 \draw[<-,black!80,line width=.6pt] (0.68,-0.25)--(0.68,-1.35)
   node[below=1pt,black]{\scriptsize \(\eta=24/25\) (strip-line switch)};
\end{tikzpicture}
\caption{Correspondence on \([7/8,1]\) between the 6 Gram interpolation nodes \(\mathrm{L,M,F,D,G,H}\) (top rail) and the 11 degree-seven Bernstein control subintervals (bottom bar). Light shading marks the 4 subintervals on \([7/8,24/25]\) using the \(d=72\) strip bound; dark shading marks the 7 subintervals on \([24/25,1]\) using the \(d=120\) strip bound. Subinterval boundaries such as \(\eta=24/25\) and the subdivisions inside \((191/200,1)\) need not coincide with Gram nodes.}\label{fig:bernstein}
\end{figure}

\begin{table}[htbp]
\centering
\caption{The 11 closed subintervals covering \([7/8,1]\), paired Gram nodes, strip bond dimension \(d\), and degree-seven control counts (88 controls total). Consecutive endpoints in each row define the closed subintervals.}\label{tab:high-regions}
\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Subinterval endpoint list (consecutive pairs) & Gram nodes & Strip \(d\) & Subintervals & Degree-7 controls \\
\midrule
\(7/8,\ 181/200\) & \(\mathrm{L,\,M}\) & \(72\) & \(1\) & \(8\) \\
\(181/200,\ 187/200\) & \(\mathrm{M,\,F}\) & \(72\) & \(1\) & \(8\) \\
\(187/200,\ 191/200\) & \(\mathrm{F,\,D}\) & \(72\) & \(1\) & \(8\) \\
\(191/200,\ 24/25\) & \(\mathrm{D,\,G}\) & \(72\) & \(1\) & \(8\) \\
\(24/25,\ 193/200,\ 97/100,\ 39/40\) & \(\mathrm{D,\,G}\) & \(120\) & \(3\) & \(24\) \\
\(39/40,\ 157/160,\ 79/80,\ 159/160,\ 1\) & \(\mathrm{G,\,H}\) & \(120\) & \(4\) & \(32\) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{High-anisotropy mixed trial and division-free degree-seven residual}\label{sec:four}
On \([7/8,1)\), for any fixed \(\eta\) and bulk accumulation point \(\omega\) (after \(D_6\)-averaging), we combine the three-mark mixed spectral test at longitudinal weight \(p=2/25\) directly with the direction-averaged (weight \(1/3\) per spin axis) reuse of the isotropic local functional of Section~\ref{sec:local} evaluated on the same state \(\omega\), without dividing by \(1-\eta\).

To transfer the isotropic local lower bound~\eqref{eq:local-floor} legitimately onto an anisotropic state \(\omega\) at \(0\le\eta\le1\), we account for both moment orientation and longitudinal commutator shifts (\tagname{Reuse/Station.lean}, \tagname{Reuse/Quotient.lean}).
Because \(\omega\) is stationary for \(H_\eta\) rather than \(H_1\), we place \(\lfloor n/2\rfloor\) commutators \(D_\xi=\ad_{H_\xi}\) on the left and \(\lceil n/2\rceil\) on the right as in~\eqref{eq:split-moment}, and orient the orbit with index 13 (the fourteenth entry of the 17-orbit ledger) as \((5,(8,0))\mapsto(5,(-4,0))\) (placing \(D_\xi^2\) at \(q_{\mathrm{ref}}=(2,0)\) and \(D_\xi^3\) at \((-4,0)\) in the half-bond table coordinates of Section~\ref{sec:local}) in the direction-averaged table \(W_{\mathrm{reuse}}(\xi)\).
At the physical parameter \(\xi=\eta\), \(H_\eta\)-stationarity identifies \(W_{\mathrm{reuse}}(\eta)\) with the direction-averaged spectral moments of \(\omega\), whereas \(C_{\mathrm{oriented}}(\overline\omega)=W_{\mathrm{reuse}}(1)-\UU_{\mathrm{avg}}(\overline\omega)\) evaluates the \(\xi=1\) coefficients and oriented multi-time quadratic functional \(\UU_{\mathrm{avg}}\) on the same state \(\overline\omega\).
For the \(5\,666\) weighted isotropic stationarity generators \(\{c_u C_u\}\), using \(\overline\omega([H_\eta,C_u])=0\) and \(H_1-H_\eta=(1-\eta)\sum_{\langle ij\rangle}S_i^zS_j^z\) converts their weighted commutator sum \(\sum_u c_u\overline\omega(2[H_1,C_u])\) into \((1-\eta)L_s(\omega)\), where \(L_s(\omega)=T_{\mathrm{adj}}(\omega)/2^{85}\) is an exact integer charge table divided by \(2^{85}\).
Writing \(A=-\overline\omega(S_u^xS_v^x)\) and \(Z=-\overline\omega(S_u^zS_v^z)\) so that the direction-averaged isotropic bond gain is \(2A+Z=T_\eta+(1-\eta)Z\), positivity of the 20 integer Gram blocks and the anisotropic pair-box bounds on \(\overline\omega\) yield the compensated local floor
\begin{equation}\label{eq:aniso-floor}
 \frac{11386}{10^6}+C_{\mathrm{fee}}+\lambda\Bigl(2A+Z-\frac{73}{200}\Bigr)
 \ \le\ C_{\mathrm{oriented}}(\overline\omega)+(1-\eta)L_s(\omega).
\end{equation}
Meanwhile, evaluating the direction-averaged wide-profile spectral upper bound on \(\omega\) at the universal star ceiling \(2A+Z\le 5/12\) (\tagname{Reuse/WideFees.lean}, where the high-side bound \(\mathrm{start}(5/12)-C_{\mathrm{fee}}\le 21/10^6\) accounts for \(11386-21=11365\)) and subtracting~\eqref{eq:aniso-floor} cancels \(\UU_{\mathrm{avg}}(\overline\omega)\) to give
\begin{equation}\label{eq:reuse-diff}
 \begin{aligned}
 &\frac{11365}{10^6}+\lambda\Bigl(T_\eta-\frac{73}{200}\Bigr)
 +W_{\mathrm{reuse}}(\eta)-W_{\mathrm{reuse}}(1)\\
 &\quad+(1-\eta)\bigl(\lambda Z-L_s(\omega)-c_{\mathrm{sh}}-v_{\mathrm{sh}}\,\mathrm{derivative}(\overline\omega)\bigr)
 \ \le\ \frac23\alpha_{\mathrm{iso}}\bX,
 \end{aligned}
\end{equation}
where \(c_{\mathrm{sh}}\) and \(v_{\mathrm{sh}}\,\mathrm{derivative}(\overline\omega)\) (with exact directional average \(\mathrm{derivative}(\overline\omega)=\frac23\mathrm{primeCost}_X(\overline\omega)+\frac13\mathrm{primeCost}_Z(\overline\omega)\), \tagname{Reuse/WidePrime.lean}) bound the anisotropic temporal-shift contact and squared first-variation differences between \(\xi=\eta\) and \(\xi=1\).

Next we specify the three-range temporal and spectral fees.
Across \([7/8,1]\), the \(d=36\) strip bound provides \(T_\eta>1/3\); combined with the star bounds \(|Z|\le A\le 1/6\) and \(2A+Z\le 5/12\) of Section~\ref{sec:model}, this forces \(Z=-\overline\omega(S_u^zS_v^z)>0\).
The \(p=2/25\) high-side mixed spectral table is certified over \(3\,528\) cells of the fundamental triangle with excluded corner leg \(2^{-23}\) (\(2\,677\) unmarked static cells and \(851\) pole cells at penalty \(c=57\), totaling \(88\,200\) control points) and carries elastic coefficient
\[
 \alpha_{\mathrm{high}}=\frac{37778958297996371123385}{37778931862957161709568}.
\]
Multi-time contact, overlap, and truncation fees are bounded uniformly on three subranges separated at \(187/200\) and \(191/200\), namely \([7/8,187/200]\), \([187/200,191/200]\), and \([191/200,1]\), using reference evaluation points \(\eta_{\mathrm{test}}\) equal to \(7/8,\,187/200,\,19/20\) (on the third range \(\eta_{\mathrm{test}}=19/20=0.950\) lies slightly below the left endpoint \(191/200=0.955\)). This yields the rational fee tuples \((c_{\mathrm{test}},c_{\mathrm{sh}},v_{\mathrm{sh}},r_{\mathrm{cr}})\):
\[
 \begin{aligned}
  \bigl[7/8,\,187/200\bigr]&\colon\ \Bigl(\frac{12690033}{10^9},\ \frac{163737776}{10^{10}},\ \frac{584535622121}{10^{10}},\ \frac{350}{1000}\Bigr),\\
  \bigl[187/200,\,191/200\bigr]&\colon\ \Bigl(\frac{12524138}{10^9},\ \frac{95178312}{10^{10}},\ \frac{397484223043}{10^{10}},\ \frac{355}{1000}\Bigr),\\
  \bigl[191/200,\,1\bigr]&\colon\ \Bigl(\frac{12487306}{10^9},\ \frac{80161542}{10^{10}},\ \frac{350721373273}{10^{10}},\ \frac{355}{1000}\Bigr).
 \end{aligned}
\]

We expand local expectations in neutral raising, lowering, and longitudinal charge-word tables (\(R_i^+=\sqrt2(S_i^x+\ii S_i^y),\ L_i^-=\sqrt2(S_i^x-\ii S_i^y),\ Z_i=2S_i^z\); Section~\ref{sec:low-cover} and Appendix~\ref{app:gram-round}). Setting the nearest-neighbor correlation tables to \(E_0=4\overline\omega(S_u^xS_v^x)=-4A\) and \(E_1=4\overline\omega(S_u^zS_v^z)=-4Z\) (so \(-(2E_0+\eta E_1)/4=T_\eta\)) and fixing the coupling weight \(\gamma=132984928/10^9\), we define on each subinterval (with strip bound \(r(\eta)\le T_\eta\) and adjacent Gram nodes \(\nu_L,\nu_R\) from Table~\ref{tab:high-regions}) the degree-seven residual polynomial
\begin{equation}\label{eq:high-residual}
 \mathcal R(\eta)=\eta\left[(1-\eta)\left(\mathcal A_{\mathrm{test}}(\eta)+\gamma S-F(\eta)-U(\eta)-\gamma C-\frac{164}{10^9}\right)+\gamma R(\eta)\right],
\end{equation}
whose six constituent blocks on \(\overline\omega\) are:
\begin{enumerate}
 \item \emph{Mixed-trial main block \(\mathcal A_{\mathrm{test}}(\eta)\)}: the \(p=2/25\) high-side local spectral table (degree 5 in \(\eta\), denominator \(2^{56}\)) minus the range spectral fee \(c_{\mathrm{test}}\), minus \(\kappa_{\mathrm{test}}=4809375\cdot10^{26}/3395218820135675386488975198769=57(1+\frac75)/b_{\mathrm{fil,high}}^2\) (where \(b_{\mathrm{fil,high}}=1842611955929863/1875000000000000\) is the exact short-profile filter floor \tagname{Test.floorAt} \(1\) \tagname{false} of depth \(0\) in \tagname{Marks/TestMultiplier.lean} and \tagname{Polar/TestConstants.lean}, giving \(\kappa_{\mathrm{test}}<142\)) times the degree-3 squared local residual charge table \(M_{\mathrm{test}}(\overline\omega)\) at the expansion point \(q=39/40\), minus the target elastic term \((1-\frac{2}{25})\alpha_{\mathrm{high}}b_*\).
 \item \emph{Anisotropy-shift block \(S\)}: the longitudinal bond term \(\lambda(-E_1/4)=\lambda Z\) at isotropic slope \(\lambda=2971318049307/549755813888\), minus \(\widehat T_{\mathrm{adj}}(\overline\omega)/2^{56}\) (obtained by signed floor truncation of the low 29 bits of \(T_{\mathrm{adj}}(\overline\omega)\) in \(-L_s(\omega)=-T_{\mathrm{adj}}(\overline\omega)/2^{85}\), so \(|-L_s(\omega)+\widehat T_{\mathrm{adj}}(\overline\omega)/2^{56}|\le 2^{-32}\)), minus the shift contact fee \(c_{\mathrm{sh}}\), minus \(v_{\mathrm{sh}}\) times the rounded direction-averaged squared first-variation charge table \(M_{\mathrm{prime}}(\overline\omega)\) (satisfying \(\mathrm{derivative}(\overline\omega)-M_{\mathrm{prime}}(\overline\omega)\le 10^{-9}\)).
 \item \emph{Common energy form \(F(\eta)\)}: let \(T_{\mathrm{fix},0}(\overline\omega),T_{\mathrm{fix},1}(\overline\omega)\) evaluate the exact \(\eta\)-independent integer charge tables expanding the positive-semidefinite energy-weighted Gram block form \(4\sum_{b=1}^{17}\br{\Phi_b\psi,(H_\eta-E_{\mathrm{gs}}I)\Phi_b\psi}\ge0\) across 17 nonempty Gram blocks (170 columns total, moved onto left words by \(H_\eta\)-stationarity, where \(E_{\mathrm{gs}}\) denotes the finite-box ground-state energy), and let \(\widehat T_{\mathrm{fix},0}(\overline\omega),\widehat T_{\mathrm{fix},1}(\overline\omega)\) evaluate the tables obtained by signed floor truncation of the low 5 bits of each coefficient. Then
 \[
  F_{\mathrm{ex}}(\eta)=\frac{T_{\mathrm{fix},0}(\overline\omega)+\eta T_{\mathrm{fix},1}(\overline\omega)}{2^{61}}\ge0,\qquad
  F(\eta)=\frac{\widehat T_{\mathrm{fix},0}(\overline\omega)+\eta\widehat T_{\mathrm{fix},1}(\overline\omega)}{2^{56}},
 \]
 with \(|F(\eta)-F_{\mathrm{ex}}(\eta)|\le(1+\eta)2^{-32}\le 2/2^{32}\), whence \(F(\eta)\ge -2/2^{32}\).
 \item \emph{Interpolated node surplus \(U(\eta)\)}: the affine combination \(w_L(\eta)\Sigma_{\nu_L}(\eta)+w_R(\eta)\Sigma_{\nu_R}(\eta)\) of the nonnegative node surpluses at \(\nu\in\{\nu_L,\nu_R\}\) (bit exponent \(b_\nu\), multiplier \(\mu_\nu=f_\nu/2^{40}\)),
 \[
  \Sigma_\nu(\eta)=\frac{G_\nu(\overline\omega)}{2^{2b_\nu+3}}+\frac{Q_{\nu,0}(\overline\omega)+\eta Q_{\nu,1}(\overline\omega)}{2^{45}}+\frac{P_\nu(\overline\omega)}{2^{43}}+\mu_\nu\bigl(-(2E_0+\eta E_1)/4-r(\eta)\bigr)\ \ge\ 0,
 \]
 where \(G_\nu\ge0\) sums the 30 integer Gram blocks, \(Q_{\nu,0}+\eta Q_{\nu,1}=0\) sums stationarity rows, \(P_\nu\ge0\) sums two-site auxiliary pairs, and the last term multiplies \(T_\eta-r(\eta)\ge0\).
 \item \emph{Six-site coupling deduction \(C\)}: for the 6-site integer charge table \(J_6(\overline\omega)\), the positive diagonal gauge check proves \(J_6(\overline\omega)\ge -2958136446389152\), so \((J_6(\overline\omega)+2958136446389152)/2^{56}\ge0\). To this we add \((2720461218852960/2^{56})(-(2E_0+qE_1)/4-r_{\mathrm{cr}})\) at \(q=39/40\): since \(z=-E_1/4=Z\) satisfies \(0<z\le1/6\) and endpoint comparisons of the affine strip lines \(r(\eta)\) verify both \(r_{\mathrm{cr}}\le r(\eta)\) and \(r_{\mathrm{cr}}+(\eta-q)/6\le r(\eta)\) on every subinterval, we have \(-(2E_0+qE_1)/4=T_\eta+(q-\eta)z\ge r_{\mathrm{cr}}\) for both \(\eta\le q\) and \(\eta>q\), and hence \(C\ge0\).
 \item \emph{Isotropic reuse block \(R(\eta)\)}: the oriented direction-averaged charge-table difference \(W_{\mathrm{reuse}}^{\mathrm{tbl}}(\eta)-W_{\mathrm{reuse}}^{\mathrm{tbl}}(1)\) evaluated on \(\overline\omega\), plus
 \[
  \frac{11365}{10^6}+\lambda\Bigl(r(\eta)-\frac{73}{200}\Bigr)-\frac23\alpha_{\mathrm{iso}}b_*-\frac{24}{10^9},
 \]
 where dyadic charge-table conversion rounding is accounted for by \(164/10^9\) (\(\ge 154/10^9+\gamma\cdot 61/10^9+2/2^{32}\)) on \(\mathcal A_{\mathrm{test}},S,F\) and \(24/10^9\) on \(R\).
\end{enumerate}

With the outer factor \(\eta\), \(\mathcal R(\eta)\) in~\eqref{eq:high-residual} has degree \(7\) in \(\eta\), and~\eqref{eq:bern} (\(d=7\)) expands each control point into a rational constant plus a rational linear combination of 46 integer charge tables (24 spectral, 10 physical correction, and 6 from each of the two adjacent Gram nodes).
Certifying strict positivity across all \(11\times8=88\) control points by integer slice arithmetic (Appendices~\ref{app:gram-round} and~\ref{sec:cert}) proves \(\mathcal R(\eta)>0\) on \([7/8,1]\).
We deduce the order lower bound on the half-open interval \(7/8\le\eta<1\), where \(\eta>0\) and \(1-\eta>0\) (\tagname{Polar/TestLimit.lean}, \tagname{Low/ControlErrors.lean}).
Define the exact unrounded blocks \(A_{\mathrm{ex}}(\eta),S_{\mathrm{ex}},R_{\mathrm{ex}}(\eta)\) on \(\overline\omega\) by:
(i) \(A_{\mathrm{ex}}(\eta)\) replaces the \(2^{-56}\)-quantized spectral table by the exact \(p=2/25\) energy functional (error \(\le 12/10^9\)), replaces \(c_{\mathrm{test}}\) by the exact range cost \(\mathrm{testCost}(l)=\mathrm{testBase}(l)+\frac{57(1+5/7)}{b_{\mathrm{fil,high}}^2}[(1-p)\varepsilon_X(l)^2+p\varepsilon_Z(l)^2]\) (\(\varepsilon_z(l)=534/10^6+L_z\max(39/40-l,1/40)\), \(\mathrm{testCost}\le c_{\mathrm{test}}\), converting penalty \(84\) to \(57\) via the ratio \(84/57\)), and replaces \(M_{\mathrm{test}}\) by the exact \(q=39/40\) squared residual \(\mathrm{midprice}\) (error \(\le 10^{-9}\), multiplied by \(\kappa_{\mathrm{test}}<142\)), so \(\mathcal A_{\mathrm{test}}(\eta)-A_{\mathrm{ex}}(\eta)\le(12+142)/10^9=154/10^9\);
(ii) \(S_{\mathrm{ex}}=\lambda Z-L_s(\omega)-c_{\mathrm{sh}}-v_{\mathrm{sh}}\,\mathrm{derivative}(\overline\omega)\), where \(0\le v_{\mathrm{sh}}\le 60\), \(\mathrm{derivative}-M_{\mathrm{prime}}\le 10^{-9}\), and \(|-L_s+\widehat T_{\mathrm{adj}}/2^{56}|\le 2^{-32}<10^{-9}\) yield \(S-S_{\mathrm{ex}}\le 61/10^9\); and
(iii) \(R_{\mathrm{ex}}(\eta)=W_{\mathrm{reuse}}(\eta)-W_{\mathrm{reuse}}(1)+\frac{11365}{10^6}+\lambda(T_\eta-\frac{73}{200})-\frac23\alpha_{\mathrm{iso}}b_*\), where \(r(\eta)\le T_\eta\) and two \(12/10^9\) table-rounding bounds give \(R(\eta)-R_{\mathrm{ex}}(\eta)\le 0\).
Substituting \(U(\eta)\ge0\), \(C\ge0\), \(F(\eta)\ge -2/2^{32}\), and \(154/10^9+\gamma\cdot 61/10^9+2/2^{32}\le 164/10^9\) into \(\mathcal R(\eta)/\eta>0\) gives the three-step chain
\[
 \begin{aligned}
  0\ <\ \frac{\mathcal R(\eta)}{\eta}&\ \le\ (1-\eta)\bigl(A_{\mathrm{ex}}(\eta)+\gamma S_{\mathrm{ex}}\bigr)+\gamma R_{\mathrm{ex}}(\eta),\\
  A_{\mathrm{ex}}(\eta)&\ \le\ \Bigl(1-\frac{2}{25}\Bigr)\alpha_{\mathrm{high}}(\bX-b_*),\qquad
  (1-\eta)S_{\mathrm{ex}}+R_{\mathrm{ex}}(\eta)\ \le\ \frac23\alpha_{\mathrm{iso}}(\bX-b_*),
 \end{aligned}
\]
where the second inequality uses \(\bZ=0\) on the \(p=2/25\) mixed spectral test and the third is~\eqref{eq:reuse-diff}.
Combining the three inequalities gives
\[
 0\ <\ \Bigl[(1-\eta)\Bigl(1-\frac{2}{25}\Bigr)\alpha_{\mathrm{high}}+\frac23\gamma\alpha_{\mathrm{iso}}\Bigr](\bX-b_*),
\]
and dividing by the strictly positive bracket yields \(\bX>b_*=112694/10^9\) for every accumulation point \(\omega\) on \(7/8\le\eta<1\).

\subsection{Low-anisotropy degree-six cover across 3 intervals and 21 controls}\label{sec:low-cover}
On \(0\le\eta\le7/8\), we dispense with multi-time insertions and combine the single-time infrared bound~\eqref{eq:ir} with two variational lower bounds and degree-six Bernstein expansions across 3 closed segments (Table~\ref{tab:low-regions}) to prove \(\bX>b_*=112694/10^9\).

\begin{table}[htbp]
\centering
\caption{The 3 closed segments covering \([0,7/8]\), variational lower bounds on \(T_\eta\), Gram divisors, and degree-six control counts (21 controls total). Segments 2 and 3 overlap on \([31/50,27/40]\).}\label{tab:low-regions}
\footnotesize
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}llrr@{}}
\toprule
Closed segment \([a_i,b_i]\) & Variational lower bound \(r_i(\eta)\) on \(T_\eta\) & Gram divisor \(2^{q_i}\) & Controls \\
\midrule
\([0,\,17/50]\) & \((285+60\,\eta)/1024\) (commuting orth.\ circuit) & \(2^{39}\) & \(7\) \\
\([17/50,\,27/40]\) & \((2659062951+963676545\,\eta)/10^{10}\) (\(d=36\) strip) & \(2^{39}\) & \(7\) \\
\([31/50,\,7/8]\) & \((2659062951+963676545\,\eta)/10^{10}\) (same \(d=36\) line) & \(2^{47}\) & \(7\) \\
\bottomrule
\end{tabular}
\end{table}

On the first segment \([0,17/50]\) we use a commuting orthogonal-gate variational circuit.
In the real Pauli representation \(P_i=2X_i^x,\ Q_i=2X_i^y,\ R_i=Q_iP_i\) of Section~\ref{sec:lower}, assigning the real skew-symmetric generator \(G_e=R_{A_r}Q_{B_{r'}}\) (\(G_e^{\mathsf T}=-G_e,\ G_e^2=-I\)) to each nearest-neighbor bond \(e=(A_r,B_{r'})\) places only \(R\) on sublattice \(A\) and only \(Q\) on sublattice \(B\), so \([G_e,G_f]=0\) for every pair of bonds \(e,f\).
Applying \(\Psi(\theta)=\prod_e(\cos\theta\,I+\sin\theta\,G_e)|0_{\mathrm{N\acute{e}el}}\rangle\) to the classical N\'eel vector (\(P_i|0_{\mathrm{N\acute{e}el}}\rangle=|0_{\mathrm{N\acute{e}el}}\rangle\)) on large periodic boxes and writing \(c=\cos2\theta,\ s=\sin2\theta\), \(P_{A_r}P_{B_{r'}}\) anticommutes only with the 4 wing bonds to give expectation \(c^4\), while \(Q_{A_r}Q_{B_{r'}}\) and \(R_{A_r}R_{B_{r'}}\) each anticommute with 3 incident bonds to give \(c^2s\).
Thus \(T_\eta\ge\frac14(c^4+(1+\eta)c^2s)\), and choosing \(\sin2\theta=s=1/4\) (\(c^2=15/16\), \(\cos\theta=(\sqrt5+\sqrt3)/4,\ \sin\theta=(\sqrt5-\sqrt3)/4\)) yields
\begin{equation}\label{eq:circuit-bound}
 T_\eta\ \ge\ \frac{285+60\,\eta}{1024}.
\end{equation}
On the second and third segments \([17/50,27/40]\) and \([31/50,7/8]\) (which overlap on \([31/50,27/40]\)), we use the \(d=36\) two-row strip lower bound from Table~\ref{tab:strip-lines}:
\begin{equation}\label{eq:v36-bound}
 10^{10}T_\eta\ \ge\ 2659062951+963676545\,\eta.
\end{equation}

The single-time low-side mixed spectral table uses frequencies \(\{13,29,59,120,241\}/100\) and corner leg \(\delta_{\mathrm{gap}}=2^{-22}\) (\(2\,808\) cells, \(70\,200\) control points, no extra pole).
In the half-bond integer table coordinates \((x,y)\) of Section~\ref{sec:local} (\(x\not\equiv0\pmod3,\ x-y\equiv0\pmod2\), reference site \(q_{\mathrm{ref}}=(2,0)\), real displacement \(((x-2)/2,-\sqrt3 y/2)\) from \(q_{\mathrm{ref}}\)), for a \(D_6\)-averaged state \(\omega\) and mixing ratio \(p\in[0,1]\), write \(L_{2s,p}(r)=(1-p)m_{2s,x}^{\mathrm{split}}(\eta;q_{\mathrm{ref}},r)+p\,m_{2s,z}^{\mathrm{split}}(\eta;q_{\mathrm{ref}},r)\) (\(s=0,1,2\)) for the even split moments from~\eqref{eq:split-moment} and \(\mu_{q,p}=(1-p)\mu_{q,x}+p\,\mu_{q,z}\) for the 17 odd-moment orbits (degree 1: \((2,0),(4,0)\); degree 3: \((2,0),(4,0),(4,2),(5,1),(7,1)\); degree 5: \((2,0),(4,0),(4,2),(5,1),(7,1),(7,3),(8,0),(8,2),(10,0),(10,2)\)).
Aggregating the initial sparse integer lists \(\mathcal E_s\) (\(169,44,12\) entries for \(s=0,1,2\)) onto canonical orbit representatives \(e_{s,r}\) and combining with the 17 rational prices \(\gamma_q\) defines the common local linear functional
\[
 W_{\mathrm{low}}(\eta,p)
 =2^{-64}\sum_{s=0}^2\sum_r e_{s,r}\,L_{2s,p}(r)+\sum_{q=1}^{17}\gamma_q\,\mu_{q,p}.
\]

\begin{lemma}[Common low-anisotropy spectral upper bound]\label{lem:wlow}
For any \(D_6\)-averaged bulk accumulation point \(\omega\) at \(0\le\eta\le1\) and any mixing weight \(0\le p\le1\) satisfying \(p\ne0\implies\eta>0\), define the physical static factor
\[
 a=a(\eta,p)=\begin{cases}1-p+p/\eta&(\eta>0),\\ 1&(\eta=0,\ p=0),\end{cases}
\]
and assume \(0<a\le2\). Then with elastic mass \(B=(1-p)\bX+p\bZ\ge0\),
\begin{equation}\label{eq:wlow-bound}
 W_{\mathrm{low}}(\eta,p)\ \le\ \alpha_{\mathrm{low}}B+\frac{13231615}{10^9}a+\frac{16150}{10^9},\qquad
 \alpha_{\mathrm{low}}=\frac{75558965652910507477317}{75557863725914323419136}.
\end{equation}
\end{lemma}
\begin{proof}
Since \(p\ne0\implies\eta>0\), convexly combining the transverse and longitudinal single-time reflection bounds with weights \((1-p,p)\) for \(\eta>0\) and using the transverse channel alone at \(\eta=0,p=0\) (avoiding any \(0/0\) division) yields \(M_{-1}(k)\preceq\frac{a}{2}\Delta(k)^{-1}\) and shows that substituting \(f/a\) into the reflected kernel \(R^0_{pq}\) before adding the diagonal seam contact \(c_p\) produces positive-semidefinite response matrices \(R\succeq0\) across all 8 channels (\tagname{Pencil/Low/Settled.lean}).
Split odd moments satisfy \(|\mu_{q,p}|\le 3^n\lfloor n/2\rfloor!\lceil n/2\rceil!/4\) (\(3/4,\,27/2,\,729\) for \(n=1,3,5\)) because a connected support of \(k+1\) sites meets at most \(3(k+1)\) bonds per step.
Quartic inverse-majorant integration over all \(2\,808\) cells plus mirror-wall contact fees totals at most \(13231615/10^9\) (scaled by \(a\)), while the two excluded corners (total area \(2^{-43}\)) plus odd-price deviations total at most \(16150/10^9\), yielding~\eqref{eq:wlow-bound}.
\end{proof}

Rounding the 17 rational prices \(\gamma_q\) to denominator \(2^{64}\) and converting the degree-5 \(\eta\)-polynomial coefficients of each axis \(z'\in\{x,z\}\) into integer charge tables \(S_{z',j}/2^{56}\) (\(j=0,\dots,5\)) incurs a rounding loss bounded by \(10^{-8}+6/2^{32}<12/10^9\), so for all \(p\in[0,1]\),
\begin{equation}\label{eq:wlow-invoice}
 \left|W_{\mathrm{low}}(\eta,p)-\Bigl[(1-p)\sum_{j=0}^5\eta^j\frac{S_{x,j}}{2^{56}}
 +p\sum_{j=0}^5\eta^j\frac{S_{z,j}}{2^{56}}\Bigr]\right|\ \le\ \frac{12}{10^9},
\end{equation}
bringing the combined constant remainder fee to \((16150+12)/10^9=16162/10^9\).

For \(0<\eta\le7/8\), choosing \(p=9\eta/100\) gives \(B=(1-\frac{9}{100}\eta)\bX\) under \(\bZ=0\) and static factor \(a(\eta,p)=1+\frac{9}{100}(1-\eta)\in(1,109/100]\).
With symmetrized nearest-neighbor correlation tables
\[
 E_0=-4\overline\omega(X_u^xX_v^x)=4\overline\omega(S_u^xS_v^x),\qquad
 E_1=-4\overline\omega(X_u^zX_v^z)=4\overline\omega(S_u^zS_v^z)\qquad
 \Bigl(\frac{2E_0+\eta E_1}{4}=-T_\eta\Bigr),
\]
degree-six Bernstein conversion coefficients \(c_{j,k}\) from~\eqref{eq:bern} (\(d=6\)) on each segment \(i\in\{0,1,2\}\) (\([a_i,b_i]\), Gram divisor \(2^{q_i}\) in Table~\ref{tab:low-regions}), 6 positive multipliers \(\lambda_{i,j}=f_{i,j}/2^{40}\) (\(j=0,\dots,5\)), stationarity tables \(Q_{i,j,0}+\eta Q_{i,j,1}=0\), and nonnegative Gram and auxiliary-pair tables \(G_{i,k}\ge0,\ P_{i,k}\ge0\), define the degree-elevation adjustment
\[
 \mathcal A_i(j,e,r)
 =-\frac{r}{2^{45}}Q_{i,j,0}-\frac{re}{2^{45}}Q_{i,j,1}
 +\frac{r\lambda_{i,j}}{2}E_0+\frac{r\lambda_{i,j}e}{4}E_1.
\]
Each control \((i,k)\) (\(k=0,\dots,6\)) is then a 22-term rational linear combination \(\sum_{n=1}^{22}q_n v_n\) (12 spectral terms, 2 nonpositive Gram and pair deductions, and 4 endpoint adjustments per side):
\begin{equation}\label{eq:low-22terms}
 \begin{aligned}
 \sum_{j=0}^5\left(\frac{c_{j,k}-\frac{9}{100}c_{j+1,k}}{2^{56}}S_{x,j}
 +\frac{\frac{9}{100}c_{j+1,k}}{2^{56}}S_{z,j}\right)
 &-\frac{1}{2^{q_i}}G_{i,k}-\frac{1}{2^{43}}P_{i,k}\\
 &+\mathcal A_i\bigl(j_L,a_i,\tfrac{6-k}{6}\bigr)
  +\mathcal A_i\bigl(j_R,b_i,\tfrac{k}{6}\bigr)
 \end{aligned}
\end{equation}
(\(j_L=\min(k,5),\ j_R=\min(\max(k-1,0),5)\)), paired with the rational constant
\[
 C_{i,k}
 =-\Bigl[\alpha_{\mathrm{low}}\bigl(1-\tfrac{9}{100}c_{1,k}\bigr)b_*
 +\tfrac{13231615}{10^9}\bigl(\tfrac{109}{100}-\tfrac{9}{100}c_{1,k}\bigr)
 +\tfrac{16162}{10^9}\Bigr]
 +\tfrac{6-k}{6}\lambda_{i,j_L}r_i(a_i)+\tfrac{k}{6}\lambda_{i,j_R}r_i(b_i).
\]
Given the integer lower bound \(z_{i,k}\le 12\sum_{n=1}^{22}m_n v_n\) at \(m_n=\lfloor2^{99}q_n\rfloor\) (with uniform table floor \(v_n\ge-2^{69}\); Appendix~\ref{sec:cert}), we certify the exact rational inequality
\begin{equation}\label{eq:low-cert-ineq}
 C_{i,k}+\frac{z_{i,k}-12N\cdot2^{69}}{12\cdot2^{99}}>0\qquad(N=22)
\end{equation}
at all 21 control points.
Summing against \(w_{6,k}(t)\ge0\) and applying the degree-5-to-6 Bernstein elevation identity \(\sum_{k=0}^6 w_{6,k}(t)\bigl[\frac{6-k}{6}g(j_L,a_i)+\frac{k}{6}g(j_R,b_i)\bigr]=\sum_{j=0}^5 w_{5,j}(t)\,g(j,\eta)\) (for \(g(j,e)\) affine in \(e=(1-t)a_i+tb_i=\eta\)) reassembles \(-\sum_{j=0}^5 w_{5,j}(t)(Q_{i,j,0}+\eta Q_{i,j,1})/2^{45}=0\) and \(\sum_{j=0}^5 w_{5,j}(t)\lambda_{i,j}(r_i(\eta)-T_\eta)\le0\), proving \(\bX>b_*\) across \(0<\eta\le7/8\).
Finally, at the XY endpoint \(\eta=0\), rather than dividing \(0/0\), we invoke Lemma~\ref{lem:wlow} separately at \(p=0\) with static factor \(a(0,0)=1<109/100\) and \(B=\bX\), combining it with the control \((i,k)=(0,0)\) (\(t=0\)) to obtain \(\bX>b_*\) directly.

\subsection{Assembly across the closed interval and proof of Theorem~2}\label{sec:scope}
\begin{proof}[Proof of Theorem~\ref{thm:xxz}]
For \(0\le\eta\le7/8\), the 21 degree-six controls across the 3 segments of Section~\ref{sec:low-cover} give \(\bX>112694/10^9\); for \(7/8\le\eta<1\), the 88 degree-seven controls across the 11 subintervals of Section~\ref{sec:four} give \(\bX>112694/10^9\); and at the isotropic endpoint \(\eta=1\), Theorem~\ref{thm:order} gives \(\bX\ge 794441/1850200110>112694/10^9\).
This covers the entire closed interval \(0\le\eta\le1\) without assuming continuity of states in \(\eta\), proving~\eqref{eq:uniform}.
The fixed-window finite-box strict bound follows immediately from Proposition~\ref{prop:window}, and longitudinal vanishing \(\bZ=0\) on \(0\le\eta<1\) (\eqref{eq:bz-zero}) is proved in Appendix~\ref{app:plane}.
\end{proof}

Table~\ref{tab:bounds} summarizes the rigorous lower bounds on \(\bX\) and on the dimensionless optical spin Drude weight \(D_\alpha/J\) (established in Section~\ref{sec:opt}) across each subregime and on all of \([0,1]\).

\begin{table}[htbp]
\centering
\caption{Rigorous lower bounds on the transverse staggered Bragg mass \(\bX\) and dimensionless optical spin weight \(D_\alpha/J\) across \([0,1]\).}\label{tab:bounds}
\footnotesize
\renewcommand{\arraystretch}{1.10}
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{.33\linewidth}@{}}
\toprule
\(\eta\) regime & Bound on \(\bX\) & Bound on \(D_\alpha/J\) & Proof ingredients \\
\midrule
Low \([0,\,7/8]\) & \(>\dfrac{112694}{10^9}\) & \(>\dfrac{169041}{10^9}\) & Orthogonal circuit \& \(d=36\) strip + 21 degree-6 controls \\
\addlinespace[3pt]
High \([7/8,\,1)\) & \(>\dfrac{112694}{10^9}\) & \(>\dfrac{169041}{10^9}\) & \(d=72,120\) strips (\(d=36\) for \(T_\eta>1/3\)) + 88 degree-7 controls \\
\addlinespace[3pt]
Isotropic \(\{1\}\) & \(\ge\dfrac{794441}{1850200110}>\dfrac{429381}{10^9}\) & \(\ge\dfrac{794441}{1233466740}>\dfrac{1288143}{2\cdot10^9}\) & \(d=120\) strip + degree-6 multi-time \& Gram two-branch (Thm.~\ref{thm:order}) \\
\cmidrule{1-4}
Full \([0,\,1]\) & \(>\dfrac{112694}{10^9}\) & \(>\dfrac{169041}{10^9}\) & Union of the three regimes (Thms.~\ref{thm:xxz} \&~\ref{thm:drude}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Ward Identity and Optical Spin Drude Weight}\label{sec:opt}
We now restore the exchange coupling \(J>0\) explicitly and prove Theorem~\ref{thm:drude}.
The proof of existence and uniqueness of \(D=D_\alpha/J\) and of the linear lower bound~\eqref{eq:ward} (\(D_\alpha/J\ge\frac32\bX\)) given in this section and Appendix~\ref{app:var} is purely analytic and assumes neither the numerical control tables of Sections~\ref{sec:lower}--\ref{sec:eta} nor any positive lower bound on \(\bX\); the numerical values of Theorems~\ref{thm:order} and~\ref{thm:xxz} enter only in the final substitution yielding~\eqref{eq:drude-bounds}.
No point-group averaging is used here: we work directly with an arbitrary bulk accumulation point \(\omega\) at fixed \(0\le\eta\le1\) and an arbitrary unit spatial vector \(\alpha=(\alpha_1,\alpha_2)\) (\(\alpha_1^2+\alpha_2^2=1\)).

\subsection{Ordered imaginary-frequency response: existence and uniqueness}
Let \(\Lambda_m=\{0,\dots,m\}^2\) (\(|\Lambda_m|=(m+1)^2\) unit cells) and assign real-space coordinates in units of the bond length to each site \((r,b)\) (\(r=(r_1,r_2)\in\bbZ^2,\ b\in\{A,B\}\)) via the sublattice shift \(\delta_A=0,\ \delta_B=1\):
\[
 x_{r,b}=\Bigl(\tfrac32(r_1+r_2)+\delta_b,\ \tfrac{\sqrt3}{2}(r_2-r_1)\Bigr).
\]
On a finite periodic box \(\Gamma_n\) with normalized ground vector \(\psi_n\) and dimensionless excitation operator \(L_n=(H_\eta-E_{0,n}I)/J\succeq0\), define for wave number \(p>0\) and dimensionless imaginary frequency \(\tilde\nu>0\) (in units of \(J\)) the longitudinal spin-density vectors of both Fourier signs and the normalized Matsubara response
\begin{equation}\label{eq:opt-response}
 \begin{aligned}
 v_\pm&=\sum_{r\in\Lambda_m,\ b\in\{A,B\}}e^{\pm\ii p\,\alpha\cdot x_{r,b}}S_{r,b}^z\psi_n,\\
 R_{n,m}(\tilde\nu,p)&=\frac{\tilde\nu^2}{2|\Lambda_m|p^2}\sum_{\pm}\operatorname{Re}\br{v_\pm,L_n(L_n^2+\tilde\nu^2 I)^{-1}v_\pm}
 \end{aligned}
\end{equation}
(summing both signs yields the real cosine and sine probes with the Kubo factor \(2\), and since each unit cell contains \(2\) sites the denominator is \(2|\Lambda_m|p^2\)).

The four limits are taken in strict order: periodic box (\(n\to\infty\)) \(\to\) spatial square cutoff (\(m\to\infty\)) \(\to\) positive wave number (\(p\downarrow0\)) \(\to\) positive dimensionless imaginary frequency (\(\tilde\nu\downarrow0\)).
Specifically, at fixed \((\eta,\omega,\alpha)\), every periodic-box ground-state sequence \(\{(\Gamma_n,\psi_n)\}\) converging locally to \(\omega\) shares a common thermodynamic limit \(h_m(\tilde\nu,p)=\lim_{n\to\infty}R_{n,m}(\tilde\nu,p)\) at each fixed \((m,p,\tilde\nu)\), followed by
\begin{equation}\label{eq:opt-limits}
 \begin{aligned}
 &g_{\tilde\nu}(p)=\lim_{m\to\infty}h_m(\tilde\nu,p),\qquad
 f(\tilde\nu)=\lim_{p\downarrow0}g_{\tilde\nu}(p),\qquad
 D=\lim_{\tilde\nu\downarrow0}f(\tilde\nu),\\
 &f(\tilde\nu)=D+\int_{(0,\infty)}\frac{\tilde\nu^2}{\tilde\nu^2+E^2}\,\dd\mu(E),
 \end{aligned}
\end{equation}
where \(\mu\) is a finite nonnegative Borel measure on \(\mathbb R\) satisfying \(\mu((-\infty,0])=0\) (allowing positive excitation energies to accumulate toward \(0\)), and \(D_\alpha=JD\) is the optical spin Drude weight in physical units.

\begin{lemma}[Existence and uniqueness of the optical atom]\label{lem:opt-exists}
For every \(0\le\eta\le1\), every bulk accumulation point \(\omega\), and every spatial vector \(\alpha\in\mathbb R^2\), there exists a unique nonnegative real number \(D\ge0\) satisfying all ordered limits and the positive-energy measure representation in~\eqref{eq:opt-limits}.
\end{lemma}
\begin{proof}
On each finite periodic quotient \(\Gamma_n\), spectral decomposition of \(L_n\succeq0\) expresses \(R_{n,m}(\tilde\nu,p)\) as a nonnegative spectral integral \(\int_{[0,\infty)}\frac{\tilde\nu^2}{\tilde\nu^2+E^2}\dd\sigma_{n,m,p}(E)\) whose weights already carry one power of \(E\ge0\).
Hence the \(k\)th moment in \(u=E^2\) is governed by \(2k+1\) nested commutators with \(H_\eta/J\).
Because an odd commutator of self-adjoint operators is skew-adjoint, the real part of the odd kernel vanishes identically outside the local patch of cell radius \(2k+1\); moreover, in the positive gauge a single local term supported on \(s\) sites meets at most \(3s\) bonds and its commutator with a single bond at most doubles its norm while adding at most one site to its support, so summing over branches shows that the \(j\)th commutator starting from a single spin has norm at most \((6(j+1))^j\) and radius at most \(j\).
Neutrality \((\sum_i S_i^z)\psi_n=0\) of the finite-volume ground state forces the all-space sum of the odd kernel to vanish.

Consequently, for each moment order \(k\), we first send \(n\to\infty\) (obtaining a limit moment sequence determined solely by local-word expectations in \(\omega\), independent of the approximating box sequence), next send \(m\to\infty\) so that fixed-offset window overlap fractions converge to \(1\) (at which point neutrality replaces the cosine factor by \(\cos(p\,\alpha\cdot(x-x'))-1\) prior to dividing by \(p^2\)), and then send \(p\downarrow0\); connected-support counting shows that each of the resulting limit moment sequences satisfies a stage-specific factorial bound \(m_j\le K[A(j+1)]^{2j}\) (\tagname{Ward/MomentLimits.lean}, \tagname{XXZ/Optical/Growth.lean}, without requiring uniform constants \(K,A\) across earlier finite volumes or wave numbers).
Set \(B=2e^3\), choose \(c>0\) with \(c^2=2BA^2\), and define the real polynomials \(a_N(u),b_N(u)\) in \(u=E^2\) and diverging constants \(d_N\) by
\begin{equation}\label{eq:poly-approx}
 a_N(u)-\ii\sqrt{u}\,b_N(u)=\prod_{j=1}^N\Bigl(1-\frac{\ii\sqrt{u}}{cj}\Bigr),\qquad
 d_N=\prod_{j=1}^N\Bigl(1+\frac{\tilde\nu}{cj}\Bigr).
\end{equation}
Exact polynomial recurrence produces a real polynomial \(P_N(u)\) in \(u\) of degree at most \(\lfloor(N-1)/2\rfloor\) satisfying
\[
 d_N\,\frac{\tilde\nu^2}{\tilde\nu^2+u}-P_N(u)=\frac{\tilde\nu^2 a_N(u)-\tilde\nu u\,b_N(u)}{\tilde\nu^2+u},
\]
whose squared right-hand side is bounded by \(a_N(u)^2+u\,b_N(u)^2=\prod_{j=1}^N(1+\frac{u}{c^2 j^2})\ge1\), so its absolute value is also bounded directly by \(\prod_{j=1}^N(1+\frac{u}{c^2 j^2})\) (\tagname{Ward/Approximation.lean}).
Expanding the finite product by subset cardinality gives the polynomial upper envelope \(\prod_{j=1}^N(1+\frac{u}{c^2 j^2})\le\sum_{j=0}^N\frac{B^{j+1}}{[c(j+1)]^{2j}}\,u^j\), whose integral against any moment sequence satisfying \(m_j\le K[A(j+1)]^{2j}\) is bounded by \(BK\sum_{j=0}^N 2^{-j}\le 2BK\) uniformly in \(N\) (giving the direct residual allowance \(2BK/d_N\) after dividing by \(d_N\)).
At each stage (\(n\to\infty\) at fixed \((m,p)\), then \(m\to\infty\) at fixed \(p>0\), and finally \(p\downarrow0\)), passing both the finite polynomial combination \(P_N(u)\) and its envelope allowance to the limit at fixed \(N\) and then dividing by \(d_N\to\infty\) (using that stage's factorial bound \(2BK/d_N\to0\)) sends the residual error to zero and establishes existence and sequence-independence of \(h_m(\tilde\nu,p),\,g_{\tilde\nu}(p),\,f(\tilde\nu)\) at every \(\tilde\nu>0\).
Weak compactness of finite nonnegative measures on the compactified interval \([0,1]\) under \(u\mapsto 1/(1+u)\) (where the adjoined endpoint \(0\) corresponds to \(u=\infty\) and contributes zero to the positive-frequency kernel), separating the \(u=0\) (\(E=0\)) atom \(D\ge0\) and transporting the open remainder to \((0,\infty)\), yields~\eqref{eq:opt-limits}, and bounded convergence as \(\tilde\nu\downarrow0\) gives uniqueness of \(D=\lim_{\tilde\nu\downarrow0}f(\tilde\nu)\).
\end{proof}

\subsection{Local second variation on energy minimizers and polynomial variational trials}
For fixed \(0\le\eta\le1\), let \(\mathcal M_\eta\) denote the convex set of unit-cell translation-invariant infinite-volume states having minimum energy density \(\mathfrak e_\eta\) (every bulk accumulation point \(\omega\) belongs to \(\mathcal M_\eta\)).
As proved in Appendix~\ref{app:var} by placing separated local Kraus operations across large rectangles and sending the rectangle area to infinity at fixed tilt and edge displacement before extracting the quadratic coefficient, every minimizer \(\varphi\in\mathcal M_\eta\) satisfies stationarity \(\varphi([H_\eta,A])=0\) and the Gaussian local variational inequality
\begin{equation}\label{eq:ward-var}
 \operatorname{Re}\varphi\bigl(A^\dagger[H_\eta/J,A]\bigr)
 -2\operatorname{Re}\varphi\bigl(B(\partial d)A\bigr)
 +\frac12\sum_e d_e^2\ \ge\ 0
\end{equation}
for every local operator \(A\), every finitely supported real edge field \(d=(d_e)\), and \(B(\partial d)=\sum_i(\partial d)_i B_i\) formed from any in-plane unit combination \(B_i=n_x\tilde S_i^x+n_y\tilde S_i^y\) (\(n_x^2+n_y^2=1\)) of the staggered physical spins \(\tilde S_{r,b}^a=\varepsilon_{r,b}S_{r,b}^a=X_{r,b}^a\) (eigenvalues \(\pm1/2\)).

Writing \(L=\ad_{H_\eta/J}\) on local operators, decompose any self-adjoint local charge operator \(\rho\) (\(\rho^\dagger=\rho\)) via an arbitrary real polynomial \(q\) into
\[
 A=\bigl(1-L^2 q(L^2)\bigr)\rho,\qquad C=Lq(L^2)\rho,\qquad \rho=A+LC.
\]
Adding~\eqref{eq:ward-var} evaluated at \(-\ii A\) to nonnegativity of the excitation energy \(\operatorname{Re}\varphi\bigl((-B/\tilde\nu-\ii\tilde\nu C)^\dagger L(-B/\tilde\nu-\ii\tilde\nu C)\bigr)\ge0\) combines the two cross terms into the equal-time spin-rotation Ward-identity commutator \(\ii\varphi([\rho,B])\) and gives
\begin{equation}\label{eq:poly-ward}
 \ii\varphi([\rho,B])-\frac12\sum_e d_e^2-\frac{1}{\tilde\nu^2}\operatorname{Re}\varphi(B\,LB)
 \ \le\ \operatorname{Re}\varphi(A^\dagger LA)+\tilde\nu^2\operatorname{Re}\varphi(C^\dagger LC).
\end{equation}
For the polynomial variational trial, defining the real polynomial \(q_N(u)=\frac{1-(a_N(u)+\tilde\nu b_N(u))/d_N}{u+\tilde\nu^2}\) in \(u\) (of degree at most \(\lfloor N/2\rfloor-1\), with \(q_1=0\)) from~\eqref{eq:poly-approx} by exact polynomial division gives for all \(u\ge0\)
\[
 d_N^2\left[\bigl(1-uq_N(u)\bigr)^2+\tilde\nu^2 u\,q_N(u)^2-\frac{\tilde\nu^2}{\tilde\nu^2+u}\right]
 =\frac{u\bigl(a_N(u)+\tilde\nu b_N(u)\bigr)^2}{\tilde\nu^2+u}\ \le\ a_N(u)^2+u\,b_N(u)^2.
\]
Crucially, at each fixed polynomial \(q\), the right-hand side of~\eqref{eq:poly-ward} defines an affine functional of \(\varphi\in\mathcal M_\eta\); summing the cosine and sine wave trials below, dividing by \(|\Lambda_m|p^2\), sending \(m\to\infty\), lifting the resulting affine bound to \(\omega\), and finally evaluating along \(q=q_N\) (\(N\to\infty\), with quadratic error bounded by \(2BK/d_N^2\to0\)) recovers \(g_{\tilde\nu}(p)\).

For each \(\varphi\in\mathcal M_\eta\), define the unit-cell one-point staggered transverse spin vector \(\mathbf v(\varphi)=(v_x(\varphi),v_y(\varphi))\) with \(v_a(\varphi)=\frac12\varphi(X_{0,A}^a+X_{0,B}^a)\) (\(|v_a(\varphi)|\le1/2\)) and its squared norm \(M(\varphi)=v_x(\varphi)^2+v_y(\varphi)^2\in[0,1/2]\) (not yet replaced by \(\bX\)).
With bond projections \(a_j=\alpha\cdot d_j\) and phase losses \(l_j(p)=1-\cos(pa_j)\) for \(p>0\), set
\begin{equation}\label{eq:lambda-P}
 \lambda_\alpha(p)=\sum_{j=1}^3 l_j(p),\qquad
 P_\alpha(p)=\sum_{j,k=1}^3\Bigl(l_j(p)+l_k(p)-1+\cos\bigl(p(a_j-a_k)\bigr)\Bigr).
\end{equation}
For each real wave \(f\in\{\cos,\sin\}\) (\(f_i=f(p\,\alpha\cdot x_i)\)), truncate the self-adjoint charge operator on sites as \(\rho_{m,f}=\sum_{i\in\Lambda_m\times\{A,B\}}f_i S_i^z\), and when \(t=\sqrt{M(\varphi)}>0\) choose the perpendicular staggered spin \(B_i=(v_x(\varphi)X_i^y-v_y(\varphi)X_i^x)/t\) and form the real edge field \(d_{f,e}=t(f_{A_e}-f_{B_e})\mathbf 1_{r_e\in\Lambda_m}\) (taking the bond difference prior to restricting the bond origin \(r_e\in\Lambda_m\), and setting \(d_{f,e}=0\) when \(t=0\)); substitute \((\rho_{m,\cos},d_{\cos})\) and \((\rho_{m,\sin},d_{\sin})\) into~\eqref{eq:poly-ward} at fixed \(q\), sum the two inequalities, and divide by \(|\Lambda_m|p^2\).
As \(m\to\infty\), the per-cell contact minus edge penalty converges to \(M(\varphi)\lambda_\alpha(p)/p^2\), while the combined squared divergence \(\bigl(\|\partial d_{\cos}\|_2^2+\|\partial d_{\sin}\|_2^2\bigr)/|\Lambda_m|\) converges to \(2M(\varphi)P_\alpha(p)\).
In the positive gauge, a first-order commutator estimate (\(12\) per site across a patch of at most \(18\) sites, giving column sum \(\le 216\)) yields the rotation-covariant bound \(\operatorname{Re}\varphi\bigl(B(\partial d)\,LB(\partial d)\bigr)\le 216\|\partial d\|_2^2\) on each component for every \(\varphi\in\mathcal M_\eta\), including conditional states.
Thus, after dividing by \(|\Lambda_m|p^2\), the \(m\to\infty\) kinetic cost is at most \(\frac{432}{\tilde\nu^2}M(\varphi)\frac{P_\alpha(p)}{p^2}\), which by \(M(\varphi)\le1/2\) is bounded above by the state-independent constant \(\frac{216}{\tilde\nu^2}\frac{P_\alpha(p)}{p^2}\).

\subsection{Remote one-site measurement and lifting to the second moment}
Because symmetry can enforce \(\mathbf v(\omega)=0\) (\(M(\omega)=0\)) in the original bulk state \(\omega\), rather than invoking simultaneous spectral decomposition of central algebra observables we lift affine bounds on \(\mathcal M_\eta\) from \(M(\varphi)\) to \(\bX\) by conditioning on a remote one-site spin measurement at a site sampled from the difference of two independent positions in \(\Lambda_m\).

Draw two unit cells \(r,r'\in\Lambda_m\) independently and uniformly, choose a sublattice \(b\in\{A,B\}\) with probability \(1/2\) at the difference cell \(r-r'\in\Lambda_m-\Lambda_m\), and measure the one-site orthogonal projections \(\frac12 I\pm X_{r-r',b}^a\) along a single fixed axis \(a\in\{x,y\}\).
As \(m\to\infty\), the distribution of \(r-r'\) escapes every finite set (so commutator overlap with any fixed local test word vanishes) and becomes asymptotically translation invariant.
Fixing a single common nonprincipal auxiliary ultrafilter on \(\mathbb N\) extending the cofinite filter \(m\to\infty\) (\tagname{atTop}) across all states \(\varphi\in\mathcal M_\eta\) (independent of the original filters used for the \(n,m,p,\tilde\nu\) optical limits; we do not assume convergence of conditional states along the full sequence \(m\to\infty\)) selects limiting positive and negative branches so that \(\beta_a(\varphi)\) below is affine on \(\mathcal M_\eta\) and decomposes any \(\varphi\in\mathcal M_\eta\) as a convex combination \(\varphi=p_+ u+p_- v\) of two normalized minimizers \(u,v\in\mathcal M_\eta\) (\(p_++p_-=1\); linearity and minimality of the energy density keep every positive-weight branch inside \(\mathcal M_\eta\), while a zero-weight branch is formally represented by \(\varphi\) itself).

Defining the coherent second moment \(\beta_a(\varphi)\) along axis \(a\in\{x,y\}\) as the staggered polarization of the unnormalized positive branch minus \(\frac12 v_a(\varphi)\), direct algebra and convex variance give
\begin{equation}\label{eq:branch-var}
 p_+\bigl(v_a(u)-v_a(\varphi)\bigr)=\beta_a(\varphi)-v_a(\varphi)^2,\qquad
 M(\varphi)+\bigl(\beta_a(\varphi)-v_a(\varphi)^2\bigr)^2\ \le\ p_+ M(u)+p_- M(v)
\end{equation}
(at both endpoints \(p_+=0\) and \(p_+=1\), the positive-weight branch coincides with \(\varphi\), both sides of the first identity vanish, and the second holds with equality; for \(0<p_+<1\) it follows from \(p_+p_-(v_a(u)-v_a(v))^2=\frac{(p_+(v_a(u)-v_a(\varphi)))^2}{p_+(1-p_+)}\ge(\beta_a(\varphi)-v_a(\varphi)^2)^2\)).

\begin{lemma}[Lifting affine bounds by a supremum-defect argument]\label{lem:defect-lift}
Let \(F\colon\mathcal M_\eta\to\mathbb R\) be an affine functional and \(c\ge0\) a constant such that \(F(\varphi)\ge c\,M(\varphi)\) for all \(\varphi\in\mathcal M_\eta\).
Then \(F(\varphi)\ge c\bigl(\beta_x(\varphi)+\beta_y(\varphi)\bigr)\) for all \(\varphi\in\mathcal M_\eta\).
\end{lemma}
\begin{proof}
The case \(c=0\) is immediate; for \(c>0\), replace \(F\) by \(F/c\) so that \(F\ge M\), and set \(d(\varphi)=\beta_x(\varphi)+\beta_y(\varphi)-F(\varphi)\).
Suppose toward a contradiction that \(\varepsilon=d(w)>0\) for some \(w\in\mathcal M_\eta\).
Because each \(\beta_a\) is bounded and \(F\ge M\ge0\) with \(M\le1/2\), the supremum \(s=\sup_{\varphi\in\mathcal M_\eta}(d(\varphi)+\varepsilon M(\varphi))\) is finite and satisfies \(s\ge d(w)+\varepsilon M(w)\ge\varepsilon\).
Let \(\delta=\min\{\varepsilon/4,\,\varepsilon(\varepsilon/8)^2\}>0\) and choose \(\varphi\in\mathcal M_\eta\) with \(d(\varphi)+\varepsilon M(\varphi)>s-\delta\); since \(\varepsilon M(\varphi)\le\varepsilon/2\) and \(s\ge\varepsilon\), this implies \(d(\varphi)>s-\delta-\varepsilon/2\ge\varepsilon/4\).
Combined with \(F(\varphi)\ge M(\varphi)=v_x(\varphi)^2+v_y(\varphi)^2\), we obtain \(\sum_{a\in\{x,y\}}(\beta_a(\varphi)-v_a(\varphi)^2)\ge d(\varphi)>\varepsilon/4\), so \(\beta_a(\varphi)-v_a(\varphi)^2>\varepsilon/8\) on at least one axis \(a\in\{x,y\}\).
Decomposing \(\varphi=p_+ u+p_- v\) (\(u,v\in\mathcal M_\eta\)) along that axis \(a\), affinity of \(d\) preserves \(p_+ d(u)+p_- d(v)=d(\varphi)\) while~\eqref{eq:branch-var} gives \(p_+ M(u)+p_- M(v)>M(\varphi)+(\varepsilon/8)^2\).
Hence the branch average of \(d+\varepsilon M\) strictly exceeds \(s-\delta+\varepsilon(\varepsilon/8)^2\ge s\), contradicting the definition of \(s\).
\end{proof}

At the original bulk state \(\omega\in\mathcal M_\eta\), without placing any extra hypotheses on conditional states, the square-window F\o lner limit (Proposition~\ref{prop:window}) and \(z\)-axis spin-rotation symmetry identify \(\beta_x(\omega)=\beta_y(\omega)=\bX\).
First, for each fixed polynomial \(q\), we apply Lemma~\ref{lem:defect-lift} with \(c=\lambda_\alpha(p)/p^2\ge0\) to the affine functional on \(\mathcal M_\eta\) formed by adding the constant \(\frac{216}{\tilde\nu^2}\frac{P_\alpha(p)}{p^2}\) to the \(m\to\infty\) normalized polynomial trial, and substitute \(\beta_x(\omega)+\beta_y(\omega)=2\bX\) at \(\varphi=\omega\).
We then set \(q=q_N\) and send \(N\to\infty\) (applying the integrated envelope bound \(2BK\) from Lemma~\ref{lem:opt-exists} to the quadratic trial estimate above, giving error at most \(2BK/d_N^2\to0\)) to obtain for every fixed \(\tilde\nu>0\) and \(p>0\):
\begin{equation}\label{eq:plane-ward}
 g_{\tilde\nu}(p)\ \ge\ \frac{\lambda_\alpha(p)}{p^2}\,2\bX-\frac{216}{\tilde\nu^2}\frac{P_\alpha(p)}{p^2}.
\end{equation}
For any unit vector \(\alpha\), the three honeycomb bond projections \(a_j=\alpha\cdot d_j\) satisfy \(\sum_{j=1}^3 a_j=0\) and \(\sum_{j=1}^3 a_j^2=\frac32\), so Taylor expansion of~\eqref{eq:lambda-P} as \(p\downarrow0\) gives
\[
 \lim_{p\downarrow0}\frac{\lambda_\alpha(p)}{p^2}=\frac12\sum_{j=1}^3 a_j^2=\frac34,\qquad
 \lim_{p\downarrow0}\frac{P_\alpha(p)}{p^2}=0
\]
(\(P_\alpha(p)=O(p^4)\)).
Sending \(p\downarrow0\) at fixed \(\tilde\nu>0\) eliminates the second term and gives \(f(\tilde\nu)\ge 2\bX\cdot\frac34=\frac32\bX\); taking \(\tilde\nu\downarrow0\) last proves \(D=D_\alpha/J\ge\frac32\bX\) (\eqref{eq:ward}).
Substituting the lower bounds on \(\bX\) from Theorems~\ref{thm:order} and~\ref{thm:xxz} yields~\eqref{eq:drude-bounds}, completing the proof of Theorem~\ref{thm:drude}.\hfill\(\square\)

\subsection{Physical interpretation: zero-frequency atom and real-frequency conductivity}\label{sec:opt-atom}
The proof of Theorem~\ref{thm:drude} is complete as of the preceding subsection; here we briefly record the physical relation between \(D_\alpha=JD\) in~\eqref{eq:opt-limits} and real-frequency optical spin conductivity (this analytic continuation and comparison with standard current-current Kubo formulas or finite-volume flux stiffness is physical context and is not part of the formal Lean~4 specification).

Setting \(\tilde\mu=D\delta_0+\mu\) on \([0,\infty)\) in~\eqref{eq:opt-limits} gives \(f(\tilde\nu)=\int_{[0,\infty)}\frac{\tilde\nu^2}{\tilde\nu^2+E^2}\dd\tilde\mu(E)\) since \(\mu(\{0\})=0\), identifying \(D=\tilde\mu(\{0\})\) as the exact mass of the zero-energy atom.
Restoring physical energy units via the pushforward measure \(\mathcal W\) on \((0,\infty)\) (\(\int_{(0,\infty)}\phi(E)\dd\mathcal W(E)=J\int_{(0,\infty)}\phi(J\tilde E)\dd\mu(\tilde E)\)) and defining on the upper half-plane \(\operatorname{Im}z>0\)
\begin{equation}\label{eq:sigma-upper}
 \sigma_\alpha(z)=\frac{\ii D_\alpha}{z}+\frac{\ii}{2}
 \int_{(0,\infty)}\left(\frac1{z-E}+\frac1{z+E}\right)\dd\mathcal W(E),
\end{equation}
one has \(\sigma_\alpha(\ii J\tilde\nu)=f(\tilde\nu)/\tilde\nu\) along the positive imaginary axis \(z=\ii J\tilde\nu\) (\(\tilde\nu>0\)).
Approaching the real axis \(z=u+\ii\epsilon\) (\(u\in\mathbb R,\ \epsilon\downarrow0\)), weak convergence of the Poisson kernel \(\operatorname{Re}\frac{\ii}{u-E+\ii\epsilon}=\frac{\epsilon}{(u-E)^2+\epsilon^2}\rightharpoonup\pi\delta_E(u)\) shows that the weak limiting measure of \(\operatorname{Re}\sigma_\alpha(u+\ii\epsilon)\dd u\) carries an atom of mass \(\pi JD=\pi D_\alpha\) at \(u=0\), matching the per-site optical Drude-weight convention motivated by Kohn~\cite{kohn} and Scalapino, White, and Zhang~\cite{swz}.

\section{Conclusion}\label{sec:conc}
We have proved ground-state N\'eel long-range order and ballistic optical spin transport across the entire closed easy-plane-to-isotropic interval \(0\le\eta\le1\) of the spin-\(1/2\) nearest-neighbor antiferromagnetic XXZ model on the two-dimensional honeycomb lattice, completing the proof of magnetic order throughout the closed interval \(0\le\eta\le1\) beyond the regimes previously established by Ozeki, Nishimori, and Tomita~\cite{ont} and Goel~\cite{goel}.
Our theorems hold for every accumulation point of arbitrary periodic-box ground states as the shortest period diverges, without assuming symmetry-breaking external fields, uniform spectral gaps, reflection symmetry of individual periodic quotients, or uniqueness of infinite-volume ground states.
At the isotropic Heisenberg point \(\eta=1\) we obtain \(\bX\ge 794441/1850200110>429381/10^9\) (Theorem~\ref{thm:order}), and throughout \(0\le\eta\le1\) we obtain the uniform strict bound \(\bX>112694/10^9\) (along with the same strict finite-window bound on sufficiently large periodic boxes) together with exact vanishing \(\bZ=0\) on \(0\le\eta<1\) (Theorem~\ref{thm:xxz}).
For the optical spin Drude weight defined by ordered periodic-box, window, momentum, and imaginary-frequency limits, we prove unique existence and \(D_\alpha/J\ge\frac32\bX>169041/10^9\) in every unit spatial direction \(\alpha\), sharpening to \(\ge 794441/1233466740\) at \(\eta=1\) (Theorem~\ref{thm:drude}).
The proofs of all main theorems have been formally verified in Lean~4 (Appendix~\ref{sec:cert}).

Four technical ingredients underpin the proof: (i) zero-temperature mirror-doubling comparison on an open two-row strip coupled to 6-symbol auxiliary windows, paired with exact Kraus reset completion of quantized MPS transfers; (ii) orthogonal-block operator-norm bounds on sixth-order Pauli expansions over the 64-site, 81-bond ball, combined with cellwise quartic inverse majorants and 20-block integer Gram factors to close the two-branch split around \(T_1\le 73/200\); (iii) the noncommutative finite-window rotation recurrence \(4\bZ\le 1/\sqrt{n+1}\) on \(0\le\eta<1\), paired with 21 degree-six and 88 division-free degree-seven Bernstein controls across \([0,1]\); and (iv) an elementary linear Drude-weight lower bound \(D_\alpha/J\ge\frac32\bX\) obtained via remote one-site spin conditioning at cell differences \(r-r'\) and a supremum-defect lifting argument.

Natural directions for future work include comparing our thermodynamic-limit-first ordered imaginary-frequency optical atom with finite-volume static twisted-boundary spin stiffness, narrowing the quantitative gap between our rigorous lower bound at \(\eta=1\) and the quantum Monte Carlo estimate \(\bX\approx0.024\)~\cite{low} via wider strips and higher-order multi-time probes, and extending the method to frustrated perturbations of the honeycomb antiferromagnet.

\appendix
\section{Ground State and Vanishing of Longitudinal Staggered Order in the Easy-Plane Regime}\label{app:plane}
Let \(0\le\eta<1\) and work in units where \(J=1\).
Here we prove global uniqueness, neutrality, and unit-cell translation invariance of finite periodic-box ground states (stated in Section~\ref{sec:model}) together with \(\bZ=b_z=0\) (\eqref{eq:bz-zero} of Theorem~\ref{thm:xxz}), without assuming any numerical control tables or any lower bound on finite-volume excitation gaps.

\paragraph{Positive gauge and global uniqueness of finite-box ground states.}
On a finite periodic quotient \(\Lambda=\bbZ^2/\Gamma\), take the orthonormal basis of \(2S_i^x\)-eigenconfigurations \(\sigma=(s_i)\in\{\pm1\}^{\text{sites}}\).
With sublattice sign \(\varepsilon_i\) (\(+1\) on \(A\), \(-1\) on \(B\)), define the diagonal unitary gauge \(G_\sigma=\prod_{i\colon s_i=1}\ii\varepsilon_i\) and write wavefunctions as \(\psi=Gu\).
In this gauge, twice the staggered physical spins \(2X_i^x,2X_i^y,2X_i^z\) (which we denote in this appendix by \(\widetilde X_i,\widetilde Y_i,\widetilde Z_i\), each of norm \(1\)) act respectively as diagonal multiplication by \(\varepsilon_i s_i\), a plain single-bit flip \(Q_i\), and \(-\ii s_i Q_i\), so up to an additive constant each bond term of \(2H_\eta/J\) becomes
\[
 H_{ij}=\tfrac12\bigl(I-\widetilde X_i\widetilde X_j-\widetilde Y_i\widetilde Y_j-\eta \widetilde Z_i\widetilde Z_j\bigr).
\]
Its off-diagonal part is the two-site flip \(-r_{ij}(\sigma)Q_iQ_j\), whose amplitude \(r_{ij}(\sigma)=(1-\eta s_is_j)/2\) satisfies across \(0\le\eta<1\) the uniform strict lower bound
\[
 r_{ij}(\sigma)\ \ge\ \delta=\frac{1-\eta}{2}>0.
\]
Taking entrywise absolute values \(|u|\) therefore never increases the Rayleigh quotient, and vanishing of a ground vector at any configuration propagates under every nearest-neighbor two-site flip \(Q_iQ_j\); composing one two-site flip on each edge of a simple path of length \(\ell\) between two sites (\(\ell\) two-site flips in total) flips every interior vertex twice and flips only the two endpoints (matching their transposition when they carry opposite signs, whereas equal-sign configurations are invariant under the transposition), so zeros propagate under arbitrary site permutations.

Let \(d\) be the product of single-cell spin singlets; \(d\) is supported on configurations of opposite signs within every cell (each of which is a site permutation of the classical N\'eel configuration \(N\)), on which \(G_\sigma\) equals a constant phase times the dimer sign.
For any ground vector \(v\) (in the original basis), \(v(N)=0\) propagates across the support of \(d\) to force \(\br{d,v}=0\).
Conversely, if \(v(N)\neq0\), then \(u=G|G^\dagger v|\) also belongs to the ground-state subspace with \(u(N)\neq0\) and \(\br{d,u}\neq0\); since \(w=u(N)v-v(N)u\) lies in the ground-state subspace and satisfies \(w(N)=0\), the forward implication just proved gives \(0=\br{d,w}=u(N)\br{d,v}-v(N)\br{d,u}\), whence \(\br{d,v}\neq0\).
Applying the contrapositive (\(\br{d,v'}=0\implies v'(N)=0\) for every ground vector \(v'\)) to \(v'=Tv\), where \(T=2\sum_i S_i^z\) commutes with \(H_\eta\) in the original basis (preserving the ground-state subspace) and satisfies \(Td=0\) so \(\br{d,Tv}=\br{Td,v}=0\), proves \((Tv)(N)=0\) for every ground vector \(v\).
Evaluating \((Tu)(N)=0\) on \(u=G|G^\dagger v|\), where all single-flip neighbors of \(N\) carry aligned gauge phases, shows that if \(v(N)=0\) then every 1-flip neighbor of \(N\) vanishes as well, and 2-flip propagation plus induction over the hypercube forces \(v=0\).
Consequently, for any normalized ground vector \(\psi\) (\(\psi(N)\neq0\)) and any other ground vector \(u\), the linear combination \(u-(u(N)/\psi(N))\psi\) lies in the ground-state subspace and vanishes at \(N\), hence vanishes identically (\(u=(u(N)/\psi(N))\psi\), \tagname{XXZ/Unique.lean}); this immediately proves global uniqueness up to phase, neutrality \(T\psi=0\) (equivalently \(\widetilde T u_{\mathrm{gs}}=0\) for \(u_{\mathrm{gs}}=G^\dagger\psi\) and \(\widetilde T=G^\dagger T G\)), and unit-cell translation invariance (which fixes \(N\)).

\paragraph{Phase comparison along fixed lattice paths at low excitation energy.}
In the positive gauge above, define the dimensionless excitation matrix \(L=2G^\dagger(H_\eta-E_{\mathrm{gs}}I)G/J\succeq0\) (carrying a factor \(2\) relative to \(L_n\) in Section~\ref{sec:opt}, matching~\eqref{eq:H} and \(H_{ij}\) above) and let \(\mathcal E(v)=\br{v,Lv}\) denote its quadratic form.
Because every site has \(3\) labeled incident bonds (counting parallel quotient bonds with multiplicity), single-flip commutator bounds with \(L\) and the product rule imply that for every nearest-neighbor two-site flip \(F=Q_iQ_j\) and every vector \(v\),
\[
 \mathcal E(Fv)\ \le\ \mathcal E(v)+24\|v\|^2
\]
uniformly in the box size.

\begin{lemma}[Decay of mixed two-site expectations at low energy]\label{lem:imag}
Let \(0\le\eta<1\), and write the polar decomposition of any positive-gauge complex vector \(v\) as \(v_\sigma=a_\sigma p_\sigma\) (\(a_\sigma=|v_\sigma|\ge0,\ |p_\sigma|=1\), with \(p_\sigma=1\) if \(v_\sigma=0\)).
Define the squared phase discrepancy under a configuration permutation \(\pi\) by \(d_v(\pi)=\sum_\sigma a_\sigma^2|p_{\pi\sigma}-p_\sigma|^2\).
For any two distinct sites \(i\neq j\) joined by a fixed lattice path, along periodic boxes into which the path embeds injectively with \(\sup\|v\|<\infty\) and \(\mathcal E(v)\to0\), one has \(d_v(Q_jQ_i)\to0\) and \(\operatorname{Re}\br{v,\widetilde Y_i\widetilde Z_j v}\to0\).
\end{lemma}
\begin{proof}
Because \(\mathcal E(v)-\mathcal E(a)\) is a sum of nonnegative bond terms, any single-bond flip \(F=Q_{i'}Q_{j'}\) satisfies
\begin{equation}\label{eq:phase-diff}
 \delta\sum_\sigma a_\sigma a_{F\sigma}|p_\sigma-p_{F\sigma}|^2\ \le\ 2\mathcal E(v).
\end{equation}
For any \(t\ge1\), let \(r=w_+\) be the entrywise positive part of \(w=Fa-ta\).
Whenever \(w_\sigma>0\) one has \(w_{F\sigma}\le -tw_\sigma\); applying the absolute-value energy bound to \(w\) together with \(\mathcal E(Fa)\le\mathcal E(a)+24\|v\|^2\le\mathcal E(v)+24\|v\|^2\) yields
\[
 \delta t\|r\|^2\ \le\ (1+t^2)\mathcal E(v)+24\|v\|^2.
\]
Combining \(a_\sigma^2\le 2ta_\sigma a_{F\sigma}+r_{F\sigma}^2\) and \(|p_{F\sigma}-p_\sigma|^2\le4\) with~\eqref{eq:phase-diff} bounds a single bond by
\begin{equation}\label{eq:d-one-edge}
 d_v(F)\ \le\ \frac{4t}{\delta}\mathcal E(v)+4\|r\|^2,
\end{equation}
while composing with any permutation \(\pi\) via \(|p_{\pi F\sigma}-p_\sigma|^2\le 2|p_{F\sigma}-p_\sigma|^2+2|p_{\pi F\sigma}-p_{F\sigma}|^2\) and \(\tau=F\sigma\) gives
\begin{equation}\label{eq:d-step}
 d_v(\pi F)\ \le\ 2d_v(F)+4t^2 d_v(\pi)+16\|r\|^2.
\end{equation}
Composing two-site flips along a fixed path of length \(\ell\) from \(i\) to \(j\) cancels interior flips in pairs to yield \(Q_jQ_i\) (\tagname{XXZ/Path.lean}).
Without rescaling \(v\), let \(M=\sup\|v\|<\infty\): at any fixed \(t\ge1\), \(\mathcal E(v)\to0\) gives \(\limsup\|r\|^2\le 24M^2/(\delta t)\), so~\eqref{eq:d-one-edge} yields \(\limsup d_v(F)\le 96M^2/(\delta t)\) and sending \(t\to\infty\) proves \(d_v(F)\to0\) on each bond.
Assuming \(d_v(\pi)\to0\) at path length \(\ell-1\),~\eqref{eq:d-step} at fixed \(t\ge1\) gives \(\limsup d_v(\pi F)\le 384M^2/(\delta t)\), and sending \(t\to\infty\) completes the induction to prove \(d_v(Q_jQ_i)\to0\).
Finally, \(|\operatorname{Re}\br{v,\widetilde Y_i\widetilde Z_jv}|^2\le M^2 d_v(Q_jQ_i)\) completes the proof.
\end{proof}

\paragraph{Two-window decoupling and noncommutative rotation recurrence.}
Fix a bulk accumulation point \(\omega\) and an approximating sequence \(\{(\Gamma_k,\psi_k)\}\) converging locally to \(\omega\), with positive-gauge ground vectors \(u_k=G^\dagger\psi_k\ge0\).
On a square unit-cell window \(R\) containing \(N_R=2|R|\) sites, define the window averages \(\widetilde X_R=N_R^{-1}\sum_{i\in R}\widetilde X_i\), \(\widetilde Y_R=N_R^{-1}\sum_{i\in R}\widetilde Y_i\), and \(\widetilde Z_R=N_R^{-1}\sum_{i\in R}\widetilde Z_i\), each of operator norm \(\le1\); on \(u_k\), \(\|\widetilde X_R u_k\|^2=4\br{\psi_k,m_x(R)^2\psi_k}\) and \(\|\widetilde Z_R u_k\|^2=4\br{\psi_k,m_z(R)^2\psi_k}\).
For any two nonempty finite windows \(E,F\) and axis \(a\in\{x,z\}\), write \(M_{a,E}=\omega(m_a(E)^2)\) and \(\mu_a(E,F)=\omega(m_a(E)m_a(F))\).
Given any \(\varepsilon>0\), choose a large square \(D\) such that \(|(D+r)\setminus D|/|D|\le\varepsilon\) for all \(r\in E\cup F\); averaging \(\omega\bigl((2m_a(D)-m_a(E+u)-m_a(F+u))^2\bigr)\ge0\) uniformly over \(u\in D\) and applying the boundary shift bound of Proposition~\ref{prop:window} to both \(E\) and \(F\) yields \(4M_{a,D}\le M_{a,E}+M_{a,F}+2\mu_a(E,F)+8\varepsilon\) (\tagname{XXZ/Spatial.lean}), so \(M_{a,D}\ge b_a\) and \(\varepsilon\downarrow0\) prove \(4b_a\le M_{a,E}+M_{a,F}+2\mu_a(E,F)\).
Hence \(4M_{a,E}+4M_{a,F}-8\mu_a(E,F)\le 8(M_{a,E}-b_a)+8(M_{a,F}-b_a)\) (extending from \(\widetilde X\) to \(\widetilde Y\) by \(z\)-axis spin rotation \(\widetilde T u_k=0\)).

On boxes \(\Gamma_k\) into which squares \(R\) and \(m\) embed injectively, define the trial vectors \(v_\pm=(\widetilde Y_R\pm\widetilde Z_R)u_k\), which satisfy \(\|v_\pm\|^2\le4\) and \(\mathcal E(v_\pm)\le 96/N_R\) (each bond double commutator touches at most 2 sites), and define the comparison quadratic form \(P_m(v)=\operatorname{Re}\br{\widetilde Y_m v,\widetilde Z_m v}\).
Polarizing \(P_m(v_+)-P_m(v_-)\) (rather than subtracting the vectors \(v_\pm\)) and replacing window \(m\) by \(R\) via Cauchy--Schwarz and \(\|[\widetilde Y_R,\widetilde Z_R]\|\le 2/N_R\) gives the finite-volume inequality (\tagname{XXZ/Probes.lean})
\[
 \begin{aligned}
 4\|\widetilde Y_R\widetilde Z_R u_k\|^2\ \le\ {}&P_m(v_+)-P_m(v_-)+\frac{4}{N_m}+\frac{16}{N_R}\\
 &+4\bigl\|(\widetilde Y_R-\widetilde Y_m)u_k\bigr\|+4\bigl\|(\widetilde Z_R-\widetilde Z_m)u_k\bigr\|.
 \end{aligned}
\]
Given any \(\varepsilon>0\), we first choose a comparison square \(m\) large enough that both \(4/N_m\) and the bulk F\o lner excesses \(M_{x,m}-\bX,\ M_{z,m}-\bZ\) are small; next we choose \(R_0(m,\varepsilon)\) so that for every \(R\ge R_0(m,\varepsilon)\), both \(16/N_R\) and \(M_{a,R}-b_a\) are small and the energy bound \(\mathcal E(v_\pm)\le 96/N_R\) makes \(|P_m(v_\pm)|\) uniformly small across the fixed square \(m\) (diagonal terms \(i=j\) satisfy \(\operatorname{Re}\br{v,\widetilde Y_i\widetilde Z_i v}=0\) identically, while the finitely many off-diagonal pairs \(i\neq j\) vanish by Lemma~\ref{lem:imag}); finally, for each such \(R\ge R_0(m,\varepsilon)\), taking \(k\ge k_0(m,R,\varepsilon)\) along \(\{(\Gamma_k,\psi_k)\}\) proves
\[
 \lim_{R\to\infty}\lim_{k\to\infty}\|\widetilde Y_R \widetilde Z_R u_k\|^2=0,\qquad
 \lim_{R\to\infty}\lim_{k\to\infty}\|\widetilde X_R \widetilde Z_R u_k\|^2=0
\]
(the second limit follows by \(z\)-axis spin rotation on vectors satisfying \(\widetilde T(\widetilde Z_R u_k)=0\)).

Finally, fix \(n\in\mathbb N\) and a square window \(R\), set \(e=2/N_R\) and \(S=I-\widetilde X_R^2\) (\(0\preceq S\preceq I\)), and define on \(u=u_k\):
\[
 \ell_n=\operatorname{Re}\br{u,S^n u},\qquad
 C_n=\operatorname{Re}\br{\widetilde Y_R^2 u,S^n u},\qquad
 D_n=C_n+\frac{\ell_{n+1}}{2n+1}.
\]
Because \(\widetilde Y_R\) entrywise majorizes \(\widetilde Z_R\) in absolute value and \(u\ge0,\ S\ge0\), one has \(C_n\ge\operatorname{Re}\br{\widetilde Z_R^2 u,S^n u}\).
In the positive gauge, the infinitesimal spin-rotation derivation \(\partial A=[\widetilde T,A]/(2\ii)\) satisfies \(\partial\widetilde X_R=\widetilde Y_R,\ \partial\widetilde Y_R=-\widetilde X_R,\ \partial\widetilde Z_R=0\), and noncommutative commutator tracking (\(\|[\widetilde X_R,\widetilde Y_R]\|\le e\)) gives \(\|\partial(\widetilde X_R S^n)-((2n+1)\widetilde Y_R S^n-2n\widetilde Y_R S^{n-1})\|\le n(2n+1)e\) for \(n\ge1\).
Substituting this into \(\partial(\widetilde Y_R\widetilde X_R S^n)\) and using \(\widetilde T u=0\) yields \(D_0=1\) and the recurrence
\[
 D_n\ \le\ \frac{2n}{2n+1}D_{n-1}+ne,\qquad\text{whence}\qquad
 D_n\ \le\ \frac{1}{\sqrt{n+1}}+n(n+1)e.
\]
Bounding the difference between \(\|\widetilde Z_R u\|^2\) and \(\operatorname{Re}\br{\widetilde Z_R^2 u,S^n u}\le C_n\le D_n\) by expanding \(I-S^n\) on \(\widetilde Z_R u\) (iterating \(\|\widetilde X_R^2\widetilde Z_R u\|\le\|\widetilde X_R\widetilde Z_R u\|\)) and using \(\|[\widetilde Z_R,S^n]\|\le 2ne\) gives the finite-volume inequality
\begin{equation}\label{eq:finite-plane-bound}
 \|\widetilde Z_R u\|^2\ \le\ \frac{1}{\sqrt{n+1}}+\bigl(n(n+1)+2n\bigr)e+n\|\widetilde X_R \widetilde Z_R u\|.
\end{equation}
Holding \(n\) fixed, taking \(k\to\infty\) along \(\{(\Gamma_k,\psi_k)\}\) first at fixed \(R\), and then sending \(R\to\infty\) (\(e=2/N_R\to0\) and \(\lim\|\widetilde X_R\widetilde Z_R u_k\|=0\)) yields by Proposition~\ref{prop:window}
\[
 4\bZ\ \le\ \frac{1}{\sqrt{n+1}}
\]
for every \(n\in\mathbb N\). Since \(\bZ\ge0\), sending \(n\to\infty\) proves \(\bZ=0\) (\eqref{eq:bz-zero}).
At \(\eta=1\) one has \(\delta=(1-\eta)/2=0\), so this argument applies strictly to \(0\le\eta<1\).

\section{Local Second Variation and Stationarity on Energy Minimizers}\label{app:var}
We prove the Gaussian local variational inequality~\eqref{eq:ward-var} and stationarity \(\varphi([H_\eta,A])=0\) across the convex set \(\mathcal M_\eta\) of minimum-energy-density translation-invariant states (\(0\le\eta\le1\)) used in Section~\ref{sec:opt}.
Let \(B_i=n_x X_i^x+n_y X_i^y\) (\(n_x^2+n_y^2=1\), \(X_i^a=\varepsilon_i S_i^a\)) and \(B(\partial d)=\sum_i(\partial d)_i B_i\) for any finitely supported real edge field \(d=(d_e)\).
We show that for every \(\varphi\in\mathcal M_\eta\) and every local operator \(A\), \(\varphi([H_\eta,A])=0\) and
\begin{equation}\label{eq:var}
 \operatorname{Re}\varphi\bigl(A^\dagger[H_\eta/J,A]\bigr)
 -2\operatorname{Re}\varphi\bigl(B(\partial d)A\bigr)
 +\frac12\sum_e d_e^2\ \ge\ 0.
\end{equation}

\paragraph{Row-reflection cancellation of edge displacements and perimeter error bound.}
Consider the dimensionless displaced Hamiltonian \(H_\eta(d)/J=H_\eta/J-B(\partial d)+\frac12\sum_e d_e^2=\sum_{r,j}h_{r,j}(d_{r,j})\), written as the sum of dimensionless displaced bond terms \(h_{r,j}(d_{r,j})\) over cells \(r\in\bbZ^2\) and bond directions \(j\in\{0,1,2\}\).
First rotate the spin axes about the \(z\)-axis so that the unit in-plane direction \((n_x,n_y)\) of \(B_i\) aligns with the diagonal transverse axis of the real bipartite zigzag representation (\tagname{Thermo/Probe.lean}); in this positive phase gauge, sublattice inversion identifies the real matrix energy with the physical XXZ energy and taking entrywise absolute values of complex amplitudes never increases the displaced energy.
Writing \(z,w\) for the diagonal transverse spins across a mirror-bisected bond and \(r-s\) for the bond displacement, completing the square gives
\[
 -zw-(r-s)(z-w)+\tfrac12(r-s)^2
 =-(z-r)(w-s)-rz+\tfrac12 r^2-sw+\tfrac12 s^2,
\]
so reflecting one half-system across the cut sets \(r=s\) and cancels the transverse displacement along the seam.
Adjoining an auxiliary positive \(\ell^1\) penalty \(+c\sum_e|d_e|\) makes the asymptotic lower bound immediate at \(c=1\) from the undisplaced ground-state energy density \(\mathfrak e_\eta\).
On large reflection-symmetric rectangles, exempting axis \(j\in\{0,1,2\}\) from the auxiliary penalty and choosing among all minimizers \((u,d)\) of the exempted objective one that minimizes the total squared displacement \(\sum_e d_e^2\) across all bonds (\tagname{Zigzag/Minimum.lean}, \tagname{Zigzag/Erase.lean}), if any seam bond has \(d_e\neq0\) then the mean squared displacement of the two mirror-reflected copies is strictly smaller than that of \((u,d)\), forcing \(d_e=0\) on the seam and eliminating the auxiliary term along direction \(j\); averaging the three directional elimination estimates replaces the penalty coefficient \(c\) by \(\frac23 c\) (\tagname{Zigzag/Contract.lean}).
Iterating \(k\) times reduces the coefficient to \((2/3)^k\), which for \(|d_e|\le M_0\) leaves a per-cell error bounded by \(3M_0(2/3)^k\to0\) as \(k\to\infty\), showing that the displaced energy density cannot fall below \(\mathfrak e_\eta\).
Embedding this comparison into sufficiently large periodic quotients up to a perimeter bond cost (\tagname{Zigzag/Probe.lean}, \tagname{Thermo/Probe.lean}) proves that for every bound \(M_0\ge0\) and every \(\varepsilon>0\), there exists \(k_0\) such that on every rectangular cell patch \(\mathcal P_l=\{0,\dots,l-1\}\times\{0,\dots,2l-1\}\) with \(l>k_0\) (\(|\mathcal P_l|=2l^2\) unit cells) and every displacement field satisfying \(|d_{r,j}|\le M_0\) on bonds originating in \(\mathcal P_l\),
\begin{equation}\label{eq:uniform-box-var}
 \sum_{r\in\mathcal P_l}\sum_{j=0}^2 h_{r,j}(d_{r,j})\ \succeq\ \bigl(2l^2(\mathfrak e_\eta-\varepsilon)-9l(2+M_0)\bigr)I.
\end{equation}

\paragraph{Exact scalar-identity Kraus family, second variation, and stationarity.}
Every local operator \(A\) expands as a finite weighted sum of unitary Pauli words, so \(C=A^\dagger A=\sum_{i\in\mathcal I}C_i\) with \(C_i=c_i U_i\) (\(c_i\in\mathbb C\), unitary words \(U_i\) indexed by a finite set \(\mathcal I\)).
For \(t\in\mathbb R\), form the finite Kraus family consisting of two main outcomes carrying displacements \(\pm t d\),
\[
 K_\pm(t)=I\pm tA-\tfrac12 t^2 C,
\]
together with auxiliary zero-displacement outcomes \(K_{ij}(t)=\frac{t^2}{2}(C_i-C_j)\) over all ordered pairs \((i,j)\in\mathcal I\times\mathcal I\).
Because \(C^\dagger=C\) gives \(\sum_{i,j}(C_i-C_j)^\dagger(C_i-C_j)=2|\mathcal I|\sum_i|c_i|^2 I-2C^2\), summing over all outcomes cancels the \(\frac{t^4}{2}C^2\) term of \(K_+(t)^\dagger K_+(t)+K_-(t)^\dagger K_-(t)=2I+\frac{t^4}{2}C^2\) identically and yields the exact scalar multiple \(\bigl(2+\frac{t^4}{2}|\mathcal I|\sum_{i\in\mathcal I}|c_i|^2\bigr)I\) for all \(t\in\mathbb R\), with no inverse power-series truncation remainder. This positive scalar factor divides out identically in the variational comparison against~\eqref{eq:uniform-box-var}.

We pack mutually disjoint translates of \((A,d)\) at fixed positive density inside \(\mathcal P_l\) so that the operator supports together with their incident bond collars are pairwise disjoint (\tagname{Thermo/Array.lean}), and sum over all Kraus outcomes of all copies at fixed \(t\), \(d\), and \(\varepsilon>0\). Sending \(l\to\infty\) first eliminates the perimeter term \(9l(2+M_0)/(2l^2)\to0\), and sending \(\varepsilon\downarrow0\) afterward shows that the per-copy energy increment, which has the exact degree-six polynomial form \(2t^2(x+t^2 y+t^4 z)\) in \(t\) (the \(t^6\) term arising from multiplying \(\frac{t^4}{2}C^2\) by the displacement penalty \(\frac12 t^2\sum_e d_e^2\)), is nonnegative for all \(t\in\mathbb R\).
Because \(C=A^\dagger A\) is self-adjoint, \(\varphi([H_\eta,C])\) is purely imaginary on every admissible limit state \(\varphi\), so \(\operatorname{Re}\varphi([H_\eta,C])=0\) holds identically without assuming stationarity of \(\varphi\) beforehand.
Thus the leading quadratic coefficient \(2x\) is \(2\bigl(\operatorname{Re}\varphi(A^\dagger[H_\eta/J,A])-2\operatorname{Re}\varphi(B(\partial d)A)+\frac12\sum_e d_e^2\bigr)\), and dividing by \(2t^2\) as \(t\to0\) proves \(x\ge0\), i.e.,~\eqref{eq:var}.

Finally, setting \(d=0\) in~\eqref{eq:var} gives \(\operatorname{Re}\varphi(A^\dagger[H_\eta/J,A])\ge0\) for every local \(A\).
If \(z=\varphi([H_\eta/J,A])\neq0\) for some \(A\), shifting by a multiple of the identity to \(A'=A-\frac{\operatorname{Re}\varphi(A^\dagger[H_\eta/J,A])+1}{|z|^2}z\,I\) preserves \([H_\eta/J,A']=[H_\eta/J,A]\) and gives
\[
 0\ \le\ \operatorname{Re}\varphi\bigl(A^{\prime\dagger}[H_\eta/J,A']\bigr)
 =\operatorname{Re}\varphi\bigl(A^\dagger[H_\eta/J,A]\bigr)-\bigl(\operatorname{Re}\varphi(A^\dagger[H_\eta/J,A])+1\bigr)=-1,
\]
a contradiction. Hence \(\varphi([H_\eta,A])=0\) holds for all \(\varphi\in\mathcal M_\eta\).\hfill\(\square\)

\section{Proofs of Analytic Lemmas and Finite-Reduction Error Bounds}\label{app:lemmas}
This appendix details the Kraus reset completion on the two-row strip, bulk reflection positivity and three-direction edge duplication, multi-time contact and overlap integrals, closed-cell quartic inverse majorants, and local Gram box/charge bounds with unified integer slice rounding from Sections~\ref{sec:lower}--\ref{sec:eta}.

\subsection{Stationary Kraus reset completion and integer boundary contractions}\label{app:strip-err}
\begin{proof}[Proof of Lemma~\ref{lem:stationarize}]
Bounding the spectral radius of a real symmetric matrix by its maximum absolute row sum gives \((1-e)I\preceq G(T)\preceq(1+e)I\) from the row-sum bound \(\le e\) on \(G(T)-I\).
Likewise, conjugating the row-sum bound \(\le\delta\) on \(R^{-1}(P(T,\rho)-\sigma)R^{-1}\) (\(R=\operatorname{diag}(r_1,\dots,r_d)\), \(R^2\preceq\sigma\)) by \(R\) yields \(-\delta\sigma\preceq P(T,\rho)-\sigma\preceq\delta\sigma\), hence \(P(T,\rho)\preceq(1+\delta)\sigma\).
For \(s\in(0,1]\) with \(s^2(1+e)\le1\) and \(s^2(1+\delta)\le1\), both \(A=I-s^2G(T)\succeq0\) and \(B=\sigma-s^2P(T,\rho)\succeq0\) hold, and \(\tr(\rho A)=1-s^2\tr(\rho\sum_i T_iT_i^{\mathsf T})=1-s^2\tr(\sum_i T_i^{\mathsf T}\rho T_i)=\tr(B)=h\ge0\).

Setting \(D=B/h\) when \(h>0\) (\(\tr D=1,\ D\succeq0\)) and \(D=\sigma\) when \(h=0\) (in which case \(B=0\) and \(\tr(\rho A)=0\) with \(\rho\succ0\) forces \(A=0\)), define \(R_{uv}=\sqrt{A}\,E_{uv}\sqrt{D}\) using the matrix units \(E_{uv}\) (\(1\le u,v\le d\)).
The identity \(\sum_{u,v}E_{uv}XE_{uv}^{\mathsf T}=\tr(X)I\) gives
\[
 \sum_{u,v}R_{uv}R_{uv}^{\mathsf T}=\tr(D)A=A,\qquad
 \sum_{u,v}R_{uv}^{\mathsf T}\rho R_{uv}=\tr(\rho A)D=B,
\]
so assigning \(sT_i\) to the main labels and \(R_{uv}\) to distinct unobserved auxiliary labels over one fixed physical symbol produces an exact Kraus step \(\{V_{k,i}\}\) satisfying \(\sum_{k,i}V_{k,i}V_{k,i}^{\mathsf T}=I\) and \(\sum_{k,i}V_{k,i}^{\mathsf T}\rho V_{k,i}=\sigma\).
On any density \(\tau\succeq0\) (\(\tr\tau=1\)), main-branch retention is \(\tr(\tau s^2G(T))\ge s^2(1-e)\), multiplying across columns.
With one-block retention floor \(a=a_{\mathrm{even}}a_{\mathrm{odd}}\in[0,1]\) and one-block amplitude product \(s_{\mathrm{blk}}=s_{\mathrm{even}}s_{\mathrm{odd}}\), for each \(j\in\{1,2,n_d\}\) the \(j\)-block stationary physical marginal \(M_j\) and unscaled main-branch contraction \(M_{j,0}\) satisfy
\[
 \Delta_j=M_j-s_{\mathrm{blk}}^{2j}M_{j,0}\succeq0,\qquad
 \tr\Delta_j\le 1-a^j
\]
(outer blocks trace out losslessly by trace preservation), whence
\[
 \tr(M_j H_{\mathrm{loc},j})\ \le\ s_{\mathrm{blk}}^{2j}\tr(M_{j,0}H_{\mathrm{loc},j})+c_j(1-a^j)
\]
whenever the symmetric quadratic form of \(H_{\mathrm{loc},j}\) is bounded above by \(c_j I\); dividing~\eqref{eq:strip} by \(L\) as \(L\to\infty\) proves~\eqref{eq:bridge-trial} with \((c_1,c_2)=(9,6)\) and \((n_d,c_{n_d})=(4,498),(5,498),(6,402)\) at \(d=36,72,120\).
\end{proof}

In the concrete integer verification at \(d=120\) (\(n_{120}=6\)), each \(4096\times990\) contraction \(U\) is split into 64 blocks of 64 rows to certify 128-bit partial Gram digits and prove \(U^{\mathsf T}U\preceq I\) via signed polynomial row sums modulo \(2^{128}-1\). For \(C\) (denominator \(2^{51}\), row sum \(\le22\)), setting \(M=2^{50},\ q=2MC\) and verifying 58-bit floored integers \(z_{ij}=\lfloor(q\operatorname{diag}(w)q^{\mathsf T})_{ij}/(4M(w_i+w_j))\rfloor\) across 33 chunks of 30 rows bounds the row sums of \(z/M\) and \(K_0\) by \(44\) and \(45\); analogous chunked checks at \(d=36,72\) with \(256\times240\) and \(1024\times512\) contractions certify row-sum bounds \(60\) and \(61\).
Splitting boundary spin contractions into 4 limb-arithmetic pieces per side (2 diagonal, 2 off-diagonal sharing input columns) and combining internal and link terms with the reset allowances (\(85/10^9,\,2014/10^9,\,4871/10^9\) at \(d=36,72,120\)) yields Table~\ref{tab:strip-lines}.

\subsection{Comparison-rectangle local selection and time-grid refinement}\label{app:records}
We detail the proof of Lemma~\ref{lem:reflection} (under \tagname{BulkRP/}: \tagname{Grid.lean}, \tagname{Volume.lean}, \tagname{Selection.lean}, \tagname{Uniform.lean}, \tagname{Principle.lean}, \tagname{Paid.lean}, and \tagname{Positive.lean}).
Fix a schedule duration \(L_{\mathrm{sch}}>0\) and control stencil radius \(N\) generating a mirror-symmetric self-adjoint local polynomial \(C\) of spatial support radius \(s_C=\max_{x\in\operatorname{supp}C}\|x\|_\infty\), fix a copy-separation period \(m\) large enough that \(2s_C<m\) and every radius-\(N\) control stencil lifts injectively (\tagname{sound\_large}, \(|\mathrm{Coord}_m|=2m^2\) cells), and consider reflection-symmetric comparison rectangles of period \(n\) divisible by \(m\).
The interior-safe fiber \(R\) at offset \((s_C,s_C)\) of the modulo-\(m\) reduction map contains \(|R|=(n/m)^2\) mutually separated translates \(C_r\) across \(|P_n|=|\mathrm{Coord}_m|\cdot|R|\) cells, tilting the transfer product \(T(t)\) toward \(A(t)=-L_{\mathrm{sch}} t H_\eta+t^{2k+1}\sum_{r\in R}C_r\) (\(k\ge1,\ t>0\)).
Because disjoint-stencil events factorize commutatively, inclusion--exclusion induction bounds single-event deletion ratios uniformly in \(n\).
Subtracting leading shifts so that switching weights start at order \(k+1\) and local schedules at order \(k\) matches each ratio of \(T(t)e^{-A(t)}\) to the identity through order \(2k+1\); iterated Schwarz inequalities and telescoping products bound both the compensated product and its inverse uniformly in \(|P_n|\) within analytic convergence radius \(r>0\):
\begin{equation}\label{eq:tu-sandwich}
 \bigl\|T(t)e^{-A(t)}\bigr\|\ \le\ \exp\bigl(12|P_n|(t/r)^{2k+2}\bigr),\qquad
 \bigl\|e^{A(t)}T(t)^{-1}\bigr\|\ \le\ \exp\bigl(12|P_n|(t/r)^{2k+2}\bigr).
\end{equation}
Whenever reflection positivity of the history sum on rectangle \(n\) produces at least one unit vector \(v\) in the dominant right singular subspace of \(T(t)\neq0\) satisfying \(\br{v,\sum_{r\in R}C_r v}\le |R|b\), comparing \(\omega\) against the dominant subspace via the finite-dimensional spectral theorem and exponential Jensen inequality, dividing by \(|R|=(n/m)^2\) as \(n\to\infty\) (\(m\mid n\)) at fixed \(m\) and \(0<t<r\) (eliminating any boundary tolerance \(\varepsilon\downarrow0\) from \(|\mathrm{Coord}_m|[24(t/r)^{2k+2}+\mathrm{width}(t)\varepsilon]\)), and dividing by the selection strength \(t^{2k+1}\) yields
\begin{equation}\label{eq:selection-bound}
 \operatorname{Re}\omega(C)-b\ \le\ |\mathrm{Coord}_m|\,\frac{24t}{r^{2k+2}};
\end{equation}
sending \(t\downarrow0\) afterward gives \(\operatorname{Re}\omega(C)\le b\).

For multi-time tests with open marks and piecewise-constant graded sources (see \tagname{Sources.lean} under \tagname{Temporal/}), only the measured copy keeps the physical seam while active copies avoid blocking required transverse channels.
Writing \(T_W\) for the unnormalized marked transfer on the finite auxiliary register (Hilbert operator norm on physical tensors, maximum row-sum norm on history slots) and defining the normalized two-sided operator \(U_W=\|T\|^{-2}T_{W^\dagger}^\dagger T_W\) (\tagname{BulkRP/Measured.lean}, \tagname{BulkRP/BothSteps.lean}, so \(U_0\) acts as the identity on the dominant right singular subspace of \(T\)), single-event deletion comparisons and Cauchy estimates on a common complex disk give, for any rank-1 projection \(P_V\) onto a dominant vector and step \(h_{\mathrm{step}}=2L_{\mathrm{sch}} t\),
\begin{equation}\label{eq:tu-step}
 U_W XP_V=XP_V+h_{\mathrm{step}}(L_W X)P_V+O(h_{\mathrm{step}}^2)
\end{equation}
uniformly for \(L_W X=[-H_\eta,X]+WX\).
Since each occupied cell touches at most 6 links and grows support by at most 1 cell per step, \(\|L_W^j X\|\le C_{W,X}j!\,[2(12+\mathrm{cost}(W))]^j\) provides a support-independent Euler convergence radius.
Given \(\varepsilon>0\) and two-history terminal weight budget \(\mathcal L=(\sum_{a\in Q}|\mathrm{out}_a|)^2(\sum_{b\in Q}|\mathrm{inp}_b|)^2\) (\tagname{BulkRP/Gather.lean}), set \(\delta=(\varepsilon/4)/(\mathcal L+1)\) and construct a common short-time local polynomial approximant whose terminal register contraction \(B\) approximates the schedule within \(\mathcal L\delta\le\varepsilon/4\) on both the comparison rectangles and the original periodic boxes \(\Gamma_n\) (\tagname{BulkRP/Paid.lean}, \tagname{BulkRP/Positive.lean}).
Setting \(C=-(B+B^\dagger)\) and \(b=2\mathcal L\delta\), summing reflection positivity over an orthonormal dominant-subspace ensemble across all \(|R|\) copies selects a dominant unit vector satisfying \(\br{v,\sum_{r\in R}C_r v}\le |R|b\), whence \(\operatorname{Re}\omega(C)\le 2\mathcal L\delta\), i.e., \(\operatorname{Re}\omega(B)\ge-\mathcal L\delta\ge-\varepsilon/4\).
Because exact matrix exponentials \(e^{-tL_n}\) on \(\Gamma_n\) are subdivision-invariant at fixed finite volume, combining \(\operatorname{Re}\omega_n(B)>\operatorname{Re}\omega(B)-\varepsilon/2\) with \(\operatorname{Re}\omega_n(B)-\operatorname{Re}\mathcal B_n(F,F)\le\mathcal L\delta\le\varepsilon/4\) yields \(\operatorname{Re}\mathcal B_n(F,F)\ge-\varepsilon\) for all sufficiently late \(n\).

Finally, for center times in \((0,U]\) (with marks shifted by at most \(h/2<1\)), compatible meshes subdivide \((-1,U+1]\) into \(M+1\) bins of width \((U+2)/(M+1)\) (under \tagname{Temporal/}: \tagname{BinRule.lean}, \tagname{BinCompare.lean}, and \tagname{MarkedGradient.lean}), and two-variable finite-volume commutator bounds control the difference between the continuous integral and its \((M+1)\)-bin mesh approximation uniformly for all \(M\) and all sufficiently large boxes \(\Gamma_n\) (\(\ell(\Gamma_n)>12\)).
Fixing \(M\) first for a given tolerance and invoking eventual positivity on \(\Gamma_n\) for that fixed mesh expands same-cell two-history generator contacts into order-preserving partial matchings, while translation invariance (1-pair contacts) and volume-preserving coordinate maps (2- and 3-pair contacts) cancel cell widths to recover the continuum contact integrals; for two 3-time marks, enumerating all \(\binom32^2=9\) order-preserving position pairs once plus 2 additional repetitions on each of the 3 diagonal position pairs produces 6 off-diagonal terms of multiplicity 1 and 3 diagonal terms of multiplicity 3, totaling \(15=6\times1+3\times3=9+3\times2\) two-pair contributions (\tagname{Temporal/DoublePrice.lean}).\hfill\(\square\)

\subsection{Three-direction edge-reflection duplication lemma}\label{app:edge-dup}
At fixed \(\nu>0\), let \(B_\nu(d,f)=c_\nu\br{d,f}-\widetilde R_\nu(\partial d,\partial f)\) and \(Q_\nu(d)=B_\nu(d,d)\) on finitely supported directed real edge fields \(d\colon E\to\mathbb R\) (where each bond \(e\in E\) carries an axis label \(\mathrm{axis}(e)\in\{1,2,3\}\)), where \(\widetilde R_\nu\) is a \(D_6\)-invariant real symmetric kernel (either the positive-energy resolvent \(R_\nu\) with \(c_\nu=1/(2j_a)\) or the time-ordered limit kernel \(J_\nu\) of Section~\ref{sec:multi} with \(c_\nu=\frac12(\kappa(K_{\mathrm{b}})+83\nu)\); boundedness of finite-volume commutator row sums gives a uniform quadratic lower bound \(Q_\nu(d)\ge -C\sum_e d_e^2\) for some \(C\ge0\), \tagname{Temporal/MarkedBound.lean}).
Across any bond-bisecting mirror \(\theta_a\) (\(a\in\mathbb Z\)) perpendicular to axis \(j\in\{1,2,3\}\), reflection reverses the preferred bond orientation, so \((\theta_a^\star d)_e=-d_{\theta_a e}\) (\tagname{Temporal/MirrorWeight.lean}), satisfying \(\theta_a^\star(\theta_a^\star d)=d\), \((\theta_a^\star d)_e=-d_e\) on seam bonds cut by \(\theta_a\), and mirror invariance \(B_\nu(\theta_a^\star d,\theta_a^\star f)=B_\nu(d,f)\).
Moreover, for every field \(w\) supported in the closed left half-space of \(\theta_a\) (including seam bonds), reflection positivity with seam contact (\tagname{Temporal/Seam.lean}) gives
\begin{equation}\label{eq:seam-halfspace}
 \widetilde R_\nu\bigl(\partial w,\partial(\theta_a^\star w)\bigr)+c_\nu\sum_{e\in\mathrm{seam}(\theta_a)}w_e^2\ \ge\ 0,
 \qquad\text{i.e.,}\qquad
 B_\nu(w,\theta_a^\star w)\ \le\ 0.
\end{equation}
Splitting any \(d=d_{\mathrm{L}}+d_{\mathrm{R}}+d_{\mathrm{seam}}\) into open left, open right, and seam parts and setting \(d_{\mathrm{L}}^{\mathrm{dup}}=d_{\mathrm{L}}+\theta_a^\star d_{\mathrm{L}}\), \(d_{\mathrm{R}}^{\mathrm{dup}}=d_{\mathrm{R}}+\theta_a^\star d_{\mathrm{R}}\) (both vanishing on \(\mathrm{seam}(\theta_a)\)), and \(w=d_{\mathrm{L}}-\theta_a^\star d_{\mathrm{R}}+d_{\mathrm{seam}}\) gives the exact algebraic identity \(Q_\nu(d_{\mathrm{L}}^{\mathrm{dup}})+Q_\nu(d_{\mathrm{R}}^{\mathrm{dup}})=2Q_\nu(d)+2B_\nu(w,\theta_a^\star w)\le 2Q_\nu(d)\).
We prove \(Q_\nu(d)\ge0\) purely on finitely supported edge fields \(d\), without periodizing the lattice or assuming absolute summability of a real-space kernel (nor positive semidefiniteness of \(\widetilde R_\nu\) itself).

\begin{proof}
Fix one bond axis \(j\in\{1,2,3\}\), and index parallel zigzag bond rows cut by mirrors of axis \(j\) by \(\mathrm{row}(e)\in\mathbb Z\).
Define survival weights \(w_{a,0}(e)=1\) and, recursively for \(n\ge0\), \(w_{a,n+1}(e)=1\) if \(\mathrm{axis}(e)\neq j\), \(w_{a,n+1}(e)=0\) if \(\mathrm{axis}(e)=j\) and \(\mathrm{row}(e)=a\), and \(w_{a,n+1}(e)=\frac12(w_{a+1,n}(e)+w_{a+1,n}(\theta_a e))\) otherwise.
Then for every finitely supported \(d\), \(\sum_e w_{a+1,n}(e)\bigl[(d_{\mathrm{L}}^{\mathrm{dup}})_e^2+(d_{\mathrm{R}}^{\mathrm{dup}})_e^2\bigr]=2\sum_e w_{a,n+1}(e)d_e^2\), so induction on \(n\) from \(Q_\nu\ge -C\sum_e d_e^2\) and the duplication inequality proves \(Q_\nu(d)\ge -C\sum_e w_{a,n}(e)d_e^2\) for all \(a\in\mathbb Z\) and \(n\in\mathbb N\).
Because the symmetric simple-random-walk survival probability \(w_{0,n}(e)\) on \(\mathrm{axis}(e)=j\) tends to \(0\) as \(n\to\infty\) at every fixed row \(\mathrm{row}(e)\), passing to the finite-sum limit \(n\to\infty\) at fixed \(d\) eliminates the axis-\(j\) loss completely:
\[
 Q_\nu(d)\ \ge\ -C\sum_{\mathrm{axis}(e)\neq j}d_e^2\qquad\bigl(j\in\{1,2,3\}\bigr).
\]
Summing this inequality over all three axes \(j\in\{1,2,3\}\) and using \(\sum_{j=1}^3\mathbf 1_{\mathrm{axis}(e)\neq j}=2\) for every bond \(e\) improves the uniform lower bound constant from \(C\) to \(\frac23 C\):
\[
 Q_\nu(d)\ \ge\ -\frac23 C\sum_e d_e^2.
\]
Iterating this three-axis improvement \(m\) times yields \(Q_\nu(d)\ge -C(2/3)^m\sum_e d_e^2\) for every \(m\in\mathbb N\), and sending \(m\to\infty\) proves \(Q_\nu(d)\ge0\).
\end{proof}

\subsection{Multi-time contact function, overlap integral, and high-anisotropy temporal bounds}\label{app:multi-cost}
We record the explicit formulas for \(\kappa(K_{\mathrm{b}})\) and \(\mathrm{overlap}\) in~\eqref{eq:marked-grad} and Lemma~\ref{lem:filtered}, together with the high-anisotropy temporal bounds of Section~\ref{sec:four}.

\paragraph{Isotropic contact function and time-ordered overlap integral.}
With \(h=89/200,\ w(s)=\frac{11}{25}(1-\frac{89}{50}s),\ v(s)=\frac{39}{100}(1-\frac{87}{50}s),\ x_0=1-\mu_0\) from~\eqref{eq:temporal-weights}, set \(G_0(r)=rv(r)\) and \(F(r)=\int_r^h v(s)\dd s\).
Summing all nonempty partial matchings across the 6 unordered pairs of one-, two-, and three-mark channels for \(T_1\le K_{\mathrm{b}}\) (\(K_{\mathrm{b}}\ge 73/200\)) gives the degree-five polynomial
\begin{equation}\label{eq:kappa-full}
 \begin{aligned}
 \kappa(K_{\mathrm{b}})={}&x_0^2+2\int_0^h w(s)^2\dd s+\frac{16K_{\mathrm{b}}}{3}\int_0^h\!\left(\int_r^h w(s)\dd s\right)^2\dd r\\
 &-2x_0\sum_{n=0}^5\frac{(-4K_{\mathrm{b}})^n}{4\,n!}V_n\!\left(3+\frac{2}{n+1}\right)+4\mu_1 V_0+\frac{33}{16}V_0^2\\
 &+\frac{K_{\mathrm{b}}}{3}\int_0^h\bigl((G_0(r)+2F(r))^2+2G_0(r)^2+4F(r)^2\bigr)\dd r+3\int_0^h s\,v(s)^2\dd s.
 \end{aligned}
\end{equation}
The negative first term on the second line is the 1-pair \((X,Q)\) cross contact derived from the degree-5 Taylor lower bound of the same-site autocorrelation \(C_{\mathrm{self}}(t)\ge\frac14 e^{-4K_{\mathrm{b}}t}\) (Jensen's inequality on the positive spectral measure).
The 1-pair \((P,P)\) contact carries \(16K_{\mathrm{b}}/3\) from mirror-pair first-moment bounds, while the 15 two-pair \((Q,Q)\) contributions integrate to an exact affine expression in \(K_{\mathrm{b}}\) that is bounded above for \(K_{\mathrm{b}}\ge 73/200\) by the \(\frac{K_{\mathrm{b}}}{3}\int_0^h((G_0+2F)^2+2G_0^2+4F^2)\dd r\) term (\tagname{Temporal/DoublePrice.lean}); all remaining terms are \(K_{\mathrm{b}}\)-independent rationals, and dividing by \(b_{\mathrm{fil}}^2\) at \(K_{\mathrm{b}}=73/200\) and \(K_{\mathrm{b}}=5/12\) gives the two exact rational values of \(a_{\mathrm{ct}}(K_{\mathrm{b}})\) in~\eqref{eq:act-values}.

Meanwhile, we bound the infinite single-spin \(\ell^1\) series \(\sum_{n\ge0}A_n z^n\) and site-weighted series \(\sum_{n\ge0}(n+1)A_n z^n\) (built from Table~\ref{tab:pauli6} and the ratio-\(15/14\) geometric tail on \(z\in[0,h]\)) separately by the explicit cubic majorant polynomials
\[
 F_{\mathrm{cub}}(z)=1+\frac32 z+\frac{15}{8}z^2+\frac{13}{4}z^3,\qquad
 G_{\mathrm{cub}}(z)=1+3z+\frac{45}{8}z^2+16z^3
\]
(note that \(F_{\mathrm{cub}}\) and \(G_{\mathrm{cub}}\) are separately certified cubic majorants on \([0,h]\), so \(G_{\mathrm{cub}}\neq(zF_{\mathrm{cub}})'\), while two-spin commutator spatial row sums are bounded by \(\frac12 G_{\mathrm{cub}}(z)^2\)).
For center-time separation \(\tau\ge0\) between two mark intervals of widths \(s,s'\in[0,h]\), set \(b=\tau-s/2\), \(e=s'/2\), and overlap width \(z=e-b=(s+s')/2-\tau\) (\tagname{Temporal/MergeLag.lean}, \tagname{Temporal/Overlap.lean}): when \(z\le0\) the intervals do not invert and the time-ordering discrepancy vanishes, whereas on the overlap zone \(z\ge0\) the monotone common-anchor map \(a_{b,e}(t)=\min(t,b)+\frac{e-b}{2}+\max(t-e,0)\) flattens the inversion interval \([b,e]\) to its midpoint while satisfying \(|2(t-a_{b,e}(t))|\le z\) for every mark time \(t\).
Integrating over \(z\in[0,(s+s')/2]\) against the channel width measures \(\dd W_1=x_0\delta_0,\ \dd W_2(s)=2w(s)\dd s,\ \dd W_3(s)=3s\,v(s)\dd s\) yields the spatial row-sum bound between time-ordered and ordinary products on any window \(U\ge h\):
\begin{equation}\label{eq:overlap-full}
 \begin{aligned}
 \mathrm{overlap}={}&x_0\int_0^h w(s)\int_0^{s/2}G_{\mathrm{cub}}(z)^2\dd z\dd s\\
 &+\frac12\int_0^h\!\!\int_0^h w(s)w(s')\int_0^{(s+s')/2}G_{\mathrm{cub}}(z)^2\bigl(1+F_{\mathrm{cub}}(z)\bigr)\dd z\dd s'\dd s\\
 &+\frac98 x_0\int_0^h s'\,v(s')\int_0^{s'/2}G_{\mathrm{cub}}(z)^2 F_{\mathrm{cub}}(z)^2\dd z\dd s'\\
 &+\frac94\int_0^h w(s)\!\int_0^h s'\,v(s')\int_0^{(s+s')/2}G_{\mathrm{cub}}(z)^2 F_{\mathrm{cub}}(z)^3\dd z\dd s'\dd s\\
 &+\frac{81}{64}\int_0^h s\,v(s)\!\int_0^h s'\,v(s')\int_0^{(s+s')/2}G_{\mathrm{cub}}(z)^2 F_{\mathrm{cub}}(z)^4\dd z\dd s'\dd s
 \end{aligned}
\end{equation}
(where the prefactors \(1,\ \frac12,\ \frac98,\ \frac94,\ \frac{81}{64}\) combine the channel factors \(\frac12\cdot2,\ \frac18\cdot4,\ \frac38\cdot3,\ \frac{6}{16}\cdot6,\ \frac{9}{64}\cdot9\), including the identical-channel symmetry factor \(1/2\)), whose exact rational polynomial integration proves \(b_{\mathrm{ov}}=\mathrm{overlap}/b_{\mathrm{fil}}^2=0.03897832\ldots<39/1000\).
Bounding window-endpoint resolvent discrepancies by \(8/(U\nu^2)\) and sending \(\ell(\Gamma_n)\to\infty\) then \(U\to\infty\) at fixed \(\nu>0\) gives~\eqref{eq:marked-grad}.

\paragraph{High-anisotropy marked gradient and three-range fees.}
On \(7/8\le\eta\le1\), the same limit order (\(\ell(\Gamma_n)\to\infty\) then \(U\to\infty\) at fixed \(\nu>0\)) yields for each polarization kernel \(K_\nu\) the separated gradient bound
\[
 \br{\partial d,K_\nu\partial d}\ \le\ \tfrac12(\mathrm{contact}+128\nu)\|d\|_2^2+\mathrm{collisionCost}\,\|\partial d\|_2^2,
\]
using \(T_\eta>1/3\) (from the \(d=36\) strip), the single-axis upper bound \(A\le 1/6\), and the four-site star bound \(2A+Z\le 5/12\) (\(0<Z=-\overline\omega(S_u^zS_v^z)\le A=-\overline\omega(S_u^xS_v^x)\le 1/6\)).
Here the \(p=2/25\) high-side mixed test uses its own shorter temporal profile \(h=79/250,\ w(s)=\frac{43}{100}(1-\frac{31}{20}s),\ v(s)=7/40\) (penalty \(c=57\), midpoint \(q=39/40\)), squaring degree-\(\le3\) local polynomials at \(q=39/40\) (charge-table rounding \(\le 10^{-13}\) at denominator \(2^{65}\), subsequently truncated by signed 9-bit floor to \(2^{56}\)) with remainder norm bound \(534/10^6+L_z|\eta-q|\) (\(L_X=37/10000,\ L_Z=91/10000\)). By contrast, the direction-averaged reuse shift retains the wide isotropic profile~\eqref{eq:temporal-weights} with the pre-squared first-variation table \(M_{\mathrm{prime}}\) and remainder bounds \(223/10^6+(1-\eta)r_{\mathrm{wide}}\) across \([7/8,1],\, [187/200,1],\, [191/200,1]\) (reference points \(7/8,\,187/200,\,19/20\) and \(r_{\mathrm{wide}}=830/10^5,\,776/10^5,\,763/10^5\)) to produce the three rational tuples \((c_{\mathrm{test}},c_{\mathrm{sh}},v_{\mathrm{sh}})\) in Section~\ref{sec:four}.

\subsection{Dyadic cell cover, quartic inverse majorants, and rational energy charts}\label{app:sector-err}
We summarize the continuous-momentum and continuous-energy certifications in Sections~\ref{sec:local} and~\ref{sec:eta}.

\paragraph{Dyadic cell partition and excluded-corner envelopes.}
The fundamental triangle \(0\le y\le x\le1\) (measure \(2\dd x\dd y\)) is partitioned by an indexed dyadic tree (4 interior-disjoint children per square, 3 interior-disjoint children per diagonal half-cell) whose leaves are either certified control grids or the two right-triangular corners of leg \(\delta_{\mathrm{gap}}=2^{-k}\) (\(k\in\{24,23,22\}\)) at \(\Gamma=(0,0)\) and \(K=(1,1)\); disjointness of child interiors together with the integer area identity \(2\sum_{\mathrm{sq}}(2^k/m)^2+\sum_{\mathrm{tri}}(2^k/m)^2+2=4^k\) guarantees gapless coverage.
On the two excluded corners \(\mathcal K_{\mathrm{exc}}\), odd-moment trace bounds (\(6,\,2048,\,1048576\)) together with equal-time slice integration of \(x^2\tr M_{-1}(k)\le a\le 2\) (specifically, \(x|f_0|\le 6+a\le 8\) on each corner in the isotropic and low-side tables, \tagname{Pencil/Low/Upper.lean}, and \(x|f_0|\le \tfrac32+a\le \tfrac72\) from sublattice separation and first-trace bound \(3/2\) in the high-side table, \tagname{Pencil/High/Upper.lean}, with \(a=1\) at the isotropic point) bound the corner integral explicitly by \(C_{\mathrm{exc}}=\alpha_{\mathrm{exc}}\delta_{\mathrm{gap}}\|W_0\|_{\ell^1}+2^{13}\delta_{\mathrm{gap}}^2\|W_2\|_{\ell^1}+2^{23}\delta_{\mathrm{gap}}^2\|W_4\|_{\ell^1}+32\delta_{\mathrm{gap}}^2\sum_{\nu\in\mathcal N}\|F_\nu\|_{\ell^1}/\nu^2\) independently of the elastic atom (with \(\alpha_{\mathrm{exc}}=16\) in isotropic/low tables and \(7\) in the high-side mixed table).

\paragraph{Trigonometric enclosures and closed-cell quartic inverse majorants.}
Each closed cell \(c'\) at grid index \((i_{\mathrm{c}},j_{\mathrm{c}})\) and resolution \(m\) maps local cell coordinates \((s,t)\in[0,1]^2\) to global coordinates \(x=(i_{\mathrm{c}}+s)/m,\ y=(j_{\mathrm{c}}+t)/m\) with \(x>0\) throughout \(c'\); angle-doubling recurrences enclose trigonometric node values at scale \(2^{160}\), and Rolle-theorem quartic interpolation remainders plus directed \(2^{-64}\)-rounding produce the 25 control matrices \(\widehat W_{2s,c',i},\widehat F_{\nu,c',i}\) in~\eqref{eq:cell-majorant}.

For \(\frac12\Delta(k)^{-1}\), we use the adjugate representation in the real symmetric basis~\eqref{eq:real-basis}:
\[
 \tfrac12 U_{\mathrm{B}}^*\Delta(k)^{-1}U_{\mathrm{B}}=\frac{1}{6\bigl(1-|\zeta(k)|^2\bigr)}\operatorname{adj}(x,y),\qquad
 \operatorname{adj}(x,y)=\begin{pmatrix}1+a(x,y)&-2s(x,y)/3\\ -2s(x,y)/3&1-a(x,y)\end{pmatrix},
\]
where \(a(x,y)=\frac13(1+2\cos(\pi y/3)\cos(\pi x))\), \(s(x,y)=\cos(\pi y/3)\sin(\pi x)\), and \(1-|\zeta(k)|^2>0\) throughout \(x\in(0,1],\,y\in[0,1]\).
In the integer implementation, setting \(\mathrm{unit}=2^{64}\), \(\mathrm{angleUnit}=(36\cdot2^{160})^2\), \(d(x,y)=9(1-|\zeta(k)|^2)>0\), and scaling \(\frac32\operatorname{adj}(x,y)=(a_{ij}(x,y))\) (so \(a_{ij}/d=\operatorname{adj}_{ij}/(6(1-|\zeta|^2))\)), a candidate real symmetric biquartic majorant \(Q_{c'}\) in local coordinates \((s,t)\in[0,1]^2\) is stored as three \(5\times5\) integer grids \(p_{11},p_{22},p_{12}\) (\(|p_{ij}|\le M\le 2^{120}\)) with \(Q_{c',ij}(s,t)=\mathrm{component}(p_{ij};s,t)/\mathrm{unit}\).
Given biquartic integer grids \(z\) and \(n_{ij}\) enclosing \(\mathrm{angleUnit}\cdot d\) within \(6e\) and \(\mathrm{angleUnit}\cdot a_{ij}\) within \(e\) on \((s,t)\in[0,1]^2\), define the bidegree-\((8,8)\) slack polynomial \(\mathrm{slack}(z,n_{ij},p_{ij};s,t)=\mathrm{component}(z;s,t)\,\mathrm{component}(p_{ij};s,t)-\mathrm{unit}\cdot\mathrm{component}(n_{ij};s,t)\); verifying on \([0,1]^2\) via \(4\times81\) bivariate Bernstein coefficient sign checks the guarded slack inequality
\[
 \begin{aligned}
 &2e(6M+\mathrm{unit})+\bigl|\mathrm{slack}(z,n_{12},p_{12};s,t)\bigr|\\
 &\quad\le\ \min\bigl\{\mathrm{slack}(z,n_{11},p_{11};s,t),\ \mathrm{slack}(z,n_{22},p_{22};s,t)\bigr\}
 \end{aligned}
\]
implies \(|\mathrm{component}(p_{12})/\mathrm{unit}-a_{12}/d|\le\mathrm{component}(p_{ii})/\mathrm{unit}-a_{ii}/d\) (\(i=1,2\)), hence diagonal dominance and positive semidefiniteness across the closed cell \(c'\):
\[
 Q_{c'}(s,t)-\tfrac12 U_{\mathrm{B}}^*\Delta(k(s,t))^{-1}U_{\mathrm{B}}\ \succeq\ 0\qquad\bigl(\forall(s,t)\in[0,1]^2\bigr).
\]
Pairing against \(\widetilde P_{0,c',i}\succeq0\) integrates \(Q_{c'}\mathcal B_i\) without rounding error under the common integer denominator \(30\,875\,644\,800\); the 17 odd-moment orbits are enclosed and audited against the integral ledger in the same manner.

\paragraph{Rational chart certification and integer payload decoding on the positive energy half-line.}
At each of the 25 control rows \(r_{\mathrm{pt}}=5i+j\) (\(0\le i,j\le4\)) of a tile of bit-width \(w\) and cut depth \(b\) (\tagname{Pencil/Payload.lean}, \tagname{Pencil/Rational.lean}; on the high side, differential panel compression \tagname{hcPanel} is unpacked first), the packed integer row \(p\) encodes the 12 signed dual entries \(\widetilde P_{2l}\) (\(l=0,1,2,3\)) in slots \(q=3l+h\) (\(h=0,1,2\) for matrix entries \(11,22,12\)) of its low \(12w\) bits via \(((p\gg(wq))\bmod 2^w - 2^{w-1})\cdot 2^{25}/2^{64}\), while \(z=p\gg(12w)\) decodes the extra pole amplitude \(c_0=z\bmod 2^{36}\), angle parameter \(a_0=((z\gg36)\bmod 2^{14})-8192\), chart count \(n_{\mathrm{ch}}=((z\gg50)\bmod 64)+1\), and \(n_{\mathrm{ch}}-1\) cut integers \(r_m\in\{1,\dots,2^b-1\}\) unpacked in \(b\)-bit chunks from \(z\gg56\) (when \(n_{\mathrm{ch}}=1\), no cuts are read and \(b=0\) is permitted).
The physical rank-\(\le1\) pole matrix and rational positive-energy cut points are
\[
 Y=\frac{2c_0}{2^{64}}\begin{pmatrix}4096^2&4096a_0\\4096a_0&a_0^2\end{pmatrix},\qquad
 (r_m,2^b-r_m)\;\longleftrightarrow\;E_m=\frac{r_m}{2^b-r_m}>0.
\]
Clearing the positive common denominator of~\eqref{eq:pencil} produces a homogeneous matrix polynomial (degree 17 and determinant degree 34 across all isotropic points and marked high-side cells; degree 16 and 32 on standalone static cells).
On each of the \(n_{\mathrm{ch}}\) rational interval charts covering \([0,\infty]\), we verify the limb-magnitude guard \(|c_r|<2^{1535}\) for every integer Bernstein coefficient \(c_r\) of the trace (18 or 17 terms) and determinant (35 or 33 terms) alongside nonnegativity of the evaluated integer \(P(2^{1536})\) and vanishing of every sign bit at stride \(1536\) (\tagname{Pencil/Digits.lean}, \tagname{Pencil/Kernel.lean}): under \(|c_r|<2^{1535}\), a negative lowest coefficient \(c_0<0\) has residue \(c_0+2^{1536}\ge 2^{1535}\) modulo \(2^{1536}\) and is rejected by the bit-\(1535\) test, whereas once \(c_0\ge0\) is certified the nonnegative quotient \((P(2^{1536})-c_0)/2^{1536}\) strips \(c_0\) exactly without borrow and induction certifies \(c_r\ge0\) for all \(r\), proving \(\mathcal P_{c',r_{\mathrm{pt}}}(E)\succeq0\) for all \(E\ge0\).

\subsection{A priori local Gram bounds and unified integer slice rounding}\label{app:gram-round}
We summarize how local residuals after subtracting integer Gram factors and stationarity identities are bounded below in~\eqref{eq:local-floor} and across all 109 interval controls of Section~\ref{sec:eta}.

\paragraph{Isotropic disjoint pair-product box bounds.}
At \(\eta=1\) we expand in disjoint products of normalized pair operators \(d_{ij}=\frac13\boldsymbol\sigma_i\cdot\boldsymbol\sigma_j=\frac43\mathbf S_i\cdot\mathbf S_j\) (eigenvalues \(\{-1,1/3\}\), \(3d_{ij}^2=I-2d_{ij}\)).
For \(k=1\), the Marshall sign rule and threefold star bounds confine same-sublattice pairs to \([0,1/3]\) and opposite-sublattice pairs to \([-5/9,0]\) in \(\overline\omega\).
For \(k\ge2\) disjoint pairs \(D=\prod_{r=1}^k d_{i_r j_r}\), the side opposite the all-singlet sign \((-1)^k\) is bounded by \(1/3\), while on the \((-1)^k\) side Cauchy--Schwarz on two endpoint pairs \(\sqrt{\overline\omega(d_1^2)\overline\omega(d_2^2)}\le\frac12(\frac13-\frac23\overline\omega(d_1)+\frac13-\frac23\overline\omega(d_2))\) gives upper bounds \(19/27,\,14/27,\,9/27\) according as \(0,1,\ge2\) pairs lie on the same sublattice.
Quantizing multi-time tensor coefficients to denominator \(2^{82}\) incurs at most \(2\) units per entry against physical products bounded by \(243\), giving a pre-scaled deduction \(\le 486\times 2\,324\,471\).

\paragraph{Anisotropic charge-word height bounds and unified integer slice comparison.}
Across \(0\le\eta\le1\), local tables expand in neutral charge words \(W\) placing \(h\ge0\) normalized raising operators \(R_i^+=\sqrt2(S_i^x+\ii S_i^y)\), \(h\) normalized lowering operators \(L_i^-=\sqrt2(S_i^x-\ii S_i^y)\) (\(R_i^+ L_i^-=I+Z_i,\ L_i^- R_i^+=I-Z_i\)), and longitudinal operators \(Z_i=2S_i^z\) on distinct sites (charged words vanish by \(z\)-rotation symmetry).
Positive-gauge nonnegativity transfers to bulk limits, where pure raising/lowering sign rules, entrywise modulus domination under \(Z\) insertions, and threefold star bounds in the \(D_6\)-averaged state \(\overline\omega\) (\tagname{Low/BalanceHeight.lean}) yield the uniform integer-scaled height bound
\begin{equation}\label{eq:height-bound}
 12\bigl|\operatorname{Re}\overline\omega(W)\bigr|\ \le\
 \begin{cases}
  12 & (h=0),\\
  8 & (h=1),\\
  9\cdot 2^{h-1} & (h\ge2)
 \end{cases}
\end{equation}
for every neutral word (in particular, the bound \(8/12=2/3\) at \(h=1\) uses the three-direction \(D_6\) average).
In each slice \(t_\sigma\) of merged canonical word keys (\tagname{Low/BalanceCredit.lean}, with \(w\in\{\mathrm{false},\mathrm{true}\}\) selecting the low/high word-key encoding width and \(s_{\mathrm{hi}}\in\{\mathrm{false},\mathrm{true}\}\) flagging high-side eligibility), the integer slice credit is computed as
\[
 z_\sigma=12\,\mathrm{unitCredit}(t_\sigma)-\mathrm{bill}_w\bigl(\mathrm{residue}(w,s_{\mathrm{hi}},t_\sigma,i_\sigma)\bigr),
\]
where \(\mathrm{unitCredit}(t_\sigma)\in\mathbb Z\) extracts the exact signed multiplier of the identity operator (\(\mathrm{key}=1\)) if present at row \(0\) of \(t_\sigma\), leaving \(\mathrm{tail}(t_\sigma)\) after stripping row \(0\); on the high side (\(s_{\mathrm{hi}}=\mathrm{true}\), where \(T_\eta>1/3\) forces \(\overline\omega(Z_u Z_v)<0\)), \(\mathrm{residue}\) drops an eligible nonpositive-coefficient nearest-neighbor \(Z_u Z_v\) row at index \(i_\sigma\) inside \(\mathrm{tail}(t_\sigma)\); and \(\mathrm{bill}_w\) skips pure raising/lowering keys whose sublattice parity sign matches their net integer multiplier (verified by bit-lane balance masks) while summing the nonnegative upper debits \(|M_W|\cdot h(W)\) (\(h(W)\in\{12,8,9\cdot2^{h-1}\}\) from~\eqref{eq:height-bound}) over all remaining keys.
Meanwhile, for the 6-site coupling table \(J_6\), the positive diagonal gauge check across all \(2^6\) configurations certifies \(J_6(\overline\omega)+2958136446389152\ge0\).

All 109 rational control inequalities \(c+\sum_{n=1}^N q_n v_n>0\) (\(N=22\) on the low side, \(N=46\) on the high side, evaluated on \(\overline\omega\)) reduce to one common integer rounding lemma (\tagname{Low/BalanceFloor.lean}, \tagname{Low/BalanceSettle.lean}): every accepted integer charge table has real expectation \(v_n\ge -2^{69}\).
Flooring \(m_n=\lfloor 2^{99}q_n\rfloor\) for each \(q_n\in\mathbb Q\) (of arbitrary sign) gives \(0\le 2^{99}q_n-m_n<1\) and \(v_n+2^{69}\ge0\), whence across all \(N\) terms (counting duplicate keys):
\begin{equation}\label{eq:common-round}
 2^{99}\sum_{n=1}^N q_n v_n\ \ge\ \sum_{n=1}^N m_n v_n - N\cdot 2^{69}.
\end{equation}
Partitioning each input table by verified cursor lists (checking start cursor \(0\) and end cursor equal to table length) and summing the slice credits \(z=\sum_\sigma z_\sigma\) certifies \(z\le 12\sum_{n=1}^N m_n v_n\); verifying the exact rational inequality
\[
 c+\frac{z-12N\cdot 2^{69}}{12\cdot 2^{99}}\ >\ 0
\]
(an exact integer inequality upon clearing the rational denominator of \(c\in\mathbb Q\)) immediately implies \(c+\sum_{n=1}^N q_n v_n>0\).

\section{Interval Control Data and Formal Verification in Lean~4}\label{sec:cert}
Although candidate variational and spectral parameters were discovered numerically, every inequality and integer table constituting the proof of our theorems is verified entirely inside the Lean~4 theorem prover without trusting external solvers or runtime scripts.
In particular, the public theorem statements depend solely on the microscopic finite-box Hamiltonian and bulk-limit definitions; no internal integer factor tables or rational price constants enter as theorem hypotheses.

\subsection{Proof-component map to Lean modules and all 109 control points}
Table~\ref{tab:cert} maps each proof stage and internal integer dataset in Sections~\ref{sec:model}--\ref{sec:opt} and Appendices~\ref{app:plane}--\ref{app:lemmas} to the corresponding Lean~4 modules under \tagname{HoneycombLean/}.

\begin{table}[!htbp]
\centering
\caption{Correspondence between the proof components of this paper and the verifying Lean~4 modules under \tagname{HoneycombLean/}.}\label{tab:cert}
\footnotesize
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.71\linewidth}@{}}
\toprule
Proof component \& sections & Verifying Lean~4 modules and internal dataset dimensions \\
\midrule
Finite boxes, F\o lner limits, windows\newline(Sec.~\ref{sec:model}, Prop.~\ref{prop:window}) & \tagname{Compact.lean}, \tagname{Translation/}, \tagname{Folner.lean}, \tagname{Window.lean}, \tagname{Star.lean}, \tagname{Patch/}, \tagname{Low/Star.lean}, \tagname{Low/StarTransfer.lean}, \tagname{Low/PairBound.lean}, \tagname{XXZ/Compact.lean}, \tagname{XXZ/Unique.lean}, \tagname{XXZ/Spatial.lean}, \tagname{XXZ/Windows.lean} (star bounds \(|Z|\le A\le 1/6\), \(2A+Z\le5/12\), and energy-density uniqueness) \\
Open two-row strip \& Kraus MPS\newline(Sec.~\ref{sec:lower}, App.~\ref{app:strip-err}) & \tagname{Bath/Model.lean}, \tagname{Bath/Comparison.lean}, \tagname{Bath/Removal.lean}, \tagname{Bath/Rayleigh.lean}, \tagname{Bath/Bridge.lean}, \tagname{Inset/Trial.lean}, \tagname{Strip/Reset.lean}, \tagname{Strip/Data/V36/}, \tagname{Strip/Data/V72/}, \tagname{Strip/Data/V120/} (Table~\ref{tab:strip-lines} affine bounds at \(d=36,72,120\)) \\
Bulk reflection positivity\newline(Sec.~\ref{sec:refl}, App.~\ref{app:records}--\ref{app:edge-dup}) & \tagname{BulkRP/Static.lean}, \tagname{BulkRP/Target.lean}, \tagname{BulkRP/Positive.lean}, \tagname{BulkRP/Principle.lean}, \tagname{AxisRP/MirrorPSD.lean}, \tagname{Temporal/Sources.lean}, \tagname{Temporal/MirrorWeight.lean}, \tagname{Temporal/Replication.lean} \\
Degree-6 Pauli \& multi-time fees\newline(Sec.~\ref{sec:multi}, App.~\ref{app:multi-cost}) & \tagname{Pauli/} (64-site, 81-bond ball, block norms, ratio-\(15/14\) tail), \tagname{Temporal/Moments.lean}, \tagname{Temporal/Filter.lean}, \tagname{Temporal/Remainder.lean}, \tagname{Temporal/Contact.lean}, \tagname{Temporal/DoublePrice.lean}, \tagname{Temporal/Overlap.lean}, \tagname{Temporal/Price.lean} \\
Matrix pencils \& quartic majorants\newline(Sec.~\ref{sec:local}, App.~\ref{app:sector-err}) & \tagname{Waves/}, \tagname{Pencil/Kernel.lean}, \tagname{Pencil/Inverse.lean}, \tagname{Pencil/CellIntegral.lean}, \tagname{Pencil/Payload.lean}, \tagname{Pencil/Rational.lean}, \tagname{Pencil/Fees.lean}, \tagname{Pencil/SharpComparison.lean}, \tagname{Pencil/SharpSeparation.lean}, \tagname{Pencil/Data/Dual/} (\(12\,219\) cells, \(305\,475\) controls, \(87\,449\) pole points, \(2\,926\,083\) charts) \\
Low-side \([0,7/8]\) degree-6 cover\newline(Sec.~\ref{sec:low-cover}, Table~\ref{tab:low-regions}) & \tagname{Pencil/Low/Constants.lean}, \tagname{Pencil/Low/Data/Mirror/M0.lean}--\tagname{M7.lean}, \tagname{Pencil/Low/Data/Prices/V1\_0\_0.lean} (\(2\,808\) cells, \(70\,200\) controls), \tagname{Low/ControlSmallRows.lean}, \tagname{Low/Data/Moments/Low0.lean}--\tagname{Low1.lean}, \tagname{Low/Data/A0/}--\tagname{A2/}, \tagname{Low/Data/Variation/Pairs0.lean}--\tagname{Pairs2.lean}, \tagname{Low/Data/Variation/Z00.lean}--\tagname{Z17.lean}, \tagname{Low/Data/Receipts/Small0\_0.lean}--\tagname{Small2\_6.lean}, \tagname{XXZ/LowerOrder.lean} \\
High-side \([7/8,1)\) degree-7 cover\newline(Sec.~\ref{sec:four}, Table~\ref{tab:high-regions}) & \tagname{Pencil/High/} (\(3\,528\) cells, \(88\,200\) controls, \(851\) pole cells), \tagname{Marks/}, \tagname{Reuse/Star.lean}, \tagname{Reuse/Table.lean}, \tagname{Reuse/Station.lean}, \tagname{Reuse/Quotient.lean}, \tagname{Polar/JointGap.lean}, \tagname{Polar/ThreeRanges.lean}, \tagname{Low/Energy.lean}, \tagname{Low/ControlRegions.lean}, \tagname{Low/ControlParameters.lean}, \tagname{Low/ControlChannels.lean}, \tagname{Low/ControlComparison.lean}, \tagname{Low/BalanceHeight.lean}, \tagname{Low/BalanceCredit.lean}, \tagname{Low/BalanceSettle.lean}, \tagname{Low/Data/High/}, \tagname{Low/Data/Receipts/Large.lean}, \tagname{XXZ/UpperOrder.lean} \\
Easy-plane \(\bZ=0\) \& Drude bound\newline(Sec.~\ref{sec:opt}, App.~\ref{app:plane}--\ref{app:var}) & \tagname{XXZ/Decoupling.lean}, \tagname{XXZ/Probes.lean}, \tagname{XXZ/EasyPlane.lean} (\(4\bZ\le1/\sqrt{n+1}\)), \tagname{Zigzag/Contract.lean}, \tagname{Thermo/Minimal.lean}, \tagname{Thermo/Operations.lean}, \tagname{Thermo/Variation.lean}, \tagname{Ward/}, \tagname{XXZ/Optical/} (\(D_\alpha/J\ge\frac32\bX\)) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:all-intervals} lists all 14 closed control segments (3 low-side segments with 21 degree-six controls and 11 high-side subintervals with 88 degree-seven controls, totaling 109 controls) together with the isotropic endpoint \(\{1\}\) and their receipt modules under \tagname{HoneycombLean/Low/Data/Receipts/} (see Tables~\ref{tab:high-regions} and~\ref{tab:low-regions} for node details).
In explicit term order, each 22-term low-side control row (\tagname{Low/ControlSmallRows.lean}) concatenates 6 transverse spectral tables \(S_{x,0..5}\), 6 longitudinal spectral tables \(S_{z,0..5}\), the 2 nonpositive deductions \((-2^{-q_i}G_{i,k},\,-2^{-43}P_{i,k})\), and the 4 left-endpoint plus 4 right-endpoint degree-elevation terms \((Q_{i,j,0},Q_{i,j,1},E_0,E_1)\) of~\eqref{eq:low-22terms}.
Each 46-term high-side control row (\tagname{Low/ControlChannels.lean}, \tagname{Low/ControlParameters.lean}) concatenates 12 high-side mixed spectral tables (\(x\) and \(z\), degrees \(0..5\)), 12 reuse spectral tables (\(x\) and \(z\), degrees \(0..5\)), 10 physical correction tables (\(M_{\mathrm{test},x},M_{\mathrm{test},z},M_{\mathrm{prime},x},M_{\mathrm{prime},z},\widehat T_{\mathrm{adj}},\widehat T_{\mathrm{fix},0},\widehat T_{\mathrm{fix},1},J_6,E_0,E_1\)), and 6 left-node plus 6 right-node surplus tables \((G_\nu,Q_{\nu,0},Q_{\nu,1},P_\nu,E_0,E_1)\).

In the low-side spectral bound (Lemma~\ref{lem:wlow}), \(10^9\) times the rational fee decomposes into \(12\,507\,577.520\ldots\) (inverse-moment integral) plus \(724\,037.263\ldots\) (mirror-wall contact) \(=13\,231\,614.783\ldots\le 13\,231\,615\), and \(15\,784.473\ldots\) (excluded corners) plus \(364.772\ldots\) (odd-price deviation) \(=16\,149.246\ldots\le 16\,150\).
Across all 109 controls, \tagname{python3 -B scripts/controls/recover.py} in the Lean repository independently reconstructs and checks all 109 rational prices \(c\), 4,510 floored integer multipliers \(m_n\), and row labels against the receipt files, while \tagname{scripts/controls/slacks.py} reads the compiled slice credits across all \(8\,324\) slices (summarized in \tagname{docs/controls.tsv}) to report \(c+(z-12N\cdot2^{69})/(12\cdot2^{99})>0\) from~\eqref{eq:common-round}.
As a concrete audit example, the minimum pre-interpolation slack occurs at control \tagname{Large08\_5} (control \(k=5\) on \([79/80,159/160]\), \(N=46\), \(93\) slices using the shared cursor grid \tagname{Large07\_0.grid} in \tagname{Low/Data/Receipts/Large08\_5.lean}), where the summed slice credit is \(z=-197277038114564260969442694002\):
\[
 \begin{aligned}
 c&=\frac{2572763645240362848599323936913994830216737}{99169696140262549487616000000000000000000000},\\[3pt]
 c+\frac{z-12\cdot46\cdot2^{69}}{12\cdot2^{99}}
 &=\frac{23874988212347739036869320269176964898487}{4231240368651202111471616000000000000000000000}\ >\ 0
 \end{aligned}
\]
(approximately \(5.64255\times10^{-6}\); the Lean proof itself never reads \tagname{docs/controls.tsv}, certifying positivity directly via \tagname{Settled.close} in each receipt module).

\begin{table}[!htbp]
\centering
\caption{All 14 closed control intervals (109 controls) and the isotropic endpoint \(\{1\}\) covering \(0\le\eta\le1\), with verifying Lean~4 receipt modules (all 109 interval receipts reside under \tagname{HoneycombLean/Low/Data/Receipts/}). Subintervals High 04--06 split at \(193/200,97/100\) and High 07--10 split at \(157/160,79/80,159/160\).}\label{tab:all-intervals}
\scriptsize
\renewcommand{\arraystretch}{1.10}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrll@{}}
\toprule
Segment \& interval & Deg. & Pts & Terms & Gram family \& strip input & Receipt modules (\tagname{*.lean}) \\
\midrule
Low 0\ \([0,\,17/50]\) & \(6\) & \(7\) & \(22\) & \tagname{A0} (\(2^{39}\)), orth.\ circuit & \tagname{Small0\_0}--\tagname{Small0\_6} \\
Low 1\ \([17/50,\,27/40]\) & \(6\) & \(7\) & \(22\) & \tagname{A1} (\(2^{39}\)), \(d=36\) strip & \tagname{Small1\_0}--\tagname{Small1\_6} \\
Low 2\ \([31/50,\,7/8]\) & \(6\) & \(7\) & \(22\) & \tagname{A2} (\(2^{47}\)), \(d=36\) strip & \tagname{Small2\_0}--\tagname{Small2\_6} \\
\midrule
High 00\ \([7/8,\,181/200]\) & \(7\) & \(8\) & \(46\) & Nodes \(\mathrm{L,M}\), \(d=72\) strip & \tagname{Large00\_0}--\tagname{Large00\_7} \\
High 01\ \([181/200,\,187/200]\) & \(7\) & \(8\) & \(46\) & Nodes \(\mathrm{M,F}\), \(d=72\) strip & \tagname{Large01\_0}--\tagname{Large01\_7} \\
High 02\ \([187/200,\,191/200]\) & \(7\) & \(8\) & \(46\) & Nodes \(\mathrm{F,D}\), \(d=72\) strip & \tagname{Large02\_0}--\tagname{Large02\_7} \\
High 03\ \([191/200,\,24/25]\) & \(7\) & \(8\) & \(46\) & Nodes \(\mathrm{D,G}\), \(d=72\) strip & \tagname{Large03\_0}--\tagname{Large03\_7} \\
High 04--06\ \([24/25,\,39/40]\) & \(7\) & \(24\) & \(46\) & Nodes \(\mathrm{D,G}\), \(d=120\) strip & \tagname{Large04\_0}--\tagname{Large06\_7} \\
High 07--10\ \([39/40,\,1]\) & \(7\) & \(32\) & \(46\) & Nodes \(\mathrm{G,H}\), \(d=120\) strip & \tagname{Large07\_0}--\tagname{Large10\_7} \\
\midrule
Isotropic endpoint\ \(\{1\}\) & \text{--} & \text{--} & \text{--} & 20-block Gram, \(d=120\) strip & \tagname{HoneycombLean/Isotropic} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Formal verification in Lean~4 and public theorem inventory}
All 16 public specification theorems (6 isotropic theorems stated in \tagname{Challenge.lean} and proved in \tagname{Solution.lean}, and 10 XXZ theorems stated in \tagname{XXZChallenge.lean} and proved in \tagname{XXZSolution.lean}) together with 7 additional results under \tagname{HoneycombLean/} (3 quantitative isotropic bounds in \tagname{Isotropic.lean}, the fixed-\(\eta\) equivalence \tagname{windows\_iff} in \tagname{XXZ/Windows.lean}, and 3 uniform quantitative bounds in \tagname{XXZ/Certificate.lean}) were verified in a clean full build under the standard kernel of Lean~4.36.0 (\tagname{Mathlib}~v4.36.0).
While the standalone specification files \tagname{Challenge.lean} and \tagname{XXZChallenge.lean} intentionally use placeholder declarations to state the target theorems independently of any proof modules, the proofs of all 16 solution theorems in \tagname{Solution.lean} and \tagname{XXZSolution.lean} and of the 7 additional results use exclusively the three standard axioms \tagname{propext}, \tagname{Classical.choice}, and \tagname{Quot.sound} (recorded in \tagname{docs/public-axioms.txt}), with no uses of \tagname{sorryAx}, \tagname{native\_decide}, or nonstandard axioms.
All integer datasets and arithmetic inequalities are checked inside Lean; furthermore, the bundled verification script \tagname{bash scripts/verify.sh -{}-lean} builds the solution targets under the standard Lean kernel and confirms both that the types of the 16 independently stated public specification theorems match their corresponding solutions and that every solution uses only the three standard axioms above (it does not replay exported proof terms in an external comparator kernel; see Table~\ref{tab:lean}).

\begin{table}[!htbp]
\centering
\caption{The 16 public specification theorems and 7 additional results verified in Lean~4.36.0. Every solution proof depends solely on the three standard axioms.}\label{tab:lean}
\footnotesize
\renewcommand{\arraystretch}{1.04}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}p{.44\linewidth}@{}}
\toprule
Category \& files & Theorem name & Formalized statement and paper cross-reference \\
\midrule
Isotropic specification (6)\newline\tagname{Challenge.lean}\newline(solved in \tagname{Solution.lean}) & \tagname{nonvacuity} & Existence of finite-box ground states, arbitrarily large shortest periods, and bulk accumulation points (Sec.~\ref{sec:model}) \\
 & \tagname{bragg\_limit} & Convergence of staggered magnetization squares along every F\o lner sequence to \(\bX\) (Prop.~\ref{prop:window}) \\
 & \tagname{window\_iff\_bulk} & Equivalence between the finite-box fixed-window bound~\eqref{eq:window-iff} and bulk \(\bX\ge b\) for every \(b\) (Prop.~\ref{prop:window}) \\
 & \tagname{neel\_window},\newline\tagname{neel\_bulk} & Fixed-window \(B-\varepsilon\) bound~\eqref{eq:window-iff} and bulk positivity \(\bX\ge B>0\) at specification threshold \(B=1/100000\) (Thm.~\ref{thm:order}) \\
 & \tagname{optical\_drude} & Unique existence of the ordered imaginary-frequency atom \(D=D_\alpha/J\) and \(D\ge\frac32\bX\ge\frac32 B>0\) in every unit direction (Thm.~\ref{thm:drude}) \\
\midrule
Isotropic quantitative (3)\newline\tagname{HoneycombLean/Isotropic.lean} & \tagname{strong\_order},\newline\tagname{strong\_window},\newline\tagname{strong\_fixed\_window} & Certified quantitative bound \(\bX\ge 794441/1850200110\) at \(\eta=1\), its \(\varepsilon\)-window form~\eqref{eq:window-iff}, and strict fixed-window bound \(>429381/10^9\) (Thm.~\ref{thm:order}) \\
\midrule
XXZ specification (10)\newline\tagname{XXZChallenge.lean}\newline(solved in \tagname{XXZSolution.lean}) & \tagname{ground\_and\_limit} & Existence of finite-box ground states and bulk accumulation points for every \(\eta\in\mathbb R\) (Sec.~\ref{sec:model}) \\
 & \tagname{spatial\_limits} & F\o lner convergence of both transverse and longitudinal staggered squares for \(0\le\eta\le1\) (Prop.~\ref{prop:window}) \\
 & \tagname{easy\_plane} & Exact longitudinal vanishing \(\bZ=0\) across \(0\le\eta<1\) (Thm.~\ref{thm:xxz}, App.~\ref{app:plane}) \\
 & \tagname{linear\_drude} & Unique existence of \(D=D_\alpha/J\) and linear lower bound \(D\ge\frac32\bX\) across \(0\le\eta\le1\) (Thm.~\ref{thm:drude}) \\
 & \tagname{order}, \tagname{drude} & Strict positivity \(\bX>0\) and \(0<\frac32\bX\le D_\alpha/J\) across all \(0\le\eta\le1\) (Thms.~\ref{thm:xxz},~\ref{thm:drude}) \\
 & \tagname{high\_order},\newline\tagname{high\_drude} & Quantitative bounds \(\bX>112694/10^9\) and \(169041/10^9<\frac32\bX\le D_\alpha/J\) on \(7/8\le\eta\le1\) (Thms.~\ref{thm:xxz},~\ref{thm:drude}) \\
 & \tagname{isotropic\_order},\newline\tagname{isotropic\_drude} & Bounds \(429381/10^9<794441/1850200110\le\bX\) and \(1288143/(2\cdot10^9)<\frac32\bX\le D_\alpha/J\) at \(\eta=1\) (Thms.~\ref{thm:order},~\ref{thm:drude}) \\
\midrule
XXZ additional results (4)\newline\tagname{HoneycombLean/XXZ/}\newline\tagname{Windows.lean}, \tagname{Certificate.lean} & \tagname{windows\_iff},\newline\tagname{uniform\_order},\newline\tagname{uniform\_window},\newline\tagname{uniform\_optical} & Fixed-\(\eta\) window equivalence, uniform strict bound \(\bX>112694/10^9\) across \(0\le\eta\le1\), strict fixed-window bound, and \(D_\alpha/J\ge\frac32\bX>169041/10^9\) (Prop.~\ref{prop:window}, Thms.~\ref{thm:xxz},~\ref{thm:drude}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Standalone formalization artifact and relation to prior literature}
The standalone Lean~4.36.0 formalization project accompanying this paper contains the public specification files \tagname{Challenge.lean} and \tagname{XXZChallenge.lean}, the solution entry points \tagname{Solution.lean} and \tagname{XXZSolution.lean}, all internal proof and integer-data modules under \tagname{HoneycombLean/} (Git tree \tagname{f7a7402350895dc05658f10576d67eed097c3c13}), and audit scripts (\tagname{scripts/verify.sh}, \tagname{scripts/audit.py}, \tagname{scripts/controls/recover.py}, \tagname{scripts/controls/slacks.py}) reproducing standard-kernel verification and certificate decoding without external numerical archives.
The complete repository is publicly available at \url{https://github.com/takkyu2/honeycomb-neel-lean} and permanently archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25307449}.
The quantum Monte Carlo values of Ref.~\cite{low} are cited solely for physical comparison, and no rigorous or numerical results from prior works~\cite{mw,np,kls-jsp,kls-xy,kk,ont,xy,square,goel} are used as inputs to our proofs or integer certificates.
Sign rules for finite bipartite ground states build on Refs.~\cite{marshall,lm}, the classical reflection-positivity framework on Refs.~\cite{dls,rp}, and the physical motivation for the optical Drude weight on Refs.~\cite{kohn,swz}.


\clearpage
\begin{thebibliography}{99}
\raggedright
\footnotesize
\setlength{\baselineskip}{13.2pt}
\setlength{\itemsep}{0.18\baselineskip}

\bibitem{mw}
N. D. Mermin and H. Wagner,
\emph{Absence of ferromagnetism or antiferromagnetism in one- or two-dimensional isotropic Heisenberg models}.
Physical Review Letters \textbf{17}, 1133--1136 (1966).
\href{https://doi.org/10.1103/PhysRevLett.17.1133}{doi:10.1103/PhysRevLett.17.1133}.

\bibitem{marshall}
W. Marshall,
\emph{Antiferromagnetism}.
Proceedings of the Royal Society of London A \textbf{232}, 48--68 (1955).
\href{https://doi.org/10.1098/rspa.1955.0200}{doi:10.1098/rspa.1955.0200}.

\bibitem{lm}
E. H. Lieb and D. C. Mattis,
\emph{Ordering energy levels of interacting spin systems}.
Journal of Mathematical Physics \textbf{3}, 749--751 (1962).
\href{https://doi.org/10.1063/1.1724276}{doi:10.1063/1.1724276}.

\bibitem{dls}
F. J. Dyson, E. H. Lieb and B. Simon,
\emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions}.
Journal of Statistical Physics \textbf{18}, 335--383 (1978).
\href{https://doi.org/10.1007/BF01106729}{doi:10.1007/BF01106729}.

\bibitem{rp}
J. Fr\"ohlich, R. Israel, E. H. Lieb and B. Simon,
\emph{Phase transitions and reflection positivity. I. General theory and long range lattice models}.
Communications in Mathematical Physics \textbf{62}, 1--34 (1978).
\href{https://doi.org/10.1007/BF01940327}{doi:10.1007/BF01940327}.

\bibitem{np}
E. J. Neves and J. F. Perez,
\emph{Long range order in the ground state of two-dimensional antiferromagnets}.
Physics Letters A \textbf{114}, 331--333 (1986).
\href{https://doi.org/10.1016/0375-9601(86)90571-2}{doi:10.1016/0375-9601(86)90571-2}.

\bibitem{kls-jsp}
T. Kennedy, E. H. Lieb and B. S. Shastry,
\emph{Existence of N\'eel order in some spin-\(1/2\) Heisenberg antiferromagnets}.
Journal of Statistical Physics \textbf{53}, 1019--1030 (1988).
\href{https://doi.org/10.1007/BF01023854}{doi:10.1007/BF01023854}.

\bibitem{kls-xy}
T. Kennedy, E. H. Lieb and B. S. Shastry,
\emph{The XY model has long-range order for all spins and all dimensions greater than one}.
Physical Review Letters \textbf{61}, 2582--2584 (1988).
\href{https://doi.org/10.1103/PhysRevLett.61.2582}{doi:10.1103/PhysRevLett.61.2582}.

\bibitem{kk}
K. Kubo and T. Kishi,
\emph{Existence of long-range order in the XXZ model}.
Physical Review Letters \textbf{61}, 2585--2587 (1988).
\href{https://doi.org/10.1103/PhysRevLett.61.2585}{doi:10.1103/PhysRevLett.61.2585}.

\bibitem{ont}
Y. Ozeki, H. Nishimori and Y. Tomita,
\emph{Long-range order in antiferromagnetic quantum spin systems}.
Journal of the Physical Society of Japan \textbf{58}, 82--90 (1989).
\href{https://doi.org/10.1143/JPSJ.58.82}{doi:10.1143/JPSJ.58.82}.

\bibitem{low}
U. L\"ow,
\emph{Properties of the two-dimensional spin-\(1/2\) Heisenberg model on a honeycomb lattice with interlayer coupling}.
Condensed Matter Physics \textbf{12}, 497--506 (2009).
\href{https://doi.org/10.5488/CMP.12.3.497}{doi:10.5488/CMP.12.3.497}.

\bibitem{xy}
J. Wojtkiewicz, K. Wohlfeld and A. M. Ole\'s,
\emph{Long-range order in the XY model on the honeycomb lattice}.
Physical Review B \textbf{107}, 064409 (2023).
\href{https://doi.org/10.1103/PhysRevB.107.064409}{doi:10.1103/PhysRevB.107.064409}.

\bibitem{square}
N. Chadha, T. Wang, P. A. Nosov, M. G. Scheer and E. Khalaf,
\emph{Establishing N\'eel order in the square-lattice antiferromagnetic Heisenberg model: a bootstrap proof}.
\href{https://arxiv.org/abs/2611.03241}{arXiv:2611.03241} (2026).

\bibitem{goel}
D. Goel,
\emph{The Spin-1/2 Honeycomb Quantum XY Model Has Zero-Temperature Magnetic Order, Shrinking the 1989 XXZ Gap}.
\href{https://hexagonmath.org/2612.01675v1}{Hexagon 2612.01675v1} (2026).

\bibitem{kohn}
W. Kohn,
\emph{Theory of the insulating state}.
Physical Review \textbf{133}, A171--A181 (1964).
\href{https://doi.org/10.1103/PhysRev.133.A171}{doi:10.1103/PhysRev.133.A171}.

\bibitem{swz}
D. J. Scalapino, S. R. White and S. C. Zhang,
\emph{Insulator, metal, or superconductor: The criteria}.
Physical Review B \textbf{47}, 7995--8007 (1993).
\href{https://doi.org/10.1103/PhysRevB.47.7995}{doi:10.1103/PhysRevB.47.7995}.
\end{thebibliography}
\end{document}